%% file: main.tex
\documentclass[11pt]{article}

\usepackage[margin=1.05in]{geometry}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{amsmath, amssymb, amsfonts, amsthm}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true, linkcolor=blue!55!black, citecolor=green!45!black, urlcolor=blue!55!black]{hyperref}
\usepackage{dtrt}

\usepackage{tikz}
\usetikzlibrary{
  arrows.meta,
  positioning,
  fit,
  calc,
  backgrounds,
  decorations.pathreplacing
}

\input{macros}

\newif\ifnotes
\notesfalse
\definecolor{yunhaocolor}{rgb}{0.36, 0.20, 0.72}   % purple-ish blue (indigo)
\definecolor{lizhengcolor}{rgb}{0.20, 0.29, 0.42}  % dark slate blue-gray
\ifnotes
  \newcommand{\yunhao}[1]{\dtcolornote[Yunhao]{yunhaocolor}{#1}}
  \newcommand{\lizheng}[1]{\dtcolornote[Lizheng]{lizhengcolor}{#1}}
  \newcommand{\todo}[1]{\dtcolornote[TODO:]{red}{#1}}
\else
  \newcommand{\yunhao}[1]{}
  \newcommand{\lizheng}[1]{}
  \newcommand{\todo}[1]{}
\fi

\title{\textbf{Detecting a Random Subsequence: Optimal Error, Minimal Communication, and Fast Distinguishers}}
\author{{\rm Lizheng Wang}\\Shanghai Jiao Tong University \and {\rm Yunhao Wang}\\Yale University}
\date{}

\begin{document}

% =====================================================================
% TITLE & ABSTRACT
% =====================================================================
\pagenumbering{roman}
\pagestyle{empty}
\maketitle
\thispagestyle{empty}

\input{sec/0abstract}

\clearpage
{\small\linespread{0.97}\selectfont\tableofcontents}
\thispagestyle{empty}

\clearpage
\pagenumbering{arabic}
\pagestyle{plain}

% =====================================================================
% MAIN BODY SECTIONS
% =====================================================================
\input{sec/1intro}
\input{sec/2overview}
\input{sec/3prelim}
\input{sec/4detection}
\input{sec/5comm}
\input{sec/6algs}

\input{sec/7hidden}
\input{sec/8open}

% =====================================================================
% REFERENCES
% =====================================================================
\clearpage
\bibliographystyle{plain}
\bibliography{ref/reference}

% =====================================================================
% APPENDICES
% =====================================================================
\clearpage
\appendix
\input{app/A_overlaps}
\input{app/B_transfer}
\input{app/C_airy}
\input{app/D_super}
\input{app/E_comm}
\input{app/F_algs}
\input{app/G_hidden}

\end{document}

%% file: macros.tex
\definecolor{figInk}{HTML}{1E293B}
\definecolor{figMuted}{HTML}{64748B}
\definecolor{figLine}{HTML}{CBD5E1}
\definecolor{figBg}{HTML}{F8FAFC}
\definecolor{figBlue}{HTML}{2B4C7E}
\definecolor{figBlueBg}{HTML}{EEF3F9}
\definecolor{figTeal}{HTML}{1F6F6D}
\definecolor{figTealBg}{HTML}{EDF7F6}
\definecolor{figAmber}{HTML}{B4532A}
\definecolor{figAmberBg}{HTML}{FDF5F0}

\tikzset{
  figarr/.style ={ -{Latex[length=1.4mm,width=1.1mm]}, semithick, draw=figInk!80 },
  figdarr/.style={ {Latex[length=1.1mm,width=0.9mm]}-{Latex[length=1.1mm,width=0.9mm]}, semithick },
  boxnode/.style={ draw=figTeal, fill=figTealBg, rounded corners=2pt,
                   line width=0.65pt, font=\scriptsize, text=figInk, align=center, inner sep=2.5pt },
  card/.style   ={ draw, rounded corners=3pt, align=center, inner xsep=10pt, inner ysep=6pt,
                   line width=0.65pt, text=figInk, font=\footnotesize },
  cardBlue/.style ={ card, fill=figBlueBg,  draw=figBlue!70 },
  cardGray/.style ={ card, fill=figBg,      draw=figLine!90!figInk },
  cardTeal/.style ={ card, fill=figTealBg,  draw=figTeal!70 },
  cardAmber/.style={ card, fill=figAmberBg, draw=figAmber!75, line width=0.8pt },
  badge/.style  ={ circle, inner sep=1.5pt, minimum size=13pt, font=\scriptsize\bfseries,
                   text=white, align=center },
  elbl/.style   ={ font=\scriptsize, text=figMuted },
  lbl/.style    ={ font=\scriptsize, text=figInk!85 },
  axlbl/.style  ={ font=\footnotesize, text=figInk },
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem{informaltheorem}{Informal Theorem}

\newcommand{\PP}{\mathsf{P}}
\newcommand{\QQ}{\mathsf{Q}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\cW}{\mathcal{W}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\Mom}{\mathsf{M}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\TV}{\mathsf{TV}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Ai}{\mathrm{Ai}}
\newcommand{\erf}{\mathrm{erf}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Frob}{\mathrm{F}}
\newcommand{\Hb}{H_{\mathrm{b}}}
\newcommand{\dBL}{d_{\mathrm{BL}}}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\Rpub}{R_{\mathrm{pub}}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\FNR}{\epsilon_N}
\newcommand{\FPR}{\epsilon_P}
\newcommand{\Dist}{\mathcal{D}}

%% file: sec/0abstract.tex
\begin{abstract}

Random deletions destroy coordinate alignment, making deletion channels, trace reconstruction, and hidden-pattern analysis among the most challenging models in theoretical computer science, information theory, and probability.
We study the fundamental \emph{single-trace detection} problem: Alice holds a uniformly random $n$-bit string $X$, and Bob holds a shorter $m$-bit string $Y$, with $1 \le m < n$.
Were $X$ and $Y$ generated independently and uniformly random, or was $Y$ obtained by passing $X$ through a deletion channel,
i.e., keeping $m$ uniformly random positions in their original left-to-right order without revealing which positions survived (possibly with independent bit flips)?
We call these the \emph{independent} and \emph{correlated} worlds.
When $m = o(n)$, almost any short string $Y$ embeds in $X$, so testing mere subsequence containment fails to distinguish between the two worlds.

Instead, minimizing the distinguishing error requires counting the number of ways $Y$ embeds in $X$.
Across the regime $m = o(n)$ (with or without independent bit flips), this work establishes the following results:

\begin{itemize}[leftmargin=1.4em, itemsep=2.5pt, topsep=4pt]
    \item 
    \textbf{Optimal minimum detection error.}
    Let $T = m^3/(n(n-m))$.
    For $m = o(n)$, prior work has established that $m = \Theta(n^{2/3})$ is the qualitative threshold for distinguishability, we thus analyze the detection error in the following three regimes:
    (1) when $m = o(n^{2/3})$, so that $T \to 0$, the two worlds are \emph{indistinguishable}, with total variation distance $(1 + o(1))\,T^{1/4}/(2\pi^{1/4})$;
    (2) when $m = (c + o(1)) n^{2/3}$ for a constant $c > 0$, so that $T \to c^3$, \emph{partial detection} is possible at every threshold $u > 0$, where the minimum detection error is $\EE[\min(\cW_t, u)]$, where $\cW_t$ is governed by the stochastic heat equation; and
    (3) when $m = \omega(n^{2/3})$, so that $T \to \infty$, \emph{reliable detection} is possible: the minimum detection error decays exponentially as $\exp(-T/(36\sqrt{3}) + o(T))$.

    \item 
    \textbf{Communication complexity.}
    We next study how many bits Alice, holding $X$, and Bob, holding $Y$, must transmit to distinguish the two worlds.
    We prove that at $m = (c + o(1)) n^{2/3}$:
    (1) getting within a fixed gap $\varepsilon > 0$ of the minimum detection error for any constant $\varepsilon$ takes $\Theta(n^{1/3})$ transmitted bits;
    (2) asymptotically matching the minimum detection error at any fixed threshold $u > 0$ requires $\omega(n^{1/3})$ worst-case bits;
    (3) without back-and-forth interaction between Alice and Bob, matching optimal error at one threshold $u$ forces the revelation of the numerical value of the likelihood ratio $L$ between the two worlds itself, instead of the single-bit information of whether $L > u$ as in all other cases.
    And when $m = \omega(n^{2/3})$,
    (4) for any fixed $\alpha \in (0, 1)$, achieving error at most $\exp(-\alpha\,T/(36\sqrt{3}) + o(T))$ takes $\Theta(Tn/m)$ transmitted bits per party.
    
    \item 
    \textbf{Fast distinguisher.}
    The naive approach to distinguishing the two worlds is to compute $L$ exactly, which takes $O(nm)$ operations by dynamic programming.
    For $m = O(n^{2/3})$, we give a deterministic algorithm that achieves the minimum detection error in $\tO(n)$ bit operations.
    For $m = \omega(n^{2/3})$, we give a deterministic algorithm that achieves the minimum detection error $\exp(-T/(36\sqrt{3}) + o(T))$ in $\tO(n + T^2)$ bit operations.

    \item
    \textbf{Two open problems.}
    Our results also resolve two open problems in information theory and combinatorics:
    (1) when a uniformly random binary string $X$ passes through a deletion channel keeping each bit independently with probability $p \to 0$, prior work showed the surviving information rate per bit scales as $\Theta(p^3)$ with an upper bound of $p^3/4$, leaving open whether the exact leading constant exists and is strictly below $1/4$ (Sun,~2026); our mutual information limit proves the exact rate $I_*(p) = (1 + o(1))\,p^3/12$ nats per bit; and
    (2) when counting how many times a fixed $m$-bit pattern $Y$ appears as a subsequence in a uniformly random $n$-bit string $X$ with $m = o(n)$, Janson and Szpankowski~(2021, Conjecture~23) conjectured that both the count itself and its logarithm are asymptotically Gaussian at a prescribed variance scale.
    In contrast, with $m = (c + o(1)) n^{2/3}$, we construct two deterministic pattern families that refute the conjecture.
\end{itemize}

\end{abstract}

%% file: sec/1intro.tex
\section{Introduction}\label{sec:intro}

Suppose a long random binary string $X$ passes through a channel that deletes most of its symbols at random without revealing which positions were lost, leaving behind only a much shorter subsequence $Y$.
Because the deleted locations are hidden, the coordinates of $X$ and $Y$ are no longer aligned, turning even basic statistical and algorithmic tasks on deletion traces into challenging problems across theoretical computer science, information theory, probability, and statistics.
In trace reconstruction~\cite{DOS17,NP17,HPPZ20}, a learner observes many independent deletion traces of an unknown string of length $n$ and aims to recover the original string.

Rather than recovering $X$ from many traces, we study the \emph{single trace detection} problem: Alice holds a uniformly random binary string $X \in \{-1,1\}^n$ of length $n$, and Bob holds a shorter binary string $Y \in \{-1,1\}^m$ of length $m$, with $1 \le m < n$.\footnote{Following standard practice in Boolean Fourier analysis and mean based trace reconstruction~\cite{DOS17}, we represent bits as $\{-1,1\}$ rather than $\{0,1\}$. This is purely an algebraic convenience; every statistical and computational statement remains unchanged.}
We compare two joint probability distributions over $(X,Y)$, representing two worlds:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt, topsep=3pt]
  \item \textbf{Independent world $\QQ$:} $X$ and $Y$ are generated independently and uniformly at random.
  \item \textbf{Correlated world $\PP$:} $X$ is uniformly random, and $Y$ is obtained by passing $X$ through a deletion channel. Specifically, we sample a uniformly random strictly increasing alignment $A = (A(1) < A(2) < \dots < A(m))$ in $[n]$ that remains hidden from the observer, and set $Y_j = X_{A(j)}$ for all $j \in [m]$.
\end{itemize}

Given $(X,Y)$ without knowing $A$, the goal is to decide whether $(X,Y)$ was drawn from the correlated world $\PP$ or the independent world $\QQ$.
At first glance, one might try to tell the two worlds apart simply by testing whether $Y$ appears as a subsequence of $X$ at all.
When $m = o(n)$, however, this fails completely: scanning $X$ greedily from left to right matches each bit of $Y$ in two steps in expectation, so almost any short string $Y$ embeds in $X$ in \emph{both} worlds.

To quantify how accurately any algorithm can separate $\PP$ and $\QQ$, consider any possibly randomized distinguisher $\Dist$ that takes $(X,Y)$ and outputs a single decision bit $b \in \{0,1\}$, where $b = 1$ declares the correlated world and $b = 0$ declares the independent world.
Any distinguisher $\Dist$ incurs two error probabilities: the \emph{false negative rate} $\FNR = \Pr_{\PP}[b = 0]$, meaning the probability of declaring independence under $\PP$, and the \emph{false positive rate} $\FPR = \Pr_{\QQ}[b = 1]$, meaning the probability of declaring correlation under $\QQ$.
In practice, these two errors often carry asymmetric costs: for instance, in watermarking or forensic detection, falsely accusing an unrelated string is typically far costlier than missing a genuine trace.
Letting $u > 0$ denote the weight assigned to false positives, the \emph{minimum detection error} at weight $u$ is
\begin{equation}\label{eq:risk-def}
  R_{n,m}(u) = \min_{\Dist} \big\{\FNR + u\,\FPR\big\},
\end{equation}
so that varying $u > 0$ traces out the entire optimal tradeoff between $\FNR$ and $\FPR$.
When both error types have equal weight $u = 1$, this quantity satisfies $R_{n,m}(1) = 1 - \TV(\PP,\QQ)$, where
\[
  \TV(\PP,\QQ) = \max_{E} \big|\Pr_{\PP}[E] - \Pr_{\QQ}[E]\big| \in [0,1]
\]
is the total variation distance between the two distributions, measuring the largest probability gap any event $E$ can exhibit between $\PP$ and $\QQ$.
Thus $\TV(\PP,\QQ) = 0$, equivalently $R_{n,m}(1) = 1$, means the two worlds are completely indistinguishable, whereas $\TV(\PP,\QQ) = 1$, equivalently $R_{n,m}(1) = 0$, means they can be separated with zero error.

Following prior work on subsequence detection and hidden word statistics~\cite{AMS26,JP26,JS21}, the optimal statistic is not \textit{whether} $Y$ embeds in $X$, but \emph{how many} ways it embeds.
Let $Z(X,Y)$ denote the number of strictly increasing alignments $A : [m] \to [n]$ such that $Y_j = X_{A(j)}$ for all $j \in [m]$.
In the independent world $\QQ$, every pair $(x,y)$ occurs with joint probability $\Pr_{\QQ}[(X,Y) = (x,y)] = 2^{-n} 2^{-m}$, and each of the $\binom{n}{m}$ alignments matches $Y$ with probability $2^{-m}$, giving expected count $\mu_n = \binom{n}{m} 2^{-m}$.
In the correlated world $\PP$, generating $(x,y)$ requires drawing $X = x$ with probability $2^{-n}$ and then selecting one of the $Z(x,y)$ alignments that produce $y$ out of $\binom{n}{m}$ choices, giving $\Pr_{\PP}[(X,Y) = (x,y)] = 2^{-n} Z(x,y)/\binom{n}{m}$.
Taking the ratio of these two joint probabilities yields the \emph{likelihood ratio}
\begin{equation}\label{eq:L-def}
  L = \frac{\Pr_{\PP}[(X,Y)]}{\Pr_{\QQ}[(X,Y)]} = \frac{2^m Z(X,Y)}{\binom{n}{m}} = \frac{Z(X,Y)}{\mu_n}.
\end{equation}
By~\eqref{eq:L-def}, every pair $(x,y)$ satisfies $\Pr_{\PP}[(X,Y) = (x,y)] = L(x,y)\,\Pr_{\QQ}[(X,Y) = (x,y)]$.
Thus, for any distinguisher $\Dist$, each input pair $(x,y)$ contributes $L(x,y)\,\Pr_{\QQ}[(X,Y) = (x,y)]$ to $\FNR$ when $b = 0$, and contributes $u\,\Pr_{\QQ}[(X,Y) = (x,y)]$ to $u\,\FPR$ when $b = 1$.
Minimizing this sum over $(x,y)$ term by term, known as the lemma of Neyman and Pearson~\cite{NP33}, therefore chooses $b = 1$ if and only if $L(x,y) > u$ and pays $\min(L(x,y), u)\,\Pr_{\QQ}[(X,Y) = (x,y)]$ on each pair, yielding
\begin{align*}
  R_{n,m}(u)
  &= \min_{\Dist}\big\{\Pr_{\PP}[b = 0] + u\,\Pr_{\QQ}[b = 1]\big\} \\
  &= \sum_{(x,y)} \min(L(x,y), u)\,\Pr_{\QQ}[(X,Y) = (x,y)]
   = \EE_{\QQ}[\min(L, u)],
\end{align*}
where $\EE_{\QQ}[\cdot]$ denotes expectation when $(X,Y)$ is drawn from $\QQ$.

Prior work by Alencar, Moreira, and Silva~\cite[App.~A]{AMS26} established that $m = \Theta(n^{2/3})$ is the qualitative threshold for distinguishability: when $m = o(n^{2/3})$, we have $R_{n,m}(1) \to 1$ so no distinguisher outperforms random guessing, whereas when $m = \omega(n^{2/3})$, we have $R_{n,m}(1) \to 0$ so the two worlds can be separated with vanishing error.

To see intuitively why the exponent $2/3$ appears, let $A^*$ be the true hidden alignment that produced $Y$ from $X$ in $\PP$, and let $A$ be a second uniformly random alignment of $m$ indices from $[n]$.
Because $A$ chooses $m$ indices uniformly out of $n$, each gap between consecutive chosen indices has mean $\Theta(n/m)$ and standard deviation $\Theta(n/m)$.
For a typical index $j = \Theta(m)$ of $Y$, the position $A(j)$ in $X$ is the sum of $j$ such gaps, so $A(j)$ lies around $(n/m)j$ with standard deviation $\Theta(\sqrt{m} \cdot n/m) = \Theta(n/\sqrt{m})$.
Consequently, at index $j$, the two independent alignments $A$ and $A^*$ land on the exact same index of $X$, meaning $A(j) = A^*(j)$, with probability roughly $1/\Theta(n/\sqrt{m}) = \Theta(\sqrt{m}/n)$.
Summing across all $m$ indices $j \in [m]$ of $Y$, the expected number of shared indices between $A$ and $A^*$ is $\Theta(m \cdot \sqrt{m}/n) = \Theta(m^{3/2}/n)$.
Whenever $A$ agrees with $A^*$ at $k$ indices of $Y$, those $k$ bits match automatically with probability $1$ instead of $1/2$, making $A$ exactly $2^k$ times more likely to match $Y$ than in $\QQ$.
When $m = o(n^{2/3})$, the expected overlap $m^{3/2}/n$ tends to $0$, so almost no candidate alignments touch $A^*$ and the total count $Z(X,Y)$ barely changes from $\mu_n$; once $m^{3/2}/n = \Theta(1)$, that is, $m = \Theta(n^{2/3})$, a constant fraction of all alignments share indices with $A^*$ and create a detectable surplus in $Z(X,Y)$.

While prior work identifies this threshold order $m = \Theta(n^{2/3})$, four central mathematical questions remain open:
\begin{enumerate}[leftmargin=2em, itemsep=2.5pt, topsep=4pt]
  \item \textbf{Optimal minimum detection error across all regimes.}
  Knowing only that $\TV(\PP,\QQ)$ moves from $0$ to $1$ across $m = \Theta(n^{2/3})$ does not reveal the exact detection error right at the boundary $m = (c + o(1)) n^{2/3}$, where partial detection occurs and the optimal tradeoff between $\FNR$ and $\FPR$ depends on the full limiting distribution of $L$.
  It also leaves open the exact decay rate of $\TV(\PP,\QQ)$ when $m = o(n^{2/3})$, as well as the exact exponential decay rate of $R_{n,m}(1)$ when $m = \omega(n^{2/3})$.
  Determining these sharp limits is hard because $Z(X,Y)$ sums over exponentially many overlapping alignments whose pairwise bit products $X_i Y_j$ are algebraically coupled rather than independent.

  \item \textbf{Communication complexity.}
  When Alice holds $X$ and Bob holds $Y$ separately, transmitting the shorter string $Y$ in full costs $m = \Theta(n^{2/3})$ bits at the threshold.
  How many bits must Alice and Bob actually transmit to achieve a given detection error?
  Moreover, because optimal testing at a fixed weight $u$ only requires the single comparison bit indicating whether $L > u$, can non interactive summaries or back and forth interaction avoid revealing the numerical value of $L$ itself and save communication?

  \item \textbf{Fast distinguisher.}
  Computing $Z(X,Y)$ exactly by dynamic programming requires $O(nm)$ arithmetic operations, which is $O(n^{5/3})$ at $m = \Theta(n^{2/3})$ and even larger above it.
  Can a deterministic algorithm achieve the exact minimum detection error $R_{n,m}(u)$ at $m = O(n^{2/3})$, and the exact exponential error decay above $n^{2/3}$, far faster than $O(nm)$?

  \item \textbf{Two open problems in information theory and combinatorics.}
  The same embedding count $Z(X,Y)$ governs two standing open problems: determining the exact leading cubic constant of the mutual information rate for a uniform binary string passed through a deletion channel keeping each bit independently with small probability $p \to 0$~\cite{Sun26}, and testing Conjecture~23 of Janson and Szpankowski~\cite{JS21}, which predicts that for a fixed pattern $Y$ of length $m = o(n)$ in a random text $X$, both $Z(X,Y)$ and $\log Z(X,Y)$ are asymptotically Gaussian at a prescribed variance scale.
\end{enumerate}

% ---------------------------------------------------------------------
\subsection{Our Contributions}\label{sec:contrib}

We resolve all four questions across the sparse regime $m = o(n)$ through a unified framework connecting orthogonal polynomial expansions, continuum stochastic heat limits, distributed communication lower bounds, and fast deterministic algorithms.
Below we present simplified informal versions of our main theorems, summarized in Table~\ref{tab:summary}; full formal statements appear in the corresponding sections.

Our first main result pins down the exact statistical phase diagram governed by the dimensionless parameter $T = m^3/(n(n-m))$, which satisfies $T = (1+o(1))\,m^3/n^2$ when $m = o(n)$.
Along with the minimum detection error $R_{n,m}(u)$, we also determine the mutual information between $X$ and $Y$ in the correlated world, $I_{n,m} = I_{\PP}(X;Y) = \EE_{\QQ}[L\log L]$, measured in nats using the natural logarithm throughout.
Across $m \to \infty$ with $m = o(n)$, the problem splits into three regimes: below $n^{2/3}$ the two worlds are indistinguishable with exact vanishing rates; right at $m = (c + o(1)) n^{2/3}$ the likelihood ratio $L$ converges to a universal random variable $\cW_t$ governed by the stochastic heat equation, even conditioned on either string; and above $n^{2/3}$ the minimum detection error decays exponentially at an exact rate.

\begin{informaltheorem}[Minimum detection error across regimes; see Theorems~\ref{thm:limit} and~\ref{thm:sharp}]\label{infthm:sharp}
Let $m \to \infty$ with $m = o(n)$, and set $T = m^3/(n(n-m))$.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{When $m = o(n^{2/3})$, so that $T \to 0$:} The two worlds are indistinguishable, with total variation distance $\TV(\PP,\QQ) = (1+o(1))\,T^{1/4}/(2\pi^{1/4})$ and mutual information $I_{n,m} = (1+o(1))\,\sqrt{\pi T}/4$.
  \item \emph{When $m = (c + o(1))n^{2/3}$ for a constant $c > 0$, so that $T \to t = c^3$:} Partial detection is possible at every threshold $u > 0$. Under $\QQ$, the likelihood ratio $L$ converges in distribution and second moment, even conditioned on $X$ or on $Y$, to a strictly positive atomless limiting distribution $\cW_t$ governed by the stochastic heat equation, pinning down the minimum detection error as $R_{n,m}(u) \to R_t(u) = \EE[\min(\cW_t, u)] \in (0, \min(1, u))$ and the mutual information as $I_{n,m} \to \cI(t) = \EE[\cW_t\log \cW_t]$.
  \item \emph{When $m = \omega(n^{2/3})$, so that $T \to \infty$:} Reliable detection is possible, with exact exponential error decay $-\log R_{n,m}(1) = (1+o(1))\,T/(36\sqrt{3})$ and mutual information $I_{n,m} = (1+o(1))\,T/12$.
\end{enumerate}
\end{informaltheorem}

Next, we turn to the distributed setting in which Alice holds $X$ and Bob holds $Y$ in separate locations and must transmit bits to distinguish the two worlds.
With zero transmitted bits, trivially outputting a constant guess achieves detection error $\min(1, u)$.
At $m = (c + o(1)) n^{2/3}$, we establish a sharp communication dichotomy at $D_0 = \Theta(n^{1/3})$ bits, matching the number of alignment uncertainty blocks along $Y$: beating trivial guessing up to any constant gap above the minimum error takes $\Theta(n^{1/3})$ bits, whereas closing the gap to zero at even one fixed threshold $u > 0$ requires $\omega(n^{1/3})$ worst case bits even with unlimited back and forth interaction.
Moreover, without back and forth interaction, matching optimal error at a single threshold $u > 0$ forces the messages to reveal the numerical value of $L$ itself, automatically yielding optimal error at every threshold.

\begin{informaltheorem}[Communication complexity, revealing $L$, and interaction; see Theorems~\ref{thm:comm} and~\ref{thm:interactive}]\label{infthm:comm}
Suppose Alice holds $X$ and Bob holds $Y$ separately.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Beating trivial guessing at $m = (c + o(1))n^{2/3}$:} Achieving detection error at most $r$ for any constant $r \in (R_t(u), \min(1, u))$, equivalently within any constant gap $\varepsilon \in (0, \min(1, u) - R_t(u))$ of the minimum detection error $R_t(u)$, takes $\Theta(n^{1/3})$ transmitted bits. This is achievable deterministically by simultaneous one round messages and necessary even for arbitrary round randomized interactive protocols.
  \item \emph{Matching optimal error at $m = (c + o(1))n^{2/3}$:} Asymptotically matching the minimum detection error $R_t(u)$ at even one fixed threshold $u > 0$ requires $\omega(n^{1/3})$ worst case total bits, even with arbitrary round interaction.
  \item \emph{Forced recovery of $L$ without interaction:} In simultaneous or one way protocols, asymptotically matching $R_t(u)$ at a single fixed threshold $u > 0$ forces mean square recovery of the numerical value of $L$ itself, yielding optimal error at every threshold $u' > 0$, together with $\omega(n^{1/3})$ mutual information per constrained sender.
  \item \emph{Supercritical error exponent at $m = \omega(n^{2/3})$:} For any fixed $\alpha \in (0,1)$, achieving equal weight detection error at most $\exp(-\alpha\,T/(36\sqrt{3}) + o(T))$ takes $\Theta_\alpha(Tn/m)$ transmitted bits per party, with a simultaneous upper bound and a one way lower bound.
\end{enumerate}
\end{informaltheorem}

In the centralized setting where both $X$ and $Y$ are given as input, exact dynamic programming computes $L$ in $O(nm)$ arithmetic operations, and even restricting exact dynamic programming to a typical diagonal band still costs $\tO(m^2)$ operations when $m = \omega(n^{2/3})$.
Our third main result gives deterministic algorithms that achieve the exact minimum detection error in $\tO(n)$ bit operations up to and slightly beyond $m = O(n^{2/3})$, and achieve the exact supercritical exponential error rate in $\tO(n + T^2)$ bit operations, which remains $\tO(n)$ all the way up to $m = O(n^{5/6})$.

\begin{informaltheorem}[Fast deterministic distinguishers; see Theorem~\ref{thm:algs}]\label{infthm:algs}
Let $m \to \infty$ with $m = o(n)$ and $T = m^3/(n(n-m))$.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item For $m = O(n^{2/3})$, and more generally whenever $T \le 10^{-3}\log\sqrt{m}$, a deterministic bucket count dynamic program runs in $\tO(n)$ bit operations and asymptotically achieves the minimum detection error at every positive rational threshold $u$ of polylogarithmic bit length.
  \item For $m = \omega(n^{2/3})$, a deterministic path maximum algorithm runs in $\tO(n + T^2)$ bit operations and achieves the exact optimal equal weight error $\exp(-T/(36\sqrt{3}) + o(T))$.
\end{enumerate}
\end{informaltheorem}

As detailed in Remark~\ref{rem:scope}, the untruncated bucket count recursion is exact at every finite length with no minimum length startup cutoff, whereas the supercritical path maximum algorithm is a purely asymptotic complexity result that falls back on a simple linear word time diagonal band test below a large dyadic threshold.

Finally, our supercritical mutual information limit and conditional critical limit resolve two open problems in information theory and analytic combinatorics.

\begin{informaltheorem}[Two open problems; see Theorems~\ref{thm:deletion}, \ref{thm:js-A}, and Corollary~\ref{cor:js-B}]\label{infthm:open}
The following two consequences follow from our supercritical and critical limits:
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Uniform input binary deletion channel rate:} When a uniformly random binary string passes through a deletion channel keeping each bit independently with probability $p \to 0$, the surviving information rate per bit satisfies $I_*(p) = (1+o(1))\,p^3/12$ nats per bit, resolving the binary leading constant question of Sun~\cite[Sec.~V]{Sun26}, who asked whether the exact leading constant exists and is strictly below $1/4$.
  \item \emph{Refutation of Conjecture~23 of Janson and Szpankowski~\cite{JS21}:} At $m = (c + o(1))n^{2/3}$, we construct two deterministic binary pattern families with genuinely distinct limiting distributions, namely the explicit alternating pattern whose count has a log normal limit at constant variance despite vanishing linear projection variance $\beta_{n,y} = o(1)$, and deterministic stochastic heat equation patterns whose count converges to $\cW_{c^3}$. Together these refute both the normal and log normal predictions of Conjecture~23 of~\cite{JS21}.
\end{enumerate}
\end{informaltheorem}

All of our main statistical, algorithmic, communication, and deletion rate results also generalize directly to the noisy setting where each surviving bit is independently flipped after deletion and to general retention densities $p \in (0,1)$.
To keep the main exposition focused on the noiseless model, we defer the formal statement of this noisy extension to Theorem~\ref{thm:noisy} in Section~\ref{sec:notation}.

\input{tab/summary}

% ---------------------------------------------------------------------
\subsection{Impact and Open Directions}\label{sec:impact}

Beyond resolving single trace detection across the full sparse regime, our results carry implications across four connected areas.
In cryptography and information theory, single trace detection serves as the sharp information theoretic benchmark for deletion robust watermarking and zero bit pseudorandom error correcting codes, pinning down both the exact error decay and the minimum compressed key size needed to detect a single random deletion trace; simultaneously, our supercritical mutual information limit settles the exact cubic rate constant $p^3/12$ for uniform inputs over the binary deletion channel.
In distributed statistics and communication complexity, the contrast between Theorems~\ref{thm:comm} and~\ref{thm:interactive} uncovers a new structural phenomenon: under non interactive summaries, matching optimal error at a single threshold forces full recovery of the continuous likelihood ratio, whereas two rounds of interaction break this rigidity without reducing worst case total communication.
In probability and combinatorics, our conditional transfer theorem shows that the rank one binary sign grid $(X_i Y_j)$ still falls into the universal stochastic heat equation and Airy class inside the diagonal alignment strip, overturning the conjectured Gaussian scaling for deterministic hidden word counts.

Several natural directions remain open for future work, discussed in detail in Section~\ref{sec:open}.
For interactive communication at criticality, our lower bound governs worst case total bits, leaving open whether expected communication length or information complexity must also grow strictly faster than $n^{1/3}$, and whether the supercritical $\Omega_\alpha(T/p)$ lower bound extends to interactive protocols.
Algorithmically, it remains open whether $\tO(n)$ bit operations suffice to attain the exact supercritical exponent beyond $m = O(n^{5/6})$ throughout all $m = o(n)$, and whether cutoff free practical algorithms can match these bounds at moderate lengths.
Finally, determining whether a constant multiple of $T/p$ bits suffices for the full supercritical exponent, and extending our sharp constants to nonbinary alphabets and non uniform input distributions, remain compelling open problems.

% ---------------------------------------------------------------------
\subsection{Related Work}\label{sec:related}

Trace reconstruction~\cite{DOS17,NP17,HPPZ20} infers an unknown input string from many independent deletion traces, whereas we observe the source string and a \emph{single} trace and test whether they belong to the correlated or independent world.
Pure subsequence containment~\cite{DR21} rarely helps when $m = o(n)$ because a greedy scan succeeds in both worlds.
Most closely related to our detection problem, Alencar, Moreira, and Silva~\cite[App.~A, Lemmas~9, 11, 14--15]{AMS26} established the qualitative distinguishability threshold across $m = \Theta(n^{2/3})$ in their study of ordered Hayden and Preskill recovery.
Our work determines the exact critical limiting distribution, full minimum detection error curve, exact supercritical error exponent, $\tO(n)$ and $\tO(n+T^2)$ deterministic algorithms, and distributed communication complexity.

While deletion channel capacity optimizes over input distributions and scales as $\Theta(p)$ as $p \downarrow 0$~\cite{MD06,Che19,AD26}, the rate achieved by uniform independent fair inputs behaves quite differently.
Isik, Pernice, and Weissman~\cite{IPW22} studied the uniform input rate, and Jeong and Pernice~\cite{JP26} introduced the same random subsequence model to analyze fixed density free energies and uniform code rates, establishing positivity, introducing the marked gap decomposition~\cite[Lem.~4.1]{JP26} on which we build to derive our exact closed form and two step recurrence, and determining the exact log expected correlated count~\cite[Thm.~1.3]{JP26}, whose small $p$ expansion yields an $O(p^3)$ upper bound.
Sun~\cite[Sec.~IV]{Sun26} explicitly analyzed the cubic regime and established the matching $\Theta(p^3)$ order for fair bits and general finite alphabet sources using quantized starting positions to control boundary entropy.
Theorem~\ref{thm:deletion} resolves the exact binary constant $I_*(p) = (1+o(1))\,p^3/12$ nats per input bit for uniform fair inputs, answering Question~1 in~\cite[Sec.~V]{Sun26}.

Detecting a random subsequence is also an \emph{ordered} analogue of unlabeled correlation testing, such as correlated databases and unlabeled random graphs~\cite{WXY23,EH23}, where the pairing between coordinates is hidden.
For paired labeled correlated samples, Hadar et al.~\cite{HLPS19} studied the communication complexity of correlation estimation and Sahasranand and Tyagi~\cite{ST18,ST20} applied hypercontractivity to distributed independence testing.
In our unlabeled ordered setting, we combine a degree by degree operator norm bound with Boolean hypercontractivity~\cite{ODo14} for the one way $\Theta(D_0)$ threshold, develop a Gaussian integration by parts and Fourier uniqueness kernel recovery argument coupled with disjoint sliding windows for forced recovery of $L$ and the $\omega(D_0)$ mutual information lower bound without interaction, and combine the interactive Gaussian relative entropy bound of~\cite[Cor.~1, (72)]{HLPS19} with a pathwise decision boundary gradient and conditional Gaussian linearization to establish the interactive lower bounds of Theorem~\ref{thm:interactive}.

On the probabilistic and combinatorial side, our continuum limit builds on intermediate disorder theory for $1{+}1$ dimensional directed polymers~\cite{AKQ14,AKQ14cont,CSZ17}, the Airy one point identities of Borodin and Gorin~\cite{BG16} and Gorin and Sodin~\cite{GS18}, and the fractional moment asymptotics of Das and Tsai~\cite{DT21}.
Appendix~\ref{sec:airy} gives a short two point intensity derivation of the fractional moments, mutual information, and fixed threshold error prefactor, and our main technical work transfers these continuum properties back to discrete statistical experiments.
Berger and Legrand~\cite{BL22} also study polymer disorder generated from two strings; in our binary sign model, every $2\times 2$ rectangle product equals $1$, which we handle via conditional covariance estimates inside the diagonal strip.
Finally, Janson and Szpankowski~\cite[\S\S 2.1--2.2, 4.1, 5]{JS21} studied hidden word counts for large deterministic binary patterns and posed Conjecture~23 predicting asymptotic normality or log normality; Corollary~\ref{cor:js-B} and Theorem~\ref{thm:js-A} establish two distinct critical distributions at $m = (c + o(1)) n^{2/3}$ that refute both prescribed normalizations in Conjecture~23.

% ---------------------------------------------------------------------
\subsection{High Level Roadmap}\label{sec:intuition}

Before turning to the technical overview in Section~\ref{sec:overview}, we connect the collision intuition above to the exact algebraic, physical, and algorithmic mechanisms behind our results so that readers from any background can follow the proof architecture.

Quantifying the surplus of embeddings created by the true hidden alignment $A^*$ yields the exact identity in Section~\ref{sec:transfer-curve}:
\[
  \EE_{\PP}[Z(X,Y)] = \mu_n\,\EE_{\QQ}[L^2] = \mu_n\,\EE[2^K],
\]
where $K = |\{j \in [m] : A(j) = A'(j)\}|$ counts the number of shared indices between two independent uniformly random alignments $A$ and $A'$.
Setting $p = m/n$, the typical sideways spread $w = \sqrt{m(1-p)}$ in $Y$, and $T = m^3/(n(n-m))$, the gap calculation above shows that every alignment stays inside a diagonal strip of vertical width $\Theta(w)$ around the line $j = pi$, depicted in Figure~\ref{fig:strip}(a), and gives $\EE[K] = \Theta(\sqrt{T})$.
Thus $T$ is the exact dimensionless signal parameter governing all three regimes: $T \to 0$ below $n^{2/3}$, $T \to t = c^3$ right at $m = (c + o(1)) n^{2/3}$, and $T \to \infty$ above $n^{2/3}$.

This same diagonal strip explains why the stochastic heat equation enters a discrete string matching problem.
As the index $j$ of $Y$ advances from $0$ to $m$, rescaled to time $s = j/m \in [0,1]$, an alignment's normalized sideways displacement $x = (pi - j)/w$ executes a random walk pinned at $x = 0$ at $s = 0$ and $s = 1$.
If we temporarily ignore the bit values $X$ and $Y$, counting increasing alignments follows Pascal's triangle, whose macroscopic density spreads sideways according to the standard heat equation $\partial_s g = \tfrac{1}{2}\partial_{xx} g$.
Putting the bits back in, an alignment matches $Y$ if and only if all $m$ bits agree simultaneously, so we can write $L = \EE_A \prod_{j=1}^m (1 + X_{A(j)} Y_j)$, where each factor $1 + X_i Y_j = 2\1_{\{X_i = Y_j\}}$ multiplies the path weight by $2$ on a match and kills the path on a mismatch.
Although the sign grid $(X_i Y_j)$ has rank one, inside the narrow $\Theta(w)$ diagonal strip its macroscopic averages behave like independent space time white noise $\xi(s,x)$.
Over an infinitesimal step, the total weight $\cZ(s,x)$ of paths arriving at $(s,x)$ both diffuses sideways via $\tfrac{1}{2}\partial_{xx}\cZ$ and gets multiplied by the local random noise via $+\cZ\,\xi$, yielding the $1{+}1$ dimensional stochastic heat equation~\eqref{eq:SHE}.

Our statistical proofs build on this picture in three clean stages.
First, computing $\EE_{\QQ}[L^2] = \EE[2^K]$ exactly in Appendix~\ref{sec:overlaps} identifies $T$, proves indistinguishability for $T \to 0$ via the Cauchy and Schwarz bound $\TV(\PP,\QQ) \le \tfrac{1}{2}\sqrt{\EE_{\QQ}[L^2] - 1}$, and controls all higher order terms uniformly.
Second, because $\EE_{\QQ}[L^2] > 1$ does not by itself rule out a heavy upper tail concentrated on a rare event, Section~\ref{sec:transfer-curve} and Appendix~\ref{sec:transfer} establish full convergence in distribution $L \Rightarrow \cW_t$, even conditioned on $X$ or $Y$, proving genuine partial detection and the exact error curve $R_t(u) = \EE[\min(\cW_t, u)]$.
Third, when $T \to \infty$, connecting $\cW_t$ to the Airy point process in Appendix~\ref{sec:airy} and partitioning $X$ into blocks with rounded cuts in Appendix~\ref{app:super} pins down the exact fractional moment exponent, yielding both $-\log R_{n,m}(1) = (1+o(1))\,T/(36\sqrt{3})$ and the deletion channel rate $I_*(p) = (1+o(1))\,p^3/12$ in Section~\ref{sec:super}.

Finally, a three bit toy example illustrates why single threshold communication rigidity in Informal Theorem~\ref{infthm:comm}(3) is genuinely surprising.
Take $n = 3$ and $m = 1$, and suppose Alice sends only the single majority bit of $X$ while Bob sends his single bit $Y$.
In binary notation, $X = 000$ and $X = 001$ yield likelihood ratios $2$ and $4/3$ when $Y = 0$; both call for declaring the correlated world at threshold $u = 1$, yet they demand opposite decisions at $u = 5/3$.
In small finite samples, non interactive encoders targeting one threshold $u$ can thus discard information needed for other thresholds.
At the critical scale $m = (c + o(1)) n^{2/3}$, however, this flexibility disappears completely: any simultaneous or one way protocol that asymptotically matches $R_t(u)$ at even a single fixed threshold $u > 0$ must implicitly reconstruct the entire numerical value of $L$.

The rest of the paper is organized so that the main body proceeds directly to the proofs of all headline theorems, while technical proofs of supporting lemmas are deferred to the appendices.
Section~\ref{sec:overview} presents a self contained technical overview of the major constructions and proofs, setting aside corner cases to highlight the core mechanisms.
Section~\ref{sec:notation} collects recurring notation and states the noisy extension (Theorem~\ref{thm:noisy}).
Section~\ref{sec:detection} proves our statistical phase diagram and uniform input deletion channel rate (Theorems~\ref{thm:limit},~\ref{thm:sharp}, and~\ref{thm:deletion}), Section~\ref{sec:comm} proves our communication complexity, forced recovery, and interactive lower bound theorems (Theorems~\ref{thm:comm} and~\ref{thm:interactive}), Section~\ref{sec:algs} constructs and analyzes our deterministic distinguishers (Theorem~\ref{thm:algs}), Section~\ref{sec:hidden} establishes our two hidden word counterexamples (Corollary~\ref{cor:js-B} and Theorem~\ref{thm:js-A}), and Section~\ref{sec:open} discusses open problems.
Appendices~\ref{sec:overlaps} through~\ref{app:hidden} contain all deferred technical proofs, implementation details, and the supercritical communication analysis.

%% file: tab/summary.tex
\begin{table}[t]
\centering
\caption{Overview of our main results across the three sparse regimes ($m \to \infty$, $m = o(n)$, $T = m^3/(n(n-m))$, $D_0 = \Theta(n^{1/3})$ at criticality). See Theorem~\ref{thm:noisy} for independent bit flips and general densities, and Proposition~\ref{prop:prefactor} for the sub logarithmic prefactor.}
\label{tab:summary}
\vspace{4pt}
\footnotesize
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.65cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{2.95cm}>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
\textbf{Regime} & \textbf{Detection \& Information} & \textbf{Deterministic Time} & \textbf{Communication} \\
\midrule
\textbf{Subcritical}\newline $m = o(n^{2/3})$\newline ($T \to 0$)
  & Indistinguishable ($R_{n,m}(1) \to 1$)\newline $\TV = (1+o(1))\,T^{1/4}/(2\pi^{1/4})$\newline $I_{n,m} = (1+o(1))\,\sqrt{\pi T}/4$
  & $\tO(n)$ bucket DP
  & $0$ bits (trivial guessing optimal) \\
\addlinespace[5pt]
\textbf{Critical}\newline $m = (c+o(1)) n^{2/3}$\newline ($T \to t = c^3$)
  & $L \Rightarrow \cW_t$ (SHE), cond.\ on $X$ or $Y$\newline $R_{n,m}(u) \to R_t(u)$,\; $I_{n,m} \to \cI(t)$\newline Two hidden word laws (Sec.~\ref{sec:hidden})
  & $\tO(n)$ bucket DP\newline (optimal for all $u$;\newline no startup cutoff)
  & Fixed gap: $\Theta(n^{1/3})$ bits\newline Optimal at one $u$: $\omega(n^{1/3})$ bits\newline No interaction: reveals $L$ \\
\addlinespace[5pt]
\textbf{Supercritical}\newline $m = \omega(n^{2/3})$\newline ($T \to \infty$)
  & $-\log R_{n,m}(1) = (1+o(1))\,T/(36\sqrt{3})$\newline $I_{n,m} = (1+o(1))\,T/12$\newline $I_*(p) = (1+o(1))\,p^3/12$
  & $O(n)$ word ops (consistent)\newline $\tO(n + T^2)$ bit ops (exact exponent)
  & $\alpha$ fraction: $\Theta_\alpha(T/p)$ bits\newline Full exponent: $\omega(T/p)$ bits \\
\bottomrule
\end{tabular}
\end{table}

%% file: sec/2overview.tex
% =====================================================================
% SECTION 2: TECHNICAL OVERVIEW
% =====================================================================
\section{Technical Overview}\label{sec:overview}

\todo{Reorganization suggestion: Section~\ref{sec:notation} (Preliminaries, Notation, and the Noisy Model) defines many symbols used throughout this overview. Consider moving Section~\ref{sec:notation} before Section~\ref{sec:overview} so readers see all parameters before reading the proof overview.}

We now outline the major theoretical constructions and proof ideas behind our main results.
To keep the exposition accessible to a broad audience, we focus throughout this section on the core noiseless sparse setting with $m = o(n)$ and set aside lower order truncation details, startup cutoffs, and bit precision bookkeeping, which are handled in full generality, including independent bit flips and arbitrary retention densities, in Sections~\ref{sec:detection} through~\ref{sec:hidden} and Appendices~\ref{sec:overlaps} through~\ref{app:hidden}.

Our proofs follow three tightly connected arcs:
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \textbf{Overlap moments and white noise transfer (Section~\ref{sec:ov-transfer}):} an exact combinatorial recurrence controls all orders of the likelihood expansion uniformly, and a conditional Lindeberg comparison bridges the rank one sign grid $(X_i Y_j)$ to continuum space time white noise, identifying $\cW_t$ and explaining why coarse bucket counts suffice for $\tO(n)$ critical detection.
  \item \textbf{Communication complexity, forced recovery of $L$, and interaction (Section~\ref{sec:ov-comm}):} Boolean hypercontractivity establishes the $\Theta(n^{1/3})$ threshold; without interaction, our Kernel Recovery Lemma expands optimal testing at a single threshold to full recovery of $L$ and $\omega(n^{1/3})$ mutual information; and for interactive protocols, a decision boundary gradient and conditional Gaussian linearization establish the $\omega(n^{1/3})$ worst case lower bound even when $L$ is discarded.
  \item \textbf{Supercritical exponent, fast path testing, deletion rate, and hidden words (Sections~\ref{sec:ov-super} and~\ref{sec:ov-info}):} a margin restoration technique lifts the critical Airy moments to the supercritical fractional moment exponent $\Lambda(\theta) = (\theta^3 - \theta)/24$, driving the error exponent $1/(36\sqrt{3})$, the deletion channel constant $1/12$, and the $\tO(n + T^2)$ path maximum algorithm, while the critical machinery produces our two hidden word counterexamples.
\end{enumerate}

% ---------------------------------------------------------------------
\subsection{Exact Overlaps, White Noise Transfer, and Airy Moments}\label{sec:ov-transfer}

Our starting point is an exact orthogonal decomposition of the likelihood ratio $L$.
Because an alignment $A$ matches $Y$ if and only if all $m$ bits match simultaneously, writing each match indicator as $2\1_{\{X_i = Y_j\}} = 1 + X_i Y_j$ and expanding the product over all $r$ element subsets of indices $J = (j_1 < \dots < j_r)$ in $[m]$ and $I = (i_1 < \dots < i_r)$ in $[n]$ yields
\begin{equation}\label{eq:walsh-ov}
  L = \EE_A \prod_{j=1}^m (1 + X_{A(j)} Y_j) = 1 + \sum_{r=1}^m \sum_{I,J} p_{I,J} X_I Y_J, \qquad p_{I,J} = \Pr[A(J) = I],
\end{equation}
where $X_I = \prod_{i \in I} X_i$ and $Y_J = \prod_{j \in J} Y_j$ are multilinear sign monomials, often called Walsh characters in Boolean analysis.
Because any pair of equal sized subsets $(I,J)$ fixes a \emph{unique} strictly increasing matching $A(j_\ell) = i_\ell$, every pair $(I,J)$ produces a distinct orthonormal monomial under $\QQ$.
Letting $K = |\{j \in [m] : A(j) = A'(j)\}|$ count shared indices between two independent alignments $A$ and $A'$, orthogonality gives the exact order $r$ energy $b_r = \sum_{I,J} p_{I,J}^2 = \EE\binom{K}{r}$ and the full second moment $\EE_{\QQ}[L^2] = \sum_{r=0}^m b_r = \EE[2^K]$.

At criticality $T \to t$, every fixed order $r \ge 1$ contributes a nonnegligible share of $\EE_{\QQ}[L^2]$.
Estimating the high order tail directly by approximating each probability $p_{I,J}$ pointwise would run into delicate boundary estimates whenever two indices nearly collide.
We bypass this entirely through a combinatorial generating function argument in Appendix~\ref{sec:overlaps}.
Marking $r$ common matched pairs splits the remaining coordinates of $A$ and $A'$ into $r + 1$ independent unmarked gaps~\cite[Lem.~4.1]{JP26}, each governed by the bivariate generating series
\[
  G(u,z) = \sum_{l,k \ge 0} \binom{l+k}{k}^2 u^l z^k = \big((1 - u - z)^2 - 4uz\big)^{-1/2}.
\]
Extracting the appropriate coefficient via the Chu and Vandermonde identity gives an exact closed form for every $b_r$ and the simple two step recurrence of Lemma~\ref{lem:overlap},
\[
  \frac{b_{r+2}}{b_r} \le \frac{T}{2(r+1)}.
\]
This single inequality controls all high order tails uniformly across all $1 \le m < n$, immediately yielding the limiting second moment $\EE_{\QQ}[L^2] \to \Mom_2(t) = \int_0^\infty e^{\sqrt{tz}-z}\,\mathrm{d}z$ at criticality and $\log\EE_{\QQ}[L^2] = (1+o(1))\,T/4$ in the supercritical regime.
Moreover, because the exact discrete $L^2$ norms converge to the continuum Brownian bridge norms $c_r = \Gamma(1+r/2)/r! = \|\psi_r\|_2^2$, Scheff\'e's lemma automatically upgrades elementary Stirling approximations on the interior of the simplex into full $L^2$ kernel convergence $g_{n,r} \to \psi_r$ on the space time strip $\Omega = (0,1] \times \RR$, where $\psi_r$ is the joint transition density of a Brownian bridge passing through $r$ space time points.

\input{fig/strip}

Equation~\eqref{eq:walsh-ov} looks superficially like the chaos expansion of a $1{+}1$ dimensional directed polymer in an independent random environment~\cite{AKQ14,CSZ17}.
Directly replacing the sign array $(X_i Y_j)$ with independent random signs, however, is mathematically invalid: although the entries $X_i Y_j$ are pairwise independent under $\QQ$, the matrix $(X_i Y_j)$ has rank one, so the product around every $2 \times 2$ rectangle equals $1$ deterministically.
On a full product rectangle $I \times J$, the normalized sum therefore factors into a non Gaussian product of two independent normals rather than a single Gaussian.

The geometric reason white noise still emerges is that random alignments stay inside a thin diagonal strip of width $\Theta(w)$ around $j = pi$, shown in Figure~\ref{fig:strip}.
When we partition $\Omega$ into small space time squares $B$ and approximate $L$ by a finite degree multilinear polynomial $P_0 = \cP(Z)$ in the normalized box sums $Z_B$ over time separated squares, each square $B$ cuts a narrow diagonal band across the $(i,j)$ grid.
The resulting coefficient matrix $B'$ for $Z_B = X^\top B' Y$ has unit Frobenius norm yet vanishing operator norm $O(w^{-1/2})$, meaning its spectrum spreads evenly across $\Theta(w)$ singular values rather than concentrating in rank one.

To turn this observation into a quantitative comparison in $2$ Wasserstein distance, meaning the root mean squared distance under an optimal coupling of two distributions, we proceed in two clean steps while conditioning on Bob's entire string $Y$ in Appendix~\ref{sec:transfer}.
First, we replace Alice's signs $X_1, \dots, X_n$ one at a time by independent standard Gaussians using the Lindeberg replacement method; because time separated squares touch disjoint index intervals, $P_0$ is multilinear of low degree and enjoys fourth moment hypercontractivity, keeping the replacement error polynomially small in $w$ uniformly over test functions depending on $Y$.
Second, once $X$ is Gaussian, the box vector $(Z_B)_B$ conditioned on $Y$ is \emph{exact} multivariate Gaussian with covariance matrix $\Sigma_{BC} = Y^\top (B')^\top C' Y$.
Because $\|B'\|_\op^2 = O(1/w)$, every off diagonal covariance entry has vanishing variance, so $\Sigma$ concentrates tightly around the identity matrix $I$ in Frobenius norm.
Pinsker's inequality then compares $\mathcal{N}(0,\Sigma)$ directly to independent standard normals before applying $\cP$, proving that $L$ converges to $\cW_t$ in distribution and second moment even conditioned on $Y$, and by symmetry even conditioned on $X$.
Furthermore, rounding $pi$ down to $\lfloor pi \rfloor$ when assigning lattice pairs to grid squares ensures that $P_0$ depends on $X$ solely through coarse bucket counts, which directly powers our $\tO(n)$ critical algorithm below.

Finally, to analyze $\cW_t$ at large $t$ in Appendix~\ref{sec:airy}, we invoke the one point representation of Borodin and Gorin~\cite{BG16} and Gorin and Sodin~\cite{GS18}, which realizes $\cW_t$ in distribution as an infinite sum $\sum_i V_i$ of exponentially weighted random variables $V_i = d_t e^{b_t \alpha_i} E_i$, where $(\alpha_i)$ is the Airy$_2$ point process and $(E_i)$ are independent mean one exponentials.
Intuitively, because the Airy points form a determinantal point process, they repel each other, so the two point intensity is at most the product of one point intensities.
At large $t$, the sum $\sum_i V_i$ is therefore dominated by its single largest term $V_{i^*}$.
Using only the normalization $\EE[\cW_t] = 1$ and this repulsive two point bound, retaining the maximum summand immediately yields both the exact fractional moment exponent $\lim_{t\to\infty} t^{-1}\log \EE[\cW_t^\theta] = \Lambda(\theta) = (\theta^3 - \theta)/24$ for $\theta \in (0,1)$ and the large $t$ mutual information asymptotic $\cI(t) = t/12 + O(\log t)$.

% ---------------------------------------------------------------------
\subsection{Communication Complexity, Forced Recovery of \texorpdfstring{$L$}{L}, and Interaction}\label{sec:ov-comm}

We next outline our distributed communication results in Section~\ref{sec:comm}, contrasting non interactive summaries in Figure~\ref{fig:rigidity} with arbitrary round interactive protocols.

At criticality $m = (c + o(1)) n^{2/3}$, the natural communication scale is $D_0 = m/w = \Theta(n^{1/3})$ bits, equal to the number of $\Theta(w)$ sized uncertainty blocks along $Y$.
For the upper bound, partitioning $Y$ into blocks of length $\delta_0 w$ and $X$ into matching blocks of length $\delta_0 w/p$ produces roughly $D_0/\delta_0$ blocks per party.
Quantizing each normalized block sum to a fixed finite alphabet lets Alice and Bob send $O_{c,\varepsilon}(D_0)$ deterministic simultaneous bits each so that a referee can reconstruct every box sum in the polynomial approximation of $L$ and get within any fixed error gap $\varepsilon > 0$ of $R_t(u)$.

To prove that $\Omega(D_0)$ bits are necessary even in the stronger one way model, view the correlated channel as a conditional expectation operator $K$ mapping functions of the sender's string $Z$ to functions of the other string $Z'$.
Because a random alignment smears coordinates across a window of width $\Theta(w)$, Schur's test shows that $K$ contracts every degree $r$ Walsh polynomial in operator norm by at least $p^{r/2}$.
Boolean hypercontractivity~\cite{ODo14} then translates this contraction into a second moment bound for any $b$ bit message:
\[
  \EE_{\QQ}[L_{\mathrm{msg}}^2] \le 2^{2bp/(1+p)}.
\]
Since $p D_0 = \sqrt{T} = \Theta(1)$ at criticality, any message of $o(D_0)$ bits drives $\EE_{\QQ}[L_{\mathrm{msg}}^2]$ to $1$ and erases all statistical signal, forcing $\TV = o(1)$.
A short truncation of the posterior density extends this same conclusion to any message with mutual information $o(D_0)$.

\input{fig/rigidity}

Why does asymptotically matching the minimum detection error at \emph{even one} fixed threshold $u > 0$ require $\omega(D_0)$ bits, and why does it force non interactive protocols to reveal the numerical value of $L$ itself?
Suppose a simultaneous or one way protocol matches $R_t(u)$ up to $o(1)$ at a single cost $u > 0$, with constrained sender $Z$ and message $\cM_Z$, and grant the receiver full access to the other string $Z'$.
Because $\cW_t$ has no point mass at $u$, matching optimal error forces the protocol to recover the binary decision indicator $I_{n,u} = \1_{\{L > u\}}$ accurately in mean square.
Now project $I_{n,u}$ onto functions \emph{linear} in the receiver's string $Z'$.
Orthogonal projection can only shrink mean squared error, so $\cM_Z$ must accurately predict the linear coefficient vector $c_n(Z) = \EE_{\QQ}[I_{n,u} Z' \mid Z]$, which converges to $M_n(f) Z$, where $f \in L^2(\Omega)$ is the first chaos kernel of the limiting decision $\1_{\{\cW_t > u\}}$ and $M_n(f)$ is its discretized matrix.

Recovering a single linear measurement $M_n(f) Z$ would be powerless if $f$ missed an entire band of spatial frequencies.
To rule this out, we use Gaussian integration by parts, also known as Malliavin calculus~\cite{Nua06}, on a smoothed version of $\1_{\{\cW_t > u\}}$ to prove two properties of $f$:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt, topsep=3pt]
  \item \emph{Gaussian spatial tails:} because the Brownian bridge kernels decay like Gaussians away from the diagonal, $f(s,x)$ decays super exponentially in $x$, which makes its spatial Fourier transform $\xi \mapsto \hat{f}(s,\xi)$ an entire analytic function for almost every time $s \in (0,1)$.
  \item \emph{Strictly positive spatial integral:} integrating a perturbation across all spatial positions collapses the heat semigroup and multiplies $\cW_t$ by a positive scalar, which combined with the positive density of $\cW_t$ near $u$ proves $\hat{f}(s,0) = \int_\RR f(s,x)\,\mathrm{d}x > 0$.
\end{itemize}
An entire analytic function that is nonzero at the origin can vanish on at most a discrete set, so $\hat{f}(s,\xi) \neq 0$ almost everywhere.
Because the receiver can freely reweight rows by continuous functions of time and shift rows spatially, the subspace of recoverable kernels is closed under time multiplication and spatial translation.
Fourier uniqueness therefore forces \emph{every} square integrable kernel $g \in L^2(\Omega)$ to be recoverable from $\cM_Z$ in mean square; this is our Kernel Recovery Lemma (Lemma~\ref{lem:kernel-rec}).

Once every kernel $g \in L^2(\Omega)$ is recoverable, both halves of Theorem~\ref{thm:comm}(2) follow in a few lines, as illustrated in Figure~\ref{fig:rigidity}.
Applying the lemma to indicator functions of space time boxes recovers every box sum in $L^2(\QQ)$, which recovers the polynomial approximation of $L$ and hence the entire numerical value of $L$, automatically giving optimal error at every threshold $u' > 0$.
Separately, applying the lemma to a single strip indicator shows that $\cM_Z$ predicts $\Theta(D_0)$ pairwise disjoint, and therefore mutually independent, window sums of $Z$ to vanishing mean squared error.
Because each rescaled binomial window sum behaves like a continuous Gaussian variable, describing each of $\Theta(D_0)$ independent copies to arbitrary precision $\delta \downarrow 0$ costs $\log(1/\delta)$ nats per copy, immediately forcing diverging mutual information $\omega(D_0)$.

Under arbitrary round interaction, however, full recovery of $L$ fails: in two rounds, Bob can simply send all of $Y$ to Alice, who returns only the single decision bit $\1_{\{L > u\}}$.
To prove that arbitrary round interactive protocols still require $\Omega(D_0)$ bits for any nontrivial advantage and $\omega(D_0)$ worst case total bits for single threshold optimality (Theorem~\ref{thm:interactive}), we develop a direct geometric obstruction on the decision boundary.
Differentiating the interactive Gaussian relative entropy bound of Hadar et al.~\cite[Cor.~1]{HLPS19} at correlation zero yields an interactive bilinear correlation inequality: no $b$ bit interactive protocol on independent vectors $(G_X, G_Y)$ can correlate with a bilinear form $G_Y^\top M G_X$ by more than $O(\sqrt{b+1}\,\|M\|_\op)$.
For part~1, isolating a single box bilinear form with operator norm $O(D_0^{-1/2})$ immediately forces $b_n = \Omega(D_0)$.
For part~2, the guiding idea is to zoom in around a crossing point where $\cW_t$ crosses the threshold $u$.
Near that crossing point, the nonlinear step function $\1_{\{\cW_t > u\}}$ linearizes into a half space test whose normal vector is the pathwise gradient $f_0 = \nabla \cW_t$ at the boundary.
Just as in the non interactive proof, $f_0$ has almost everywhere nonzero Fourier transform and therefore has effective rank far larger than $D_0$.
Clipping its singular values, freezing the low rank directions conditionally, and zooming into the crossing point along a deterministic shift produces a direct contradiction with any $O(D_0)$ worst case bit budget, summarized in the six step pipeline of Figure~\ref{fig:interactive}.

% ---------------------------------------------------------------------
\subsection{Supercritical Exponent, Margin Restoration, and Fast Algorithms}\label{sec:ov-super}

In the supercritical regime $m = \omega(n^{2/3})$, where $T \to \infty$, our goal is to prove the exact fractional moment limit $\lim T^{-1}\log \EE_{\QQ}[L^\theta] = \Lambda(\theta) = (\theta^3 - \theta)/24$ for all $\theta \in (0,1)$ (Theorem~\ref{thm:frac}), from which both the optimal error exponent and the deletion channel rate follow.
Partitioning $X$ into $k \approx T/B$ blocks of large constant critical time $B$ and applying concavity of $x \mapsto x^\theta$ immediately yields the lower bound $\Lambda(\theta)$, because averaging over unknown block boundaries can only increase $\EE_{\QQ}[L^\theta]$ compared to revealing them.

\input{fig/cuts}

Proving the matching upper bound is far more delicate.
Decomposing $L$ over exact cut points in $Y$ and applying subadditivity pays a logarithmic union bound penalty of $\Theta(\log(1/p))$ nats per block, which completely overwhelms the constant order block exponent $B\Lambda(\theta)$.
Following the quantization idea of Sun~\cite{Sun26}, we round block cut points to multiples of the natural fluctuation spacing $h \approx 1/p$.
This tames the number of cut paths across blocks, but introduces a new obstacle: each rounded block now sums over $h^2$ overlapping exact margin offsets at its left and right boundaries, and taking a naive maximum over those offsets would again lose a power of $h$.

We overcome this through \emph{typical margin restoration} in Appendix~\ref{app:super}.
Because an alignment loses memory over a short unit time buffer, we discard two short input margins at the ends of each block and keep only the middle input and the common retained output interval, which are disjoint across blocks for any fixed rounded path.
Grouping the unknown margin counts into width $h$ bins, we compare each bin pair against a single ordinary comparison block whose full likelihood $L'$ contains the product of the middle likelihood $L^{\mathrm{mid}}$ and two unit time margin likelihoods $L^-$ and $L^+$, as sketched in Figure~\ref{fig:cuts}(a).
Conditioning on the output $Y$ and the middle input, our conditional critical limit (Theorem~\ref{thm:transfer}) guarantees that almost every margin pair is typical, meaning $\EE_{X^\pm}[(L^\pm)^\theta \mid Y^\pm]$ is bounded below by a constant fraction of $\Mom_\theta(1)$.
Applying conditional Jensen's inequality with random probability weights proportional to $L^{\mathrm{mid}}$ then decouples the two independent margin inputs \emph{without requiring independence across different boundary decompositions}.
Each rounded block therefore costs only $O_\theta(\Mom_\theta(B))$, proving $\lim T^{-1}\log \EE_{\QQ}[L^\theta] = \Lambda(\theta)$.
Minimizing $\Lambda(\theta) = (\theta^3 - \theta)/24$ on $[0,1]$ at $\theta_* = 1/\sqrt{3}$ gives $\Lambda(\theta_*) = -1/(36\sqrt{3})$, which combined with an exponential tilting converse establishes $-\log R_{n,m}(1) = (1+o(1))\,T/(36\sqrt{3})$.

This same structural picture yields our two fast deterministic algorithms in Section~\ref{sec:algs}.
In the critical and sub logarithmic regime, we noted in Section~\ref{sec:ov-transfer} that the grid polynomial $P_0$ depends on $X$ solely through coarse bucket sums for buckets $h = \lfloor pi \rfloor$.
Orthogonal projection therefore implies that the exact likelihood $L_c = \EE_{\QQ}[L \mid \text{bucket counts}, Y]$ approximates $L$ to vanishing mean squared error.
Crucially, $L_c$ can be evaluated by an elementary dynamic program over the $m + 1$ buckets: extending index $j$ of $Y$ by $r$ symbols containing $v$ plus signs inside a bucket of size $N$ with $C$ plus signs simply multiplies the state weight by the exact hypergeometric transition factor
\[
  2^r \binom{C}{v}\binom{N-C}{r-v}\Big/\binom{r}{v}.
\]
Restricting to a typical diagonal band of width $\widetilde{O}(\sqrt{m})$ and polylogarithmic bucket increments yields $\tO(m^{3/2})$ transitions, which is $\tO(n)$ bit operations throughout the critical regime (Algorithm~\ref{alg:bucket-dp}).

Above $n^{2/3}$, achieving the exact exponential error decay $\exp(-T/(36\sqrt{3}) + o(T))$ in $\tO(n + T^2)$ bit operations requires turning our rounded cut decomposition into an explicit layered dynamic program (Algorithm~\ref{alg:path-max}).
Instead of summing over all alignments, we build a layered directed acyclic graph whose vertices are rounded cut positions across $k$ blocks of slowly growing time $B$, assign each edge a local likelihood score computed solely from its middle input and retained output, and accept if the highest scoring path exceeds a threshold.
Three algorithmic ideas bring the total complexity down to $\tO(n + T^2)$:
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Shared polynomials across margin groups:} grouping nearby boundary offsets into coarse bins lets a single grid polynomial approximate all offsets in the same group simultaneously, reducing $\tO(h^2)$ boundary pairs per increment to polylogarithmically many groups.
  \item \emph{Batched fast Fourier convolutions across starting shifts:} shifting the starting vertex $q$ of a block translates only the output slice, shown in Figure~\ref{fig:cuts}(b), so one signed integer convolution evaluates all $O(T)$ starting positions simultaneously.
  \item \emph{Range maximum trees for far transitions:} large rare jumps receive simple data independent penalties whose linear structure allows range maximum queries to avoid quadratic dynamic programming work within each layer.
\end{enumerate}
Moreover, quantizing the same block bin sums into simultaneous messages yields our tight $\Theta_\alpha(T/p)$ communication upper bound for achieving an $\alpha$ fraction of the supercritical exponent.

% ---------------------------------------------------------------------
\subsection{The Deletion Channel Constant \texorpdfstring{$1/12$}{1/12} and Hidden Word Counterexamples}\label{sec:ov-info}

Since $\Lambda'(\theta) = (3\theta^2 - 1)/24$ equals $1/12$ at $\theta = 1$, the fractional moment limit $\Lambda(\theta)$ strongly suggests $I_{n,m} = (1+o(1))\,T/12$, yet convergence on $(0,1)$ does not automatically justify differentiating at the endpoint $\theta = 1$.
In Section~\ref{sec:info-rate}, two short one sided bounds bypass endpoint differentiation completely.
For the lower bound, rewriting $\EE_{\QQ}[L^\theta] = \EE_{\PP}[L^{\theta-1}]$ and applying Jensen's inequality gives $I_{n,m} \ge (-\log \EE_{\QQ}[L^\theta])/(1-\theta)$; dividing by $T$ and invoking Theorem~\ref{thm:frac} gives $\liminf I_{n,m}/T \ge \theta(1+\theta)/24$, which tends to $1/12$ as $\theta \uparrow 1$.
For the matching upper bound, splitting $X$ into blocks of critical time $B$ and revealing each block's survivor count decouples the blocks conditionally, giving $I_{n,m}/T \le \cI(B)/B + o(1)$, which converges to $1/12$ as $B \to \infty$ by our Airy mutual information formula.
Averaging over the binomial output length $M \sim \mathrm{Bin}(n,p)$ transfers this fixed length limit directly to the independent deletion channel, proving $I_*(p) = (1+o(1))\,p^3/12$ nats per bit (Theorem~\ref{thm:deletion}).

Finally, Section~\ref{sec:hidden} constructs two deterministic binary pattern families at $m = (c + o(1)) n^{2/3}$ that exhibit completely different limiting distributions and refute Conjecture~23 of Janson and Szpankowski~\cite{JS21}.
For the first family (Corollary~\ref{cor:js-B}), our conditional convergence to $\cW_t$ in mean squared $2$ Wasserstein distance over a random pattern $Y$ guarantees the existence of deterministic patterns $y_n$ whose normalized count $L_{y_n}$ converges directly to $\cW_{c^3}$; because $\log \EE[\cW_t^q]$ grows cubically in $q$ rather than quadratically, $\cW_{c^3}$ is neither Gaussian nor log normal, ruling out every nondegenerate affine Gaussian normalization for both $Z(X, y_n)$ and $\log Z(X, y_n)$.
For the second family (Theorem~\ref{thm:js-A}), we analyze the explicit alternating pattern $y_j = (-1)^j$.
Because consecutive symbols alternate, flipping any interior bit $X_i$ helps embeddings where $X_i$ matches an odd index of $Y$ just as much as it hurts embeddings where $X_i$ matches an even index of $Y$, so the linear effect cancels everywhere except near the two ends of $X$, forcing the linear projection variance $\beta_{n,y} = (1+o(1))\,m/(2n)$ to vanish.
Yet a nondegenerate quadratic correlation signal survives: replacing the fixed length count in $L^1$ by an independent selection mixture lets us write the likelihood as an explicit product driven by a two state posterior recursion, and applying the martingale central limit theorem proves $\log Z(X,y) - \log \mu_n \Rightarrow \mathcal{N}(-\tau/2, \tau)$ with constant variance $\tau = c^3/4$, refuting both prescribed normalizations of Conjecture~23.

%% file: fig/strip.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small, scale=0.94, transform shape]
% Panel (a)
\begin{scope}[local bounding box=A]
  \draw[figarr] (-0.15, 0) -- (4.80, 0) node[axlbl, anchor=west] {$i$};
  \draw[figarr] (0, -0.15) -- (0, 2.85) node[axlbl, anchor=south] {$j$};
  \fill[figBlueBg]
    (0,0) .. controls (1.1,1.22) and (2.7,2.20) .. (4.25,2.40)
          .. controls (3.15,1.38) and (1.65,0.38) .. (0,0) -- cycle;
  \draw[figBlue!35, thin]
    (0,0) .. controls (1.1,1.22) and (2.7,2.20) .. (4.25,2.40)
          .. controls (3.15,1.38) and (1.65,0.38) .. (0,0);
  \draw[dashed, figMuted, thin] (0,0) -- (4.25,2.40);
  \draw[thick, figBlue]
    (0,0) -- (0.52,0) -- (0.52,0.37) -- (1.22,0.37) -- (1.22,0.80)
          -- (1.92,0.80) -- (1.92,1.18) -- (2.65,1.18) -- (2.65,1.59)
          -- (3.38,1.59) -- (3.38,2.02) -- (4.25,2.02) -- (4.25,2.40);
  \draw[figMuted, thin] (4.25, 0) -- (4.25, -0.10) node[lbl, below] {$n$};
  \draw[figMuted, thin] (0, 2.40) -- (-0.10, 2.40) node[lbl, left] {$m$};
  \draw[dotted, figLine] (4.25, 0) -- (4.25, 2.40) -- (0, 2.40);
  \draw[figdarr, figAmber] (2.00, 1.13) -- (2.00, 1.79);
  \node[lbl, text=figAmber, anchor=east] at (1.92, 1.56) {$\Theta(w)$};
  \node[lbl, text=figMuted, anchor=west] at (3.00, 0.78) {$j = pi$};
  \draw[thin, figMuted!70] (2.96, 0.84) -- (2.38, 1.32);
\end{scope}

\draw[figLine, dashed] (5.55, -0.35) -- (5.55, 3.25);

% Panel (b)
\begin{scope}[local bounding box=B, shift={(6.35, 0)}]
  \draw[figarr] (-0.15, 1.40) -- (4.55, 1.40) node[axlbl, anchor=west] {$s = j/m$};
  \draw[figarr] (0, 0.05) -- (0, 2.85) node[axlbl, anchor=west, xshift=4pt] {$x = (pi-j)/w$};
  \draw[dashed, figMuted, thin] (4.05, 0.25) -- (4.05, 2.55);
  \node[lbl, text=figMuted, anchor=north west] at (4.08, 1.36) {$1$};
  \node[boxnode, minimum width=0.76cm, minimum height=0.46cm] (B1) at (0.76, 2.08) {$B_1$};
  \node[boxnode, minimum width=0.84cm, minimum height=0.46cm] (B2) at (2.18, 0.74) {$B_2$};
  \node[boxnode, minimum width=0.76cm, minimum height=0.46cm] (B3) at (3.40, 2.10) {$B_3$};
  \draw[dotted, figMuted!80] (B1.south east) -- (B1.south east |- 0,1.40);
  \draw[dotted, figMuted!80] (B2.north west) -- (B2.north west |- 0,1.40);
  \draw[figdarr, figAmber] (1.16, 1.58) -- (1.74, 1.58);
  \node[lbl, text=figAmber, anchor=south] at (1.45, 1.62) {$\ge 2\epsilon$};
  \node[elbl, anchor=west] at (0.25, -0.22) {Disjoint time intervals $\implies i_1 < i_2 < i_3$};
\end{scope}

\node[font=\footnotesize\bfseries, text=figInk, anchor=south] at (2.35, 3.40)
  {(a) Random alignment in the $\Theta(w)$ strip};
\node[font=\footnotesize\bfseries, text=figInk, anchor=south] at (9.05, 3.40)
  {(b) Separated boxes in $\Omega = (0,1]\times\RR$};
\end{tikzpicture}
\caption{Geometric rescaling from lattice alignments to continuum space time. Left: a random alignment fluctuates within $\Theta(w)$ of the diagonal $j = pi$. Right: in rescaled coordinates $(s,x) = (j/m, (pi-j)/w)$, time separated boxes automatically enforce strict index order in both $i$ and $j$.}
\label{fig:strip}
\end{figure}

%% file: fig/rigidity.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small, scale=0.94, transform shape]
\node[cardBlue, minimum width=9.0cm] (s1) {%
  \textbf{Optimal at One Threshold $u > 0$}\\[2pt]
  {\scriptsize Protocol matches the single comparison bit $\1_{\{L > u\}}$}%
};

\node[cardGray, minimum width=9.0cm, below=0.58cm of s1] (s2) {%
  \textbf{One Linear Kernel $f$ Recovered}\\[2pt]
  {\scriptsize Malliavin + Airy $\implies$ all spatial frequencies nonzero ($\hat{f} \neq 0$ a.e.)}%
};

\node[cardAmber, minimum width=9.0cm, below=0.58cm of s2] (s3) {%
  \textbf{Every Kernel $g \in L^2(\Omega)$ Recovered} \;(Lemma~\ref{lem:kernel-rec})\\[2pt]
  {\scriptsize Receiver shifts and time weights span all of $L^2(\Omega)$}%
};

\coordinate (fork) at ([yshift=-0.52cm]s3.south);

\node[cardBlue, text width=5.3cm, minimum height=1.22cm, anchor=north] (s4L) at ([xshift=-3.35cm, yshift=-0.42cm]fork) {%
  \textbf{Full Recovery of $L$}\\[2pt]
  {\scriptsize Box indicators $\implies \EE_{\QQ}[(L - \widehat{L})^2] \to 0$}\\[1pt]
  {\scriptsize Optimal at \emph{every} threshold $u' > 0$}%
};

\node[cardTeal, text width=5.3cm, minimum height=1.22cm, anchor=north] (s4R) at ([xshift=3.35cm, yshift=-0.42cm]fork) {%
  \textbf{$\omega(n^{1/3})$ Information}\\[2pt]
  {\scriptsize Strip $\implies \Theta(D_0)$ disjoint windows}\\[1pt]
  {\scriptsize Vanishing MSE forces $\omega(D_0)$ bits}%
};

\draw[figarr] (s1.south) -- (s2.north)
  node[elbl, midway, right=6pt] {project onto linear functions of receiver};
\draw[figarr] (s2.south) -- (s3.north)
  node[elbl, midway, right=6pt] {Fourier uniqueness};

\draw[semithick, draw=figInk!80] (s3.south) -- (fork);
\draw[figarr] (fork) -| (s4L.north);
\draw[figarr] (fork) -| (s4R.north);

\node[elbl, text=figBlue, anchor=south] at ($(fork) + (-1.75cm, 2pt)$) {box indicators};
\node[elbl, text=figTeal, anchor=south] at ($(fork) + (1.75cm, 2pt)$) {sliding windows};
\end{tikzpicture}
\caption{High level roadmap of Theorem~\ref{thm:comm}(2) without interaction. Matching optimal error at a single threshold $u$ triggers Lemma~\ref{lem:kernel-rec}, recovering every $L^2(\Omega)$ linear measurement and simultaneously forcing full recovery of $L$ and $\omega(D_0)$ mutual information.}
\label{fig:rigidity}
\end{figure}

%% file: fig/cuts.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small, scale=0.93, transform shape]
% Panel (a): Margin restoration (sleek interval tracks)
\begin{scope}[local bounding box=A]
  % Vertical alignment guides for shared middle
  \draw[dotted, figMuted!70] (1.65, 2.52) -- (1.65, -0.08);
  \draw[dotted, figMuted!70] (4.05, 2.52) -- (4.05, -0.08);

  % Track 1: true interval
  \node[lbl, text=figMuted, anchor=east] at (-0.15, 2.12) {true};
  \fill[figBlueBg, draw=figBlue!80, rounded corners=2pt, line width=0.65pt]
    (0.85, 1.94) rectangle (5.05, 2.30);
  \draw[figBlue!80, semithick] (1.65, 1.94) -- (1.65, 2.30);
  \draw[figBlue!80, semithick] (4.05, 1.94) -- (4.05, 2.30);
  \foreach \x/\lab in {0.85/{$r$}, 1.65/{$u$}, 4.05/{$l-z$}, 5.05/{$l+r'$}} {
    \node[lbl, anchor=south] at (\x, 2.34) {\lab};
  }

  % Track 2: retained interval (h, l]
  \node[lbl, text=figMuted, anchor=east] at (-0.15, 1.15) {retained};
  \fill[figBg, draw=figLine!90!figInk, rounded corners=2pt, line width=0.65pt]
    (1.15, 0.97) rectangle (4.70, 1.33);
  \fill[figTealBg, draw=figTeal, rounded corners=2pt, line width=0.75pt]
    (1.65, 0.97) rectangle (4.05, 1.33);
  \node[lbl, text=figTeal] at (2.85, 1.15) {middle $L^{\mathrm{mid}}$};
  \node[lbl, text=figMuted, anchor=south] at (1.15, 1.36) {$h$};
  \node[lbl, text=figMuted, anchor=south] at (4.70, 1.36) {$l$};

  % Track 3: comparison interval (jh, l - j'h]
  \node[lbl, text=figMuted, anchor=east] at (-0.15, 0.18) {comparison};
  \fill[figAmberBg, draw=figAmber!80, rounded corners=2pt, line width=0.65pt]
    (0.15, 0.00) rectangle (1.65, 0.36);
  \fill[figTealBg, draw=figTeal, rounded corners=2pt, line width=0.75pt]
    (1.65, 0.00) rectangle (4.05, 0.36);
  \fill[figAmberBg, draw=figAmber!80, rounded corners=2pt, line width=0.65pt]
    (4.05, 0.00) rectangle (5.65, 0.36);
  \node[lbl, text=figAmber] at (0.90, 0.18) {$L^-$};
  \node[lbl, text=figTeal]  at (2.85, 0.18) {$L^{\mathrm{mid}}$};
  \node[lbl, text=figAmber] at (4.85, 0.18) {$L^+$};
  \node[lbl, text=figMuted, anchor=north] at (0.15, -0.05) {$jh$};
  \node[lbl, text=figMuted, anchor=north] at (5.65, -0.05) {$l-j'h$};
\end{scope}

% Vertical separator
\draw[figLine, dashed] (6.35, -0.42) -- (6.35, 2.85);

% Panel (b): Batched shift correlation
\begin{scope}[local bounding box=B, shift={(7.50, 0)}]
  \foreach \y/\dx/\lab in {2.08/0.0/{$+0h$}, 1.36/0.35/{$+1h$}, 0.64/0.70/{$+2h$}} {
    \node[lbl, text=figMuted, anchor=east] at (-0.15, \y) {\lab};
    \fill[figBlueBg, draw=figBlue!80, rounded corners=2pt, line width=0.65pt]
      (\dx, \y-0.18) rectangle (\dx+2.45, \y+0.18);
  }
  \draw[figAmber, thick] (1.55, 0.28) -- (1.55, 2.45);
  \node[lbl, text=figAmber, align=center, anchor=north] at (1.55, 0.14)
    {One FFT convolution\\evaluates all $O(T)$ shifts};
\end{scope}

% Panel titles on shared top baseline
\node[font=\footnotesize\bfseries, text=figInk, anchor=south] at (2.55, 2.95)
  {(a) Margin restoration (Lemma~\ref{lem:rounded-block})};
\node[font=\footnotesize\bfseries, text=figInk, anchor=south] at (9.25, 2.95)
  {(b) Batched shift correlation};
\end{tikzpicture}
\caption{Supercritical block decomposition and fast path scoring. Left: restoring two independent unit time margins $L^-, L^+$ around the shared middle $L^{\mathrm{mid}}$ bounds overlapping offsets without losing a factor of $h$. Right: sliding a local block across all $O(T)$ starting shifts reduces to a single FFT convolution.}
\label{fig:cuts}
\end{figure}

%% file: sec/3prelim.tex
% =====================================================================
% SECTION 3: PRELIMINARIES, NOTATION, AND THE NOISY MODEL
% =====================================================================
\section{Preliminaries, Notation, and the Noisy Model}\label{sec:notation}

For convenient reference across the proofs in Sections~\ref{sec:detection} through~\ref{sec:hidden} and Appendices~\ref{sec:overlaps} through~\ref{app:hidden}, Table~\ref{tab:notation} collects our parameters, continuum objects, and recurring symbols. Throughout the paper, all logarithms are natural, measured in nats with $0\log 0 = 0$, with explicit conversions to bits noted wherever relevant. We reserve the symbol $\sim$ exclusively for probability distributions, such as $G \sim \mathcal{N}(0, \tau)$ or $M \sim \mathrm{Bin}(n, p)$, writing $f = (1+o(1))g$ for asymptotic equivalence $f/g \to 1$ and $f = \Theta(g)$, or $f \asymp g$, when $c g \le f \le C g$ for absolute constants $0 < c \le C < \infty$.

\input{tab/notation}

Throughout Sections~\ref{sec:detection} through~\ref{sec:algs} and Appendices~\ref{sec:overlaps} through~\ref{app:algs}, we work directly in the noisy generalization of the detection problem with independent bit flips after retention and general retention densities $p \in (0,1)$, whereas Section~\ref{sec:hidden} and Appendix~\ref{app:hidden} remain in the uniform noiseless setting. Let $a \in [0,1]$ be the bit correlation, meaning each retained bit flips independently with probability $(1-a)/2$ so that the noiseless problem corresponds to $a = 1$, and set
\begin{equation}\label{eq:noisy-params}
  p = \frac{m}{n}, \;\; v = p(1-p), \;\; w = \sqrt{nv}, \;\; \kappa = \frac{a^2 p}{1-p}, \;\; H = \frac{1}{\kappa}, \;\; \rho = a^2 p, \;\; T = \kappa^2 w^2 = \frac{a^4 m^3}{n(n-m)}.
\end{equation}
Here $\kappa$ is the effective per site signal strength, approximately $p$ when $a = 1$ and $p$ is small, and $H = 1/\kappa$ is the inverse signal scale that governs the natural block cut rounding spacing. We take $w \to \infty$, equivalently $m \to \infty$ and $n-m \to \infty$; asymptotics with a positive denominator presume $a > 0$, and algorithms take a known rational $a$ of polylogarithmic bit length.

\begin{theorem}[Scope of the noisy extension]\label{thm:noisy}
Assume $w \to \infty$ with the parameters~\eqref{eq:noisy-params}.
\begin{itemize}[leftmargin=1.4em, itemsep=2pt, topsep=3pt]
  \item When $T \to 0$ and when $T \to t \in (0,\infty)$, the limits of Theorems~\ref{thm:sharp} and~\ref{thm:limit} hold verbatim. At criticality, Theorem~\ref{thm:comm}(1--2) and Theorem~\ref{thm:interactive} hold with $D_0 = m/w$ and fixed gap constants depending on $t$ and $\varepsilon$. For $T \le 10^{-3}\log w$, the general density grid polynomial algorithm of Appendix~\ref{sec:alg-grid} attains the all threshold additive and equal weight relative guarantees of Theorem~\ref{thm:algs}(1) for general $p \in (0,1)$ and rational $a$ of polylogarithmic bit length.
  \item When $T \to \infty$, the linear word time band test of Section~\ref{sec:alg-band} achieves vanishing error. If in addition $\kappa \to 0$, then Theorem~\ref{thm:sharp}(3), Theorem~\ref{thm:algs}(2), and Theorem~\ref{thm:comm}(3) with $T/\rho$ in place of $T/p$ all hold, and the independent retention rate with flips satisfies $I_*(p,a) = (1+o(1))\,p^3 a^4 / (12(1-p))$ as $\kappa \to 0$ with $a > 0$.
\end{itemize}
\end{theorem}

At fixed retention fraction $p \in (0,1)$, the critical correlation therefore scales as $a = \Theta(n^{-1/4})$.

%% file: tab/notation.tex
\begin{table}[t]
\centering
\caption{Recurring notation used across Sections~\ref{sec:detection}--\ref{sec:hidden} and Appendices~\ref{sec:overlaps}--\ref{app:hidden}.}
\label{tab:notation}
\vspace{4pt}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{11.2cm}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$X \in \{-1,1\}^n,\; Y \in \{-1,1\}^m$ & Longer and shorter binary strings ($1 \le m < n$); correlated world $\PP$, independent world $\QQ$. \\
$\FNR,\; \FPR,\; R_{n,m}(u)$ & False negative rate $\Pr_{\PP}[b=0]$, false positive rate $\Pr_{\QQ}[b=1]$, minimum error $\EE_{\QQ}[\min(L,u)]$. \\
$A : [m] \hookrightarrow [n],\; p_{I,J}$ & Uniform strictly increasing alignment; $p_{I,J} = \Pr[A(J) = I]$. \\
$L,\; I_{n,m}$ & Likelihood ratio $\Pr_{\PP}[(X,Y)]/\Pr_{\QQ}[(X,Y)]$ and mutual information $\EE_{\QQ}[L\log L]$ (nats). \\
\addlinespace[4pt]
$p,\; v,\; w$ & Retention density $p = m/n$, $v = p(1-p)$, strip width $w = \sqrt{nv} = \sqrt{m(1-p)}$. \\
$a,\; \kappa,\; H,\; \rho$ & Bit correlation $a \in [0,1]$, $\kappa = a^2 p/(1-p)$, cut spacing $H = 1/\kappa$, $\rho = a^2 p$. \\
$s,\; T,\; t,\; D_0$ & $s = \kappa^2 v$, signal $T = ns = \kappa^2 w^2$, critical limit $t = \lim T$, block scale $D_0 = m/w$. \\
\addlinespace[4pt]
$\Omega,\; \delta,\; \Delta,\; g_s,\; \psi_r$ & Domain $(0,1]\times\RR$, cell width $\delta = p/w$, area $\Delta = 1/(nw)$, heat kernel $g_s$, bridge kernel $\psi_r$. \\
$\cW_t,\; R_t(u),\; \cI(t)$ & Normalized SHE limit $\sqrt{2\pi t}\,\cZ(t,0)$, limiting error $\EE[\min(\cW_t,u)]$, limiting info $\EE[\cW_t\log\cW_t]$. \\
$\Mom_2(t),\; \Mom_\theta(t),\; \Lambda(\theta)$ & Limiting moments $\EE[\cW_t^2]$ and $\EE[\cW_t^\theta]$; supercritical exponent $\Lambda(\theta) = (\theta^3-\theta)/24$. \\
\addlinespace[4pt]
$\Rpub,\; \cM_Z,\; \cT$ & Public coins, sender view $(\Rpub, M_Z)$, and decision maker view (SMP or one way). \\
$y,\; L_y,\; \beta_{n,y}$ & Fixed hidden pattern $y \in \{-1,1\}^m$, normalized count $Z(X,y)/\mu_n$, linear variance $\sigma_1^2/\binom{n}{m}^2$. \\
\bottomrule
\end{tabular}
\end{table}

%% file: sec/4detection.tex
% =====================================================================
% SECTION 4: OPTIMAL MINIMUM DETECTION ERROR AND DELETION CHANNEL RATE
% =====================================================================
\section{Optimal Minimum Detection Error and Deletion Channel Rate}\label{sec:detection}

This section proves our core statistical theorems: the critical limiting distribution and exact minimum detection error curve of Theorem~\ref{thm:limit}, the three regime phase diagram of Theorem~\ref{thm:sharp}, and the uniform input binary deletion channel rate $I_*(p) = (1+o(1))\,p^3/12$ of Theorem~\ref{thm:deletion}, together with their noisy generalizations in Theorem~\ref{thm:noisy}. To keep the main narrative direct, we state each structural tool clearly and defer its technical proof to Appendices~\ref{sec:overlaps} through~\ref{app:super}, proceeding immediately to the proofs of the headline theorems.

% ---------------------------------------------------------------------
\subsection{Critical limiting distribution and subcritical decay}\label{sec:transfer-curve}

We begin with the orthogonal monomial expansion of the likelihood ratio $L$ and the structural ingredients that transfer $L$ to continuum space time white noise. Write $J = (j_1 < \dots < j_r)$ and $I = (i_1 < \dots < i_r)$ for $r$ element subsets of $[m]$ and $[n]$, respectively, with $p_{I,J} = \Pr[A(J) = I]$, $X_I = \prod_{i \in I} X_i$, and $Y_J = \prod_{j \in J} Y_j$. In the noisy model~\eqref{eq:noisy-params} with bit correlation $a \in (0,1]$, expanding the product of site factors $1 + a X_{A(j)} Y_j$ yields the exact Walsh expansion
\begin{equation}\label{eq:L-walsh}
  L = \EE_A \prod_{j=1}^m (1 + a X_{A(j)} Y_j) = 1 + \sum_{r=1}^m a^r \sum_{I,J} p_{I,J} X_I Y_J.
\end{equation}
Because each equal sized pair $(I,J)$ determines a unique strictly increasing matching $A(j_\ell) = i_\ell$, the monomials $X_I Y_J$ are distinct and orthonormal under $\QQ$. Letting $K = |\{j : A(j) = A'(j)\}|$ count shared indices between two independent uniform increasing alignments $A$ and $A'$, Parseval's identity gives
\begin{equation}\label{eq:second-moment}
  b_r = \sum_{I,J} p_{I,J}^2 = \EE\binom{K}{r}, \qquad \EE_{\QQ}[L^2] = \sum_{r=0}^m a^{2r} b_r = \EE[(1+a^2)^K].
\end{equation}

Our first structural tool evaluates every order $r$ energy $b_r$ in closed form via the marked gap generating function~\cite[Lem.~4.1]{JP26} and establishes a uniform two step recurrence controlling all higher order tails.

\begin{lemma}[Overlap recurrence; proved in Appendix~\ref{sec:overlaps}]\label{lem:overlap}
For every $0 \le r \le m$,
\begin{equation}\label{eq:br-closed}
  b_r = \frac{\Gamma(1 + r/2)}{r!}\,
        \frac{\Gamma(n + 1 - r/2)}{\Gamma(n + 1)}\,
        \frac{\Gamma(n - m + 1)}{\Gamma(n - m + 1 + r/2)}\,
        \frac{\Gamma(m + 1)^2}{\Gamma(m + 1 - r)\,\Gamma(m + 1 - r/2)}.
\end{equation}
Writing $d_r = a^{2r} b_r$ with $d_r = 0$ for $r > m$, we have for all $a > 0$ and $r + 2 \le m$,
\begin{equation}\label{eq:dr-rec}
  \frac{d_{r+2}}{d_r}
  = \frac{a^4 (m - r)(m - r - 1)(2m - r)}{(r + 1)(2n - r)(2(n - m + 1) + r)}
  \le \frac{T}{2(r + 1)}.
\end{equation}
\end{lemma}

\begin{corollary}[Uniform tail control; proved in Appendix~\ref{sec:overlaps}]\label{cor:tail}
Put $c_r = \Gamma(1 + r/2)/r!$. There is an absolute constant $C$ such that for all $1 \le m < n$ and $a \in (0,1]$,
\[
  d_r \le C c_r T^{r/2}, \qquad d_r = (1 + o(1)) c_r T^{r/2} \quad \text{for each fixed } r \text{ as } w \to \infty.
\]
In particular, as $w \to \infty$ and $T \to t < \infty$, the limiting second moment is
\begin{equation}\label{eq:H2}
  \EE_{\QQ}[L^2] \longrightarrow \Mom_2(t) := \sum_{r \ge 0} c_r t^{r/2} = \int_0^\infty e^{\sqrt{tz} - z}\,\mathrm{d}z
  = 1 + \tfrac{1}{2}\sqrt{\pi t}\, e^{t/4}\big(1 + \erf(\sqrt{t}/2)\big).
\end{equation}
For all $1 \le m < n$, $\log \EE_{\QQ}[L^2] = O(\sqrt{T} + T)$ and $\|L\|_{q,\QQ}^2 \le C \Mom_2((q-1)^4 T)$ for every $q \ge 2$. If $T \to \infty$ and $\kappa \to 0$, then $\log \EE_{\QQ}[L^2] = (1+o(1))\,T/4$.
\end{corollary}

To compare~\eqref{eq:L-walsh} with continuum space time white noise, embed lattice pairs $(i,j) \in [n]\times[m]$ into $\Omega = (0,1]\times\RR$ with spatial cell width $\delta = p/w$ and cell area $\Delta = \delta/m = 1/(nw)$, assigning $(i,j)$ to the half open cell $((j-1)/m, j/m] \times ((pi - j)/w - \delta/2, (pi - j)/w + \delta/2]$. Let $g_{n,r}$ be the step function on $\Omega^r$ equal to $p_{I,J}/\delta^r$ on strictly increasing cell tuples and zero elsewhere. With $g_s(x) = e^{-x^2/(2s)}/\sqrt{2\pi s}$ denoting the standard heat kernel for $s > 0$, define the order $r$ Brownian bridge kernel $\psi_r$ on the ordered simplex $0 < s_1 < \dots < s_r < 1$ by
\begin{equation}\label{eq:psi-def}
  \psi_r(\mathbf{s},\mathbf{x}) = \frac{\prod_{\ell=1}^{r+1} g_{s_\ell - s_{\ell-1}}(x_\ell - x_{\ell-1})}{g_1(0)},
  \qquad (s_0, x_0) = (0,0),\quad (s_{r+1}, x_{r+1}) = (1,0),
\end{equation}
and set $\psi_r = 0$ off $0 < s_1 < \dots < s_r < 1$.

\begin{lemma}[Kernel convergence; proved in Appendix~\ref{sec:overlaps}]\label{lem:kernel}
For every fixed $r \ge 1$, $g_{n,r} \to \psi_r$ in $L^2(\Omega^r)$ as $w \to \infty$.
\end{lemma}

Writing $J_{n,r}(f) = \Delta^{r/2}\sum_{I,J} f(I,J) X_I Y_J$ for any step function $f$ on strictly increasing $r$ tuples of cells, since $a\delta = T^{1/4}\sqrt{\Delta}$, the Walsh expansion~\eqref{eq:L-walsh} takes the discrete chaos form
\begin{equation}\label{eq:L-chaos}
  L = 1 + \sum_{r \ge 1} T^{r/4} J_{n,r}(g_{n,r}).
\end{equation}
On the continuum side, let $W$ denote space time white noise on $\Omega$, and let $J_r$ be its ordered It\^o integral satisfying $\EE[J_r(f)^2] = \|f\|_2^2$. Let $\cZ(t,x)$ solve the $1{+}1$ dimensional stochastic heat equation with multiplicative space time white noise $\xi$ in the It\^o convention:
\begin{equation}\label{eq:SHE}
  \partial_t \cZ = \tfrac{1}{2}\partial_{xx}\cZ + \cZ\,\xi, \qquad \cZ(0,\cdot) = \delta_0, \qquad \cW_t = \sqrt{2\pi t}\,\cZ(t,0).
\end{equation}
As verified in Appendix~\ref{sec:transfer-id}, using a single white noise $W$ for all $t \ge 0$, the law of $\cW_t$ coincides with the continuum chaos series
\begin{equation}\label{eq:W-chaos}
  \cW_t = 1 + \sum_{r \ge 1} t^{r/4} J_r(\psi_r),
\end{equation}
normalized so that $\EE[\cW_t] = 1$.

Our second structural engine bridges the rank one sign grid $(X_i Y_j)$ to continuum white noise in $2$ Wasserstein distance $W_2$, meaning the minimum root mean squared distance over all couplings of two distributions, even conditioned on either string. Fix $\eta = 10^{-3}$.

\begin{theorem}[Quantitative transfer of the experiment; proved in Appendix~\ref{sec:transfer}]\label{thm:transfer}
As $w \to \infty$ with $0 < T \le \eta\log w$, if $C$ is either string $X$, $Y$, or the trivial observation, then
\begin{equation}\label{eq:W2-transfer}
  \EE_C\Big[W_2^2\big(\cL_{\QQ}(L \mid C),\,\cL(\cW_T)\big)\Big] = O(w^{-2\eta}).
\end{equation}
Furthermore, there is a deterministic approximation $P$ with $\EE_{\QQ}[(P - L)^2] = O(w^{-2\eta})$, computable in $(n + m)\,\mathrm{polylog}\, n$ bit operations as a rational of polylogarithmic bit length.
\end{theorem}

To analyze the distribution and large $t$ moments of $\cW_t$, we also invoke the Borodin--Gorin and Gorin--Sodin one point identity~\cite[Thm.~2.1]{BG16}\cite[Thm.~1.3]{GS18}. Let $\alpha_1 > \alpha_2 > \dots$ be the Airy$_2$ point process, let $(E_i)$ be independent mean one exponential random variables independent of $(\alpha_i)$, and set $b_t = (t/2)^{1/3}$, $d_t = \sqrt{2\pi t}\,e^{-t/24}$, and $V_i = d_t e^{b_t \alpha_i} E_i$. Then
\begin{equation}\label{eq:airy-rep}
  \cW_t \stackrel{\text{law}}{=} \sum_i V_i, \qquad \EE[e^{-z\cW_t}] = \EE\prod_i \big(1 + z d_t e^{b_t \alpha_i}\big)^{-1} \qquad (z > 0).
\end{equation}
Appendix~\ref{sec:airy} uses~\eqref{eq:airy-rep} and the determinantal two point repulsion of $(\alpha_i)$ to derive the exact single point moment $\Mom^{\mathrm{pt}}_t(z) = \EE[\sum_i V_i^z]$ with $\Lambda(z) = (z^3 - z)/24$,
\begin{equation}\label{eq:Mt-formula}
  \Mom^{\mathrm{pt}}_t(z) = \Gamma(1 + z)\, z^{-3/2}\, (2\pi t)^{(z-1)/2} \exp\!\big(t\Lambda(z)\big) \qquad (\Re z > 0),
\end{equation}
together with the large $t$ fractional moment and mutual information asymptotics for $\Mom_\theta(t) = \EE[\cW_t^\theta]$ and $\cI(t) = \EE[\cW_t\log\cW_t]$:
\begin{align}
  \Mom_\theta(t) &= \Mom^{\mathrm{pt}}_t(\theta)\Big(1 + O_\theta\big(t^{-1/2} e^{-t\theta^3/32}\big)\Big) \quad (0 < \theta < 1),
  \qquad \lim_{t \to \infty} t^{-1}\log \Mom_\theta(t) = \Lambda(\theta), \label{eq:At-asymp}\\
  \cI(t) &= \frac{t}{12} + \frac{1}{2}\log(2\pi t) - \frac{1}{2} - \gamma_{\mathrm{E}} + O\!\big(t^{-1/2} e^{-t/32}\big) \qquad (t \to \infty), \label{eq:Ft-asymp}
\end{align}
where $\gamma_{\mathrm{E}}$ is Euler's constant, as well as the sharp fixed threshold error prefactor below.

\begin{proposition}[Large $t$ error prefactor; proved in Appendix~\ref{sec:airy}]\label{prop:prefactor}
Fix $u > 0$ and put $\theta_* = 1/\sqrt{3}$. As $t \to \infty$,
\begin{equation}\label{eq:Rt-prefactor}
  R_t(u) = (1 + o(1))\,\frac{u^{1-\theta_*} \Mom^{\mathrm{pt}}_t(\theta_*)}{\theta_*(1 - \theta_*)} \sqrt{\frac{2}{\pi \theta_* t}}.
\end{equation}
Consequently, whenever $w \to \infty$ and $1 \ll T \le 10^{-3}\log w$, $R_{n,m}(u) = (1+o(1)) R_T(u)$ satisfies the same asymptotic formula with $t = T$. We make no claim extending this prefactor beyond $T \le 10^{-3}\log w$.
\end{proposition}

With Theorem~\ref{thm:transfer} and~\eqref{eq:airy-rep}--\eqref{eq:At-asymp} in place, we can now prove our critical limit theorem directly.

\begin{theorem}[Critical limiting distribution]\label{thm:limit}
If $m/n^{2/3} \to c \in (0,\infty)$, or more generally $w \to \infty$ and $T \to t \in (0,\infty)$ in the noisy model~\eqref{eq:noisy-params} with $t = c^3$ in the noiseless case, then in the independent world $\QQ$, $L$ converges in distribution to $\cW_t$, with convergence of second moments. In the correlated world $\PP$, $L$ converges in distribution to the $L$ reweighted distribution $\EE[\cW_t \1_{\{\cW_t \in \cdot\}}]$, and the sequences $\PP$ and $\QQ$ are mutually contiguous, meaning events with vanishing probability in one world also have vanishing probability in the other. Furthermore,
\begin{equation}\label{eq:limit-risk}
  R_{n,m}(u) \longrightarrow R_t(u) = \EE[\min(\cW_t, u)], \qquad I_{n,m} \longrightarrow \cI(t) = \EE[\cW_t \log \cW_t].
\end{equation}
All of these limits, including weak convergence and second moments under $\QQ$, equivalently $W_2(\cL_{\QQ}(L \mid X), \cL(\cW_t)) \to 0$ and $W_2(\cL_{\QQ}(L \mid Y), \cL(\cW_t)) \to 0$ in probability, hold conditioned on either string $X$ or $Y$ in probability over that string, where conditional information given $X = x$ means $\KL(\PP_{Y|X=x}\,\|\,\QQ_Y)$ and analogously given $Y = y$. For each $u > 0$, $R_t(u)$ decreases continuously and strictly from $\min(1,u)$ to $0$ as $t$ increases from $0$ to $\infty$. The distribution of $\cW_t$ is strictly positive, atomless, and supported on $[0,\infty)$.
\end{theorem}

Comparing $L$ against $u$ therefore yields limiting false positive rate $\FPR \to \Pr[\cW_t > u]$ and limiting false negative rate $\FNR \to \EE[\cW_t \1_{\{\cW_t \le u\}}]$, tracing out the entire optimal tradeoff curve between $\FNR$ and $\FPR$ as $u$ varies.

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
When $T \to t > 0$, Theorem~\ref{thm:transfer} and $L^2$ continuity of~\eqref{eq:W-chaos} imply conditional weak convergence and convergence of conditional second moments in probability. Because the marginal laws of either string coincide under $\PP$ and $\QQ$, the conditional change of measure uses $L$ itself, and truncation gives~\eqref{eq:limit-risk} for the subquadratic functionals $x \mapsto \min(x,u)$ and $x \mapsto x\log x$.

\emph{Positivity, absence of atoms, full support, and contiguity.}
By~\eqref{eq:airy-rep}, $\cW_t \stackrel{\text{law}}{=} \sum_i V_i$ with $V_i = d_t e^{b_t \alpha_i} E_i$. Conditional on the Airy points $(\alpha_i)$, the coefficients $d_t e^{b_t \alpha_i}$ of the independent exponentials are strictly positive and almost surely summable by finite mean, and $V_1$ has a continuous positive density on $(0,\infty)$ independent of the tail $\sum_{i \ge 2} V_i$. For any $\delta > 0$, pick a finite cutoff whose residual conditional mean is below $\delta/4$, hence below $\delta/2$ with probability at least $1/2$; independently, the finitely many intermediate exponentials sum below $\delta/2$ with positive probability. Varying $V_1$ places positive mass in every open subinterval of $(0,\infty)$ and rules out atoms. Positivity and uniform integrability yield mutual contiguity, using $\Pr_{\QQ}[E] \le \Pr_{\QQ}[L \le \epsilon] + \Pr_{\PP}[E]/\epsilon$ as $\epsilon \downarrow 0$ for the reverse direction.

\emph{Strict monotonicity of $R_t(u)$ in $t$.}
Take $0 < t < t'$, independent white noises $W, W'$, and $\lambda = (t/t')^{1/4}$. Averaging $J_r$ evaluated on $\lambda W + \sqrt{1-\lambda^2}W'$ over $W'$ multiplies $J_r(W)$ by $\lambda^r$, first on separated boxes and then by isometry, yielding the Gaussian interpolation identity $\cW_t(W) = \EE[\cW_{t'}(\lambda W + \sqrt{1-\lambda^2}W') \mid W]$. Expanding $W, W'$ in a countable orthonormal basis, changing finitely many coordinates of $W$ shifts the conditional law of $\lambda W + \sqrt{1-\lambda^2}W'$ to an equivalent Gaussian measure. For any event $E$ of positive probability generated by $\lambda W + \sqrt{1-\lambda^2}W'$, the set of $W$ on which $\Pr(E \mid W) = 0$ is therefore invariant under changing finitely many coordinates, hence has probability $0$ by Kolmogorov's zero one law. Consequently, the conditional law charges both $(0,u)$ and $(u,\infty)$ for almost every $W$, making Jensen's inequality for the strictly concave kink $\min(\cdot, u)$ strict: $R_t(u) > R_{t'}(u)$. Continuity in $t$ follows from~\eqref{eq:W-chaos}, and $R_t(u) \le u^{1-\theta} \Mom_\theta(t) \to 0$ as $t \to \infty$ by~\eqref{eq:At-asymp}.

\emph{Fredholm determinant Laplace transform.}
Finally, integrating $R_t(u) = \EE[\min(\cW_t, u)]$ against $e^{-zu}$ gives the explicit Laplace transform
\[
  \int_0^\infty e^{-zu} R_t(u)\,\mathrm{d}u = \frac{1 - \EE[e^{-z\cW_t}]}{z^2} = \frac{1 - \det(I - K_{z,t})}{z^2} \qquad (z > 0),
\]
where~\cite[Eqs.~(1.10)--(1.11)]{DT21} in our normalization yields the operator on $L^2(\RR_+)$ with kernel
\[
  K_{z,t}(x,y) = \int_\RR \frac{\Ai(x+r)\,\Ai(y+r)}{1 + \exp(-(t/2)^{1/3} r)/(z\sqrt{2\pi t}\,e^{-t/24})}\,\mathrm{d}r. \qedhere
\]
\end{proof}

\noindent\textbf{Subcritical asymptotics ($T \to 0$).}\label{sec:subcritical}
When $T \to 0$, the first order chaos dominates: all orders $r \ge 2$ in~\eqref{eq:L-chaos} have combined squared norm $O(T)$ by Corollary~\ref{cor:tail}. Applying the proof of~\eqref{eq:W2-transfer} in Appendix~\ref{sec:transfer} solely to the first order term $J_{n,1}(g_{n,1})$ with weight $1$ and omitting all higher orders yields $J_{n,1}(g_{n,1}) \to J_1(\psi_1) \sim \mathcal{N}(0, c_1)$ in $W_2$, also conditionally in probability given either string, where $c_1 = \sqrt{\pi}/2$. Thus $U_n = (L-1)/T^{1/4} \Rightarrow Z \sim \mathcal{N}(0, c_1)$ with converging second moments, giving
\[
  \TV(\PP,\QQ) = \tfrac{1}{2}\EE_{\QQ}|L - 1| = (1+o(1))\tfrac{1}{2} T^{1/4} \sqrt{c_1}\sqrt{2/\pi} = (1+o(1))\frac{T^{1/4}}{2\pi^{1/4}}.
\]
For mutual information, $x - 1 - \log x \ge 0$ for all $x > 0$ implies $x^2 - x - x\log x \ge 0$, whence
\[
  0 \le x\log x - x + 1 \le (x - 1)^2 \quad (x \ge 0), \qquad \lim_{x \to 1} \frac{x\log x - x + 1}{(x-1)^2} = \frac{1}{2}.
\]
Second moment convergence of $U_n$ implies uniform integrability of $U_n^2$, which dominates $(L\log L - L + 1)/\sqrt{T} \ge 0$. Since $L = 1 + T^{1/4}U_n \to 1$ in probability, $(L\log L - L + 1)/\sqrt{T} \Rightarrow \frac{1}{2}Z^2$, so $I_{n,m} = (1+o(1))\frac{1}{2}c_1\sqrt{T} = (1+o(1))\sqrt{\pi T}/4$. This proves part~1 of Theorem~\ref{thm:sharp} below and its noisy extension.

% ---------------------------------------------------------------------
\subsection{Supercritical error exponent and deletion channel rate}\label{sec:super}

We now turn to the supercritical weak signal regime where $\kappa \to 0$ and $T \to \infty$, completing our phase diagram theorem and our uniform input binary deletion channel rate theorem.

\begin{theorem}[Minimum detection error across regimes]\label{thm:sharp}
Let $m \to \infty$ and $m = o(n)$, and set $T = m^3/(n(n-m))$.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item If $T \to 0$, equivalently $m = o(n^{2/3})$, then $\TV(\PP,\QQ) = (1+o(1))\,T^{1/4}/(2\pi^{1/4})$ and $I_{n,m} = (1+o(1))\,\sqrt{\pi T}/4$.
  \item If $T \to t \in (0,\infty)$, equivalently $m = (c + o(1)) n^{2/3}$ with $t = c^3$, then $R_{n,m}(u) \to R_t(u)$ for every $u > 0$, where $R_t(u)$ is the nontrivial curve in Theorem~\ref{thm:limit}.
  \item If $T \to \infty$, equivalently $m = \omega(n^{2/3})$, then
  \[
    -\log R_{n,m}(1) = (1+o(1))\,\frac{T}{36\sqrt{3}}, \qquad I_{n,m} = (1+o(1))\,\frac{T}{12}.
  \]
  Moreover, a deterministic algorithm using $O(n)$ word operations, hence $\tO(n)$ bit operations, achieves vanishing detection error in this regime via Section~\ref{sec:alg-band}.
\end{enumerate}
\end{theorem}

For bounded $m$, total variation distance vanishes by the second moment bound in Corollary~\ref{cor:tail}. Next, consider the binary deletion channel with independent retention probability $p \in (0,1)$ applied to a uniform input $X$ of length $n$, where the output length is visible. Write $I_n(p)$ for the mutual information between $X$ and its trace, and $I_*(p) = \lim_{n\to\infty} I_n(p)/n$ in nats per input bit.

\begin{theorem}[Uniform input deletion channel rate]\label{thm:deletion}
As $p \downarrow 0$, $I_*(p) = (1+o(1))\,p^3/12$. More generally, $I_n(p) = (1+o(1))\,np^3/12$ whenever $p \to 0$ and $np^3 \to \infty$.
\end{theorem}

These are first order equivalents: in fixed count formulas the signal parameter is $np^3/(1-p)$, whose difference from $np^3$ need not tend to zero. Theorem~\ref{thm:deletion} keeps the input distribution fixed and uniform; by contrast, the deletion channel capacity optimizes over input distributions and scales as $\Theta(p)$ at high deletion~\cite{MD06,Che19,AD26}.

To treat independent $\mathrm{Bernoulli}(p)$ retention and independent flips $a \in (0,1]$ simultaneously, write $I_n(p,a)$ for the mutual information, $I_*(p,a) = \lim_{n\to\infty} I_n(p,a)/n$, and $I_{n,m}(a)$ for the fixed length mutual information (with $0$ at $m=0$ and $n(\log 2 - \Hb((1-a)/2))$ at $m=n$). Since the output length $M \sim \mathrm{Bin}(n,p)$ is visible and independent of $X$,
\begin{equation}\label{eq:bin-avg}
  I_n(p,a) = \EE_{M \sim \mathrm{Bin}(n,p)}[I_{n,M}(a)].
\end{equation}
Revealing the cut between two independent input blocks makes $I_n(p,a)$ subadditive, so $I_*(p,a) = \inf_n I_n(p,a)/n$ exists. Recall $v = p(1-p)$, $\kappa = a^2 p/(1-p)$, and $s = \kappa^2 v = p^3 a^4/(1-p)$, so $T = ns$ when $m = np$. Write $\Mom_{b,j}^a(\theta) = \EE_{\QQ}[L_{b,j,a}^\theta]$. For $0 < \theta < 1$, rewriting $\Mom_{b,j}^a(\theta) = \EE_{\PP}[L_{b,j,a}^{\theta-1}]$ and applying Jensen's inequality, together with revealing the alignment $A$, gives
\begin{equation}\label{eq:jensen-basic}
  0 \le -\log \Mom_{b,j}^a(\theta) \le (1 - \theta) I_{b,j}(a), \qquad I_{b,j}(a) \le j a^2.
\end{equation}

Our proofs of Theorems~\ref{thm:sharp}(3) and~\ref{thm:deletion} rest on two supercritical block estimates proved in Appendix~\ref{app:super}: concentration of random block survivor counts, and the exact supercritical fractional moment limit obtained via rounded block cuts and typical margin restoration.

\begin{lemma}[Random block counts; proved in Appendix~\ref{app:super}]\label{lem:rand-counts}
Let $\kappa \to 0$ and $bs \to B \in (0,\infty)$. Let $J$ count the survivors in $b$ input positions, either under i.i.d.\ $\mathrm{Bernoulli}(p)$ retention or under uniform sampling with exactly $np$ survivors in $n \ge b$ positions. Then
\[
  \EE[I_{b,J}(a)] \longrightarrow \cI(B), \qquad \EE[\log \Mom_{b,J}^a(\theta)] \longrightarrow \log \Mom_\theta(B) \qquad (0 < \theta < 1).
\]
\end{lemma}

\begin{theorem}[Supercritical fractional moments; proved in Appendix~\ref{app:super}]\label{thm:frac}
Let $p = m/n$ and $s = p^3 a^4/(1-p)$. If $\kappa \to 0$ and $T = ns \to \infty$, then for every fixed $0 < \theta < 1$,
\begin{equation}\label{eq:frac-limit}
  \lim \frac{1}{T}\log \EE_{\QQ}[L^\theta] = \Lambda(\theta) = \frac{\theta^3 - \theta}{24}.
\end{equation}
\end{theorem}

With Lemma~\ref{lem:rand-counts} and Theorem~\ref{thm:frac} in hand, both the optimal error exponent and the uniform input deletion channel rate follow directly.\label{sec:exp-const}\label{sec:info-rate}

\begin{proof}[Proof of Theorems~\ref{thm:sharp}(3) and~\ref{thm:deletion}]
We treat the testing exponent and the information rate in turn, working in the general noisy model~\eqref{eq:noisy-params} so that the statistical parts of Theorem~\ref{thm:noisy} follow simultaneously.

\emph{Optimal testing exponent.}
Let $\theta_* = 1/\sqrt{3}$ minimize $\Lambda(\theta) = (\theta^3 - \theta)/24$ on $[0,1]$. Since $\min(1,L) \le L^{\theta_*}$, Theorem~\ref{thm:frac} immediately gives $\limsup T^{-1}\log R_{n,m}(1) \le \Lambda(\theta_*)$. For the matching lower bound, tilt $\QQ$ by $L^{\theta_*}/\EE_{\QQ}[L^{\theta_*}]$. Under this tilted probability, which assigns zero mass to $L = 0$, exponential Markov at powers $\theta_* \pm d$ for small $d > 0$ and~\eqref{eq:frac-limit} show that $\log L/T \to \Lambda'(\theta_*) = 0$ in probability. On the event $\{|\log L| \le \epsilon T\}$, we have $\min(1,L)/L^{\theta_*} \ge e^{-\epsilon T}$; sending $\epsilon \downarrow 0$ yields $\lim T^{-1}\log R_{n,m}(1) = \Lambda(\theta_*) = -1/(36\sqrt{3})$. The identical argument via~\eqref{eq:At-asymp} gives $\lim_{t\to\infty} t^{-1}\log R_t(1) = -1/(36\sqrt{3})$.

\emph{Mutual information and deletion channel rate.}
Let $\kappa \to 0$, $T = ns \to \infty$, and $m = np$ be integral. By~\eqref{eq:jensen-basic} and Theorem~\ref{thm:frac},
\[
  \liminf \frac{I_{n,m}(a)}{ns} \ge \frac{-\Lambda(\theta)}{1-\theta} = \frac{\theta(1+\theta)}{24} \qquad (0 < \theta < 1);
\]
sending $\theta \uparrow 1$ gives the lower bound $1/12$ without differentiating through a limit. For the matching upper bound, fix $B > 4$, split $[n]$ into $k = \lfloor ns/B \rfloor$ balanced blocks of lengths $b_i$, and reveal the survivor counts $C_1,\dots,C_k$ to the receiver. Because $(C_i)$ is independent of $X$ and decouples the blocks conditionally,
\[
  I_{n,m}(a) \le \sum_{i=1}^k \EE[I_{b_i, C_i}(a)] = k\big(\cI(B) + o(1)\big)
\]
by Lemma~\ref{lem:rand-counts}. Dividing by $ns$ and letting $B \to \infty$ via~\eqref{eq:Ft-asymp} gives the matching upper bound $1/12$.

Under independent $\mathrm{Bernoulli}(p)$ retention, the same revealed cut upper bound holds verbatim. For the lower bound in~\eqref{eq:bin-avg}, $M$ and $n-M$ lie within relative $\sqrt{\kappa}$ of their means with probability $1-o(1)$, since $nv = ns/\kappa^2$; applying the fixed count limit on that range and nonnegativity off it yields $I_n(p,a) = (1+o(1))ns/12$. Finally, along any sequence $(p,a)$ with $\kappa \to 0$, choosing $n$ large enough that $ns \to \infty$ and $|I_n(p,a)/n - I_*(p,a)| = o(s)$ proves $I_*(p,a) = (1+o(1))s/12$. This completes the proofs of Theorems~\ref{thm:sharp},~\ref{thm:deletion}, and the statistical parts of Theorem~\ref{thm:noisy}.
\end{proof}

\begin{remark}[Log expected versus expected log gap in the correlated count]\label{rem:annealed-gap}
In the noiseless model with $a = 1$, since $\EE_{\PP}[Z(X,Y)] = \mu_n \EE_{\QQ}[L^2]$ and $\EE_{\PP}[\log Z(X,Y)] = \log \mu_n + I_{n,m}$, every finite $(n, m)$ obeys the exact identity
\[
  \log \EE_{\PP}[Z(X,Y)] - \EE_{\PP}[\log Z(X,Y)] = \log \EE_{\QQ}[L^2] - I_{n,m}.
\]
Combining Corollary~\ref{cor:tail}, which gives $\log \EE_{\QQ}[L^2] = (1+o(1))\,T/4$, with Theorem~\ref{thm:sharp}(3), which gives $I_{n,m} = (1+o(1))\,T/12$, yields a gap $(1+o(1))\,T/6$ whenever $p \to 0$ and $T \to \infty$. Quantitatively, this explains why the second moment upper bound overshoots the true mutual information by an exact factor of $3$, giving a separation of order $p^3/6$ nats per input bit at small density $p$ in the random subsequence model of~\cite{JP26}.
\end{remark}

%% file: sec/5comm.tex
% =====================================================================
% SECTION 5: COMMUNICATION COMPLEXITY, FORCED RECOVERY OF L & INTERACTION
% =====================================================================
\section{Communication Complexity, Forced Recovery of \texorpdfstring{$L$}{L}, and Interaction}\label{sec:comm}

We now formalize our distributed communication models and state and prove our main communication theorems: the simultaneous and one way bounds and forced recovery of $L$ in Theorem~\ref{thm:comm}, with part~3 proved in Appendix~\ref{sec:exp-comm}, together with the arbitrary round interactive lower bounds in Theorem~\ref{thm:interactive}.

In the \emph{simultaneous} one round model, also called SMP, Alice holding $X$ and Bob holding $Y$ independently transmit single summaries $M_X$ and $M_Y$ to a referee using a shared public random tape $\Rpub$ and independent private coins; a $b$ bit budget permits at most $2^b$ messages per realization of $\Rpub$. In the stronger \emph{one way} model, one party $Z \in \{X,Y\}$ sends a single message $M_Z$ directly to the other party $Z'$, who observes $Z'$ in full. Let $\cT$ denote the decision maker's total view, namely $\cT = (\Rpub, M_X, M_Y)$ in simultaneous protocols and $\cT = (\Rpub, M_Z, Z')$ in one way protocols. In the general \emph{interactive} model, Alice and Bob exchange binary messages over an arbitrary number of back and forth rounds using shared public coins and independent private coins; the speaker and termination are determined by the transcript and public coins, and one party outputs a decision bit $F_n \in \{0,1\}$, where $1$ declares the correlated world, with worst case total depth $b_n$ across all rounds and executions. In all models there are no computational restrictions on the parties or referee.

\begin{theorem}[Simultaneous and one way communication]\label{thm:comm}
In parts~1 and~2, let $m = (c + o(1)) n^{2/3}$ with $c > 0$ and $D_0 = m/w = \Theta(n^{1/3})$.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Sharp $\Theta(D_0)$ threshold for nontrivial detection.} If one party's message satisfies $I(Z; M_Z \mid \Rpub) = o(D_0)$, in particular if it sends $o(D_0)$ bits, then its message, $\Rpub$, and the entire other string have joint distributions in the correlated and independent worlds at total variation distance $o(1)$; hence no one way protocol in either direction with $o(D_0)$ mutual information or bits achieves equal weight error bounded away from $1$. Conversely, for every constant $\varepsilon > 0$, deterministic simultaneous messages of $O_{c,\varepsilon}(D_0)$ bits per party suffice to achieve detection error at most $R_{n,m}(u) + \varepsilon$ uniformly over all thresholds $u > 0$.
  \item \emph{Diverging communication and forced recovery of $L$.} Asymptotically matching the minimum detection error at one fixed threshold $u > 0$ is attainable by simultaneous messages if and only if both budgets are $\omega(D_0)$. More strongly, in \emph{either} the simultaneous model or the one way model without back and forth interaction, every protocol asymptotically matching the minimum detection error at a single fixed threshold $u > 0$ forces:
  \begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=1.5pt, topsep=2pt]
    \item full mean square recovery of the numerical value of $L$, $\EE_{\QQ}[(L - \EE_{\QQ}[L \mid \cT])^2] = o(1)$, so changing only the final decision rule automatically achieves optimal error uniformly over \emph{all} thresholds $u' > 0$; and
    \item diverging mutual information $I(Z; M_Z \mid \Rpub) = \omega(D_0)$, and hence message length $\omega(D_0)$ bits, for each constrained sender $Z$.
  \end{enumerate}
  \item \emph{Supercritical error exponent.} For $p \to 0$ and $T \to \infty$, for any fixed $\alpha \in (0,1)$, achieving equal weight error at most $\exp(-\alpha T/(36\sqrt{3}) + o(T))$, meaning $\liminf (-\log R_{\mathrm{msg}}(1))/T \ge \alpha/(36\sqrt{3})$, requires $\Omega_\alpha(T/p)$ transmitted bits even in the one way model in either direction, and is achievable deterministically with $O_\alpha(T/p)$ simultaneous bits per party. If both budgets are $\omega(T/p)$, the full exponent is attainable simultaneously.
\end{enumerate}
\end{theorem}

Here $T/p = m^2/(n-m)$; we make no diverging factor necessity claim for attaining the full supercritical exponent in part~3. As shown in Section~\ref{sec:open}, a two round interactive protocol avoids revealing the numerical value of $L$; nevertheless, interaction still cannot reduce the asymptotic worst case communication order at criticality:

\begin{theorem}[Interactive communication at criticality]\label{thm:interactive}
Assume $w \to \infty$ and $T \to t \in (0,\infty)$, including the noiseless critical case $m = (c + o(1)) n^{2/3}$ where $D_0 = m/w = (1+o(1))\sqrt{c}\,n^{1/3}$. For any randomized two party interactive binary protocol of worst case total depth $b_n$, with public and private coins and arbitrary round complexity, outputting $F_n \in \{0,1\}$:
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Nontrivial detection requires $\Omega(D_0)$ bits.} If $b_n = o(D_0)$, then $|\EE_{\PP}[F_n] - \EE_{\QQ}[F_n]| = o(1)$. In particular, achieving any fixed positive distinguishing advantage, or any detection error strictly below trivial guessing $\min(1,u)$, requires $\Omega(D_0)$ worst case total transmitted bits.
  \item \emph{Single threshold optimality still requires $\omega(D_0)$ bits.} If, for a single fixed threshold $u > 0$,
  \[
    \Pr_{\PP}[F_n = 0] + u\,\Pr_{\QQ}[F_n = 1] - \EE_{\QQ}[\min(L, u)] \longrightarrow 0,
  \]
  then $b_n / D_0 \to \infty$. Conversely, one way, and hence interactive, protocols of $O_{t,\varepsilon}(D_0)$ bits achieve additive error gap $\varepsilon$, and $\omega(D_0)$ bits suffice for vanishing error gap.
\end{enumerate}
\end{theorem}

Unlike Theorem~\ref{thm:comm}(2), Theorem~\ref{thm:interactive} governs worst case total communication and imposes no likelihood recovery or per sender mutual information conclusion on the transcript, since full recovery of $L$ fails in two rounds as shown in Section~\ref{sec:open}.

Throughout this section we work directly in the general noisy model of Theorem~\ref{thm:noisy} at $w \to \infty$ and $T \to t \in (0,\infty)$. Recall $D_0 = m/w$ and the exact identity
\[
  \rho D_0 = a^2 p D_0 = a^2 \frac{m}{n}\sqrt{\frac{mn}{n-m}} = \sqrt{T},
\]
valid for all $1 \le m < n$ and $a \in (0,1]$, together with $D_0 = \sqrt{mn/(n-m)} \le \min(m,n)/w = o(\min(m,n))$ and $D_0 = w/(1-p) \ge w \to \infty$.

% ---------------------------------------------------------------------
\subsection{Sharp \texorpdfstring{$\Theta(D_0)$}{Theta(D0)} threshold without interaction}\label{sec:comm-lower}\label{sec:comm-upper}

We first prove Theorem~\ref{thm:comm}(1): $o(D_0)$ bits or mutual information erase all statistical signal via Boolean hypercontractivity, whereas $O_{t,\varepsilon}(D_0)$ deterministic simultaneous bits suffice to match $R_{n,m}(u)$ within any fixed gap $\varepsilon > 0$.

\noindent\textbf{One way lower bound.}
Let $Z \in \{X,Y\}$ be the sender, $Z'$ the other string, and $\cM_Z = (\Rpub, M_Z)$ the sender's message with public coins, allowing independent private coins at the sender. Let $K$ be the conditional expectation operator taking functions of $Z$ to functions of $Z'$ under $\PP$. By~\eqref{eq:L-walsh}, on Walsh degree $r$, $K$ acts via $a^r (p_{I,J})$ or its transpose. Every $J$ column sum of $(p_{I,J})$ equals $1$ and every $I$ row sum equals $\binom{m}{r}/\binom{n}{r} \le p^r$, so Schur's test bounds the squared operator norm on degree $r$ by $\rho^r$ where $\rho = a^2 p$; degrees missing on one side contribute zero. Under the fair product marginals, the Boolean noise inequality~\cite[Ch.~9]{ODo14} gives
\[
  \|K f\|_2 \le \|T_{\sqrt{\rho}} f\|_2 \le \|f\|_{1+\rho},
\]
where $T_\lambda$ multiplies Walsh degree $r$ by $\lambda^r$. For a $b$ bit budget, including the sender's private coins in $\Rpub$ can only increase total variation while keeping at most $2^b$ messages per realization of the expanded public tape. Fixing a realization of the tape, let $q_s = \Pr_{\QQ}[M_Z = s] > 0$. The likelihood ratio given message $s$ is $K(\1_s/q_s)$, so the conditional second moment of the compressed likelihood $L_{\mathrm{msg}}$ satisfies
\begin{equation}\label{eq:hyper-L2}
  \EE_{\QQ}[L_{\mathrm{msg}}^2 \mid \text{tape}]
  = \sum_s q_s \|K(\1_s/q_s)\|_2^2
  \le \sum_s q_s^{1 - 2\rho/(1+\rho)}
  \le 2^{2b\rho/(1+\rho)},
\end{equation}
using concavity of $q \mapsto q^{(1-\rho)/(1+\rho)}$ across at most $2^b$ messages summing to $1$. Since $\rho D_0 = \sqrt{T} = O(1)$, taking $b = o(D_0)$ drives the right hand side to $1$ uniformly over the tape, proving $\TV(\PP_{\cM_Z, Z'}, \QQ_{\cM_Z, Z'}) = o(1)$.

To extend this directly to any protocol with $I(Z; M_Z \mid \Rpub) = o(D_0)$ without conditioning on private coins, fix a realization of $\cM_Z = (\Rpub, M_Z)$ and let $f = \mathrm{d}\QQ_{Z \mid \cM_Z}/\mathrm{d}\QQ_Z \ge 0$ with $\EE_{\QQ_Z}[f] = 1$, so the conditional likelihood ratio of $Z'$ given $\cM_Z$ is $K f$. For any truncation threshold $\lambda > 0$, split $f = g + r$ where $g = \min(f, e^\lambda)$, $r = (f - e^\lambda)_+ \ge 0$, and $q = \EE_{\QQ_Z}[r] = 1 - \EE_{\QQ_Z}[g]$. Since $\|g\|_{1+\rho}^{1+\rho} \le e^{\rho\lambda}$ and $\EE_{\QQ_{Z'}}[K g] = 1 - q$, the hypercontractive bound gives $\|K g - 1\|_2^2 \le e^{2\rho\lambda/(1+\rho)} - 1 + 2q$, and hence $\EE_{\QQ_{Z'}}|K f - 1| \le \|K g - 1\|_2 + q$. Using $u\log u \ge \lambda(u - e^\lambda)_+ - e^{-1}$ yields $\EE[q] \le (I + e^{-1})/\lambda$ where $I = I(Z; M_Z \mid \Rpub)$. Applying Jensen's inequality to $\sqrt{\cdot}$ gives
\[
  2\,\TV(\PP_{\cM_Z, Z'}, \QQ_{\cM_Z, Z'})
  = \EE_{\cM_Z}\big[\EE_{\QQ_{Z'}}|K f - 1|\big]
  \le \sqrt{e^{2\rho\lambda/(1+\rho)} - 1 + 2\,\EE[q]} + \EE[q].
\]
When $I = o(D_0)$ and $\rho D_0 = \sqrt{T} = O(1)$, choosing $\lambda = \sqrt{(I+1)/\rho}$ makes both $\rho\lambda$ and $\EE[q]$ at most $\sqrt{(I+1)\rho} = o(1)$, proving $\TV(\PP_{\cM_Z, Z'}, \QQ_{\cM_Z, Z'}) = o(1)$. (Note that a pointwise bound conditioned on $Z'$ fails: without flips, given the all ones trace $Y = +^m$ of probability $2^{-m}$, the single bit $\1_{\{\sum_i X_i > m/2\}}$ separates $\PP$ and $\QQ$ almost perfectly.)

\noindent\textbf{Deterministic simultaneous upper bound.}
Conversely, fix $\varepsilon > 0$. By Lemma~\ref{lem:kernel}, Corollary~\ref{cor:tail}, and the two isometries, $L$ can be approximated to arbitrary fixed $L^2(\QQ)$ accuracy for all large $n$ by a finite polynomial in first order sums over fixed bounded time separated boxes in $\Omega$. For a small constant $\delta_0 > 0$, partition $X$ into intervals of length $\lfloor \delta_0 w/p \rfloor$ and $Y$ into intervals of length $\lfloor \delta_0 w \rfloor$, allowing shorter final intervals. Because $w/p \ge w \to \infty$, the numbers of intervals on both sides satisfy
\begin{align*}
  \left\lceil \frac{n}{\lfloor \delta_0 w/p \rfloor} \right\rceil &= (1 + o(1))\,\frac{D_0}{\delta_0}, &
  \left\lceil \frac{m}{\lfloor \delta_0 w \rfloor} \right\rceil &= (1 + o(1))\,\frac{D_0}{\delta_0},
\end{align*}
even at general densities $p \in (0,1)$ in Theorem~\ref{thm:noisy}. Retain only pairs of intervals whose entire cell rectangle lies inside a given box; the lost area per fixed box is $O(\delta_0) + o(1)$, costing arbitrarily little in $L^2$ by isometry. Each box sum takes the form $\sum_{A,B} c_{AB} U_A V_B$, where $U_A, V_B$ are normalized interval sign sums with mean $0$, variance $1$, and fourth moment at most $3$. Quantizing each $U_A$ and $V_B$ deterministically into a fixed finite alphabet of bins and reconstructing by conditional means $\widehat{U}_A, \widehat{V}_B$ achieves uniformly small mean squared error. Because boxes in any allowed product use disjoint intervals on both sides, telescoping bounds the polynomial's $L^2$ error. Thus $O_{t,\varepsilon}(D_0)$ deterministic bits per party allow the referee to approximate $L$ within $L^2$ error $\varepsilon$, so thresholding $\EE_{\QQ}[L \mid M_X, M_Y]$ incurs excess error at most $\varepsilon$ uniformly over all $u > 0$. Diagonalizing over $\varepsilon \downarrow 0$ achieves vanishing excess error whenever both budgets are $\omega(D_0)$, completing Theorem~\ref{thm:comm}(1).

% ---------------------------------------------------------------------
\subsection{Forced recovery of \texorpdfstring{$L$}{L} and diverging mutual information}\label{sec:comm-recover}\label{sec:comm-prec}

All expectations and norms below are under $\QQ$. For any kernel $g \in L^2(\Omega)$, let $M_n(g)$ be the matrix with entries $\sqrt{\Delta}$ times the cell averages of $g$, oriented so that $(Z')^\top M_n(g) Z$ is its first order sum with rows on the receiver side $Z'$ and columns on the sender side $Z$; then $\|M_n(g)\|_\Frob \le \|g\|_2$.

The centerpiece of Theorem~\ref{thm:comm}(2) is the following rigidity lemma, proved in Appendix~\ref{app:comm} via degree $1$ projection onto $Z'$, Malliavin integration by parts, the Airy density bound, and Wiener--Tauberian Fourier uniqueness: matching optimal error at a single fixed threshold $u > 0$ forces each constrained sender's message to recover \emph{every} fixed $L^2(\Omega)$ linear measurement of that sender.

\begin{lemma}[All kernel linear recovery; proved in Appendix~\ref{app:comm}]\label{lem:kernel-rec}
Assume $w \to \infty$ and $T \to t \in (0,\infty)$. Suppose a simultaneous or one way protocol achieves vanishing excess risk at a single fixed cost $u > 0$. For each constrained sender $Z \in \{X,Y\}$, let $\cM_Z = (\Rpub, M_Z)$ and $\widehat{Z} = \EE_{\QQ}[Z \mid \cM_Z]$. Then for every fixed kernel $g \in L^2(\Omega)$,
\begin{equation}\label{eq:all-kernel}
  \EE_{\QQ}\|M_n(g)(Z - \widehat{Z})\|_2^2 = o(1).
\end{equation}
\end{lemma}

From Lemma~\ref{lem:kernel-rec}, both halves of Theorem~\ref{thm:comm}(2) follow directly, as sketched in Figure~\ref{fig:rigidity}.

\begin{proof}[Proof of Theorem~\ref{thm:comm}(2a): forced recovery of $L$]
Apply Lemma~\ref{lem:kernel-rec} to any fixed box indicator $M = M_n(\1_B)$ with $X$ on the right. In the one way model with Alice sending to Bob, $Y^\top M(X - \widehat{X}) \to 0$ in $L^2$ directly recovers the box sum from $\cT = (\cM_X, Y)$, and symmetrically when Bob sends to Alice. In the simultaneous model, apply~\eqref{eq:all-kernel} to both senders and write
\[
  Y^\top M X - \widehat{Y}^\top M \widehat{X} = Y^\top M(X - \widehat{X}) + (Y - \widehat{Y})^\top M \widehat{X}.
\]
The first term vanishes in $L^2$ by~\eqref{eq:all-kernel} and independence of $Y$ from $(X, \cM_X)$. Conditioning on $\Rpub$, the pairs $(X, M_X)$ and $(Y, M_Y)$ are independent, so the second term equals $\EE[(Y-\widehat{Y})^\top M X \mid Y, M_Y, M_X, \Rpub]$, whose squared norm is at most $\EE\|M^\top(Y - \widehat{Y})\|_2^2 \to 0$ by conditional Jensen and~\eqref{eq:all-kernel} for sender $Y$.

Now fix $\varepsilon > 0$ and approximate $L$ in $L^2(\QQ)$ to accuracy $\varepsilon$ by a finite polynomial $Q_n$ in a fixed finite vector of time separated box sums having converging second moment $\EE[Q_n^2] \to \EE[Q^2]$, hence uniformly integrable square. Choose a continuous bounded cutoff $\chi_R(z)$ equal to $z$ on $|z| \le R$ with $R$ large enough that $\|Q_n - \chi_R(Q_n)\|_2 \le \varepsilon$ for all large $n$. Because the fixed dimensional vector of box sums is tight under $\QQ$ and its $\cT$ measurable estimate converges to it in $L^2(\QQ)$, uniform continuity on compact sets and boundedness of $\chi_R$ give $\|\chi_R(Q_n) - \chi_R(\widehat{Q}_n)\|_2 \to 0$, where $\widehat{Q}_n$ substitutes the recovered box sums. Sending $\varepsilon \downarrow 0$ establishes
\begin{equation}\label{eq:L2-recover}
  \EE_{\QQ}\big[(L - \EE_{\QQ}[L \mid \cT])^2\big] = o(1).
\end{equation}
Since $\min(\cdot, u')$ is $1$ Lipschitz, thresholding $\EE_{\QQ}[L \mid \cT]$ at $u'$ recovers optimal error uniformly across \emph{all} thresholds $u' > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comm}(2b): diverging mutual information via sliding windows]
Apply Lemma~\ref{lem:kernel-rec} to the single strip indicator $g(s,x) = \1_{\{0 < x \le 1\}} \in L^2(\Omega)$ with $\|g\|_2 = 1$. We treat the two sender directions in parallel:
\begin{itemize}[leftmargin=1.4em, itemsep=2.5pt, topsep=3pt]
  \item \emph{Case 1: $Z = X$ sends, $Z' = Y$ receives.} For every integer $j \in [m/4, 3m/4]$, define the normalized window sum and its posterior mean
  \[
    S_j = \sqrt{\frac{p}{w}} \sum_{j < pi \le j + w} X_i,
    \qquad
    \widehat{S}_j = \EE_{\QQ}[S_j \mid \cM_X] = \sqrt{\frac{p}{w}} \sum_{j < pi \le j + w} \widehat{X}_i.
  \]
  Because $D_0 = m/w \ge w \to \infty$, every window lies strictly inside $[n]$ eventually. Since $\sqrt{\Delta} = m^{-1/2}\sqrt{p/w}$, the $j$th row of $M_n(g)$ agrees with the coefficient vector of $S_j/\sqrt{m}$ at every $i \in [n]$ except at most two boundary cells, whose total squared Frobenius discrepancy $E$ across all rows is at most $2m\Delta = 2p/w = o(1)$. Since $\mathrm{Cov}(X - \widehat{X} \mid \Rpub) \preceq I$, Lemma~\ref{lem:kernel-rec} yields
  \[
    \frac{1}{m}\sum_{m/4 \le j \le 3m/4} \EE_{\QQ}\big[(S_j - \widehat{S}_j)^2\big]
    \le 2\,\EE_{\QQ}\|M_n(g)(X - \widehat{X})\|_2^2 + 2\|E\|_\Frob^2 = o(1).
  \]
  Grouping $j \in [m/4, 3m/4]\cap\ZZ$ modulo $L_Y = \lceil w \rceil$ and picking a deterministic residue class $a^*$ minimizing unconditional average mean squared error yields $r = |J^*| = (\frac{1}{2} + o(1)) D_0$ pairwise disjoint windows of size $N_j = w/p + O(1) \to \infty$, whose sums $(S_j)_{j \in J^*}$ are mutually independent under $\QQ$ with average mean squared error $o(1)$.

  \item \emph{Case 2: $Z = Y$ sends, $Z' = X$ receives.} Symmetrically, for every integer $i \in [n/4, 3n/4]$, define $S_i = w^{-1/2} \sum_{pi - w \le j < pi} Y_j$ and $\widehat{S}_i = \EE_{\QQ}[S_i \mid \cM_Y]$. Boundary cells contribute squared Frobenius discrepancy at most $2n\Delta = 2/w = o(1)$, and picking the best deterministic residue class modulo $L_X = \lceil w/p \rceil$ yields $r = |I^*| = (\frac{1}{2} + o(1)) D_0$ pairwise disjoint windows of size $M_i = w + O(1) \to \infty$ whose sums are mutually independent under $\QQ$ with average mean squared error $o(1)$.
\end{itemize}

In either direction, denote the selected independent window sums by $(S_\ell)_{\ell=1}^r$ and their posterior means by $\widehat{S}_\ell = \EE_{\QQ}[S_\ell \mid \cM_Z]$. Each $S_\ell$ is a normalized sum of $N_\ell \to \infty$ independent fair signs, so the binomial maximal atom bound gives $\sup_{y \in \RR} \Pr_{\QQ}[|S_\ell - y| \le \delta] \le C\delta + o(1) =: \alpha_n(\delta)$ for every fixed $\delta > 0$. Fix $\delta > 0$ with $C\delta < 1/2$, set $E_\ell = \{|S_\ell - \widehat{S}_\ell| \le \delta\}$, and write $p_\ell = \Pr_{\QQ}[E_\ell]$ and $q_\ell = (\QQ_{S_\ell} \otimes \QQ_{\cM_Z})(E_\ell) \le \alpha_n(\delta)$. By Markov's inequality, $\frac{1}{r}\sum_{\ell=1}^r (1 - p_\ell) \le \delta^{-2}\cdot \frac{1}{r}\sum_{\ell=1}^r \EE_{\QQ}[(S_\ell - \widehat{S}_\ell)^2] = o_\delta(1)$. Since $(S_1,\dots,S_r)$ are mutually independent deterministic functions of $Z$ independent of $\Rpub$, data processing, superadditivity of mutual information across independent coordinates, and binary KL data processing yield
\begin{align*}
  I(Z; M_Z \mid \Rpub) = I(Z; \cM_Z)
  &\ge I(S_1,\dots,S_r; \cM_Z)
   \ge \sum_{\ell=1}^r I(S_\ell; \cM_Z) \\
  &\ge \sum_{\ell=1}^r \left(p_\ell \log\frac{1}{q_\ell} - \log 2\right)
   \ge r\left[(1 - o_\delta(1))\log\frac{1}{C\delta + o(1)} - \log 2\right].
\end{align*}
Dividing by $D_0$, taking $n \to \infty$, and sending $\delta \downarrow 0$ proves $I(Z; M_Z \mid \Rpub)/D_0 \to \infty$, completing Theorem~\ref{thm:comm}(1--2).
\end{proof}

% ---------------------------------------------------------------------
\subsection{Interactive lower bounds at criticality}\label{sec:comm-interactive}

We now turn to Theorem~\ref{thm:interactive} at $w \to \infty$ and $T \to t \in (0,\infty)$, where the upper bounds follow immediately from the one way restriction of Section~\ref{sec:comm-upper}. Write $\cH = L^2(\Omega)$, $L_n = L$, and orient $M_n(g) \in \RR^{m \times n}$ with rows on $Y$ and columns on $X$ so that $Z_n(g) = Y^\top M_n(g) X$, $\|M_n(g)\|_\Frob \le \|g\|_2$, and $\|M_n(g)\|_\Frob \to \|g\|_2$. By Schur's test and $\Delta w^2/p = w/m = D_0^{-1}$, every bounded box $B \subset \Omega$ and fixed $g \in \cH$ satisfy
\begin{equation}\label{eq:int-op}
  \|M_n(\1_B)\|_\op = O_B(D_0^{-1/2}), \qquad
  \|M_n(g)\|_\op = o(1),
\end{equation}
and bounded boxes with a fixed positive time gap have disjoint row and column sets eventually. Moreover, truncating~\eqref{eq:L-chaos} and~\eqref{eq:W-chaos} via Corollary~\ref{cor:tail} and Lemma~\ref{lem:kernel} provides, for every $\eta > 0$, a fixed finite polynomial $P_\eta$ in time separated bounded rational boxes such that
\begin{equation}\label{eq:int-boxes}
  \limsup_{n\to\infty} \|L_n - 1 - P_\eta(Z_n)\|_{L^2(\QQ)} \le \eta,
  \qquad
  \|V - 1 - P_\eta(W)\|_2 \le \eta,
\end{equation}
where $V = \cW_t$.

The engine for both parts of Theorem~\ref{thm:interactive} is an interactive bilinear correlation inequality, proved in Appendix~\ref{app:comm} by differentiating the interactive Gaussian relative entropy bound of Hadar et al.~\cite[Cor.~1, (72)]{HLPS19} at zero correlation.

\begin{lemma}[Interactive bilinear correlation inequality; proved in Appendix~\ref{app:comm}]\label{lem:int-corr}
Let $G_X, G_Y$ be independent standard Gaussian column vectors of any finite dimensions, let $M$ be any compatible real matrix, and let $F \in \{0,1\}$ be the output of any $b$ bit randomized interactive binary protocol, with public and private coins and speaker and termination schedule determined by the transcript and public coins, on $(G_X, G_Y)$. Then
\begin{equation}\label{eq:int-score}
  \big|\EE[F G_Y^\top M G_X]\big| \le C_0 \sqrt{b + 1}\,\|M\|_\op
\end{equation}
with $C_0 = 2$. The same bound with $C_0 = 2$ holds when $G_X, G_Y$ are independent fair sign vectors in $\{-1,1\}^{d_1}, \{-1,1\}^{d_2}$.
\end{lemma}

Part~1 of Theorem~\ref{thm:interactive} follows immediately from Lemma~\ref{lem:int-corr}.

\begin{proof}[Proof of Theorem~\ref{thm:interactive}(1)]
Fix $\eta > 0$ and the polynomial $P_\eta$ from~\eqref{eq:int-boxes}. Since $\EE_{\PP}[F_n] - \EE_{\QQ}[F_n] = \EE_{\QQ}[F_n(L_n - 1)]$ and $|F_n| \le 1$, Cauchy--Schwarz and~\eqref{eq:int-boxes} give $|\EE_{\PP}[F_n] - \EE_{\QQ}[F_n] - \EE_{\QQ}[F_n P_\eta(Z_n)]| \le \eta + o(1)$. For any monomial $Z_n(\1_{B_1})\cdots Z_n(\1_{B_r})$ ($r \ge 1$) of $P_\eta$, the row sets and column sets of $B_1,\dots,B_r$ are pairwise disjoint for large $n$. Condition on all signs of $X$ outside $B_1$'s column set and all signs of $Y$ outside $B_1$'s row set: the product $J = \prod_{\ell=2}^r Z_n(\1_{B_\ell})$ is now fixed with $\EE_{\QQ}|J| \le \prod_{\ell=2}^r |B_\ell|^{1/2} = O(1)$, the remaining signs are independent and fair, and the protocol restricts to a $b_n$ bit interactive protocol on them. Applying Lemma~\ref{lem:int-corr} conditionally to $B_1$ and averaging gives
\[
  \big|\EE_{\QQ}[F_n J Z_n(\1_{B_1})]\big| \le C_0 \sqrt{b_n + 1}\,\|M_n(\1_{B_1})\|_\op\,\EE_{\QQ}|J|.
\]
Summing over the finitely many monomials of $P_\eta$ and using~\eqref{eq:int-op} gives $|\EE_{\PP}[F_n] - \EE_{\QQ}[F_n]| \le \eta + o(1) + C_\eta \sqrt{(b_n + 1)/D_0}$. Letting $n \to \infty$ with $b_n = o(D_0)$ and then $\eta \downarrow 0$ proves part~1.
\end{proof}

\input{fig/interactive}

For part~2 of Theorem~\ref{thm:interactive}, proving that single threshold optimality still requires $\omega(D_0)$ worst case interactive bits even though two rounds break likelihood recovery, we combine Lemma~\ref{lem:int-corr} with a six step geometric obstruction on the decision boundary, summarized in Figure~\ref{fig:interactive} and carried out in full in Appendix~\ref{app:comm}. Assuming for contradiction that $b_n \le B_0 D_0$ along a subsequence with vanishing excess error at threshold $u$, Step~1 exhibits a deterministic crossing gradient $f_0 \in \cH$ at level $u$ whose spatial Fourier transform is almost everywhere nonzero. Step~2 couples the exact discrete inputs $(X,Y)$ to local block Gaussian vectors $(x,y)$ via exact quantile transforms, and Step~3 uses the Wiener--Tauberian rank obstruction and singular value clipping to construct a contraction $C_n$ making $\|B_n(f_0) C_n\|_\op \le \gamma/\sqrt{D_0}$ while preserving squared Frobenius norm at least $K\gamma^2$ for $K > (5 C_0\sqrt{2\pi B_0}/3)^2$. Step~4 freezes a low rank subspace $\cF_n$ and applies Lemma~\ref{lem:int-corr} to the remaining free Gaussians $(G_X, G_Y)$ to obtain an $e$ uniform conditional correlation bound along the perturbed white noise $W_e$. Finally, Steps~5 and~6 linearize $V(W_e)$ uniformly along a deterministic shift $W_0 + \lambda h$ through the crossing point and evaluate at rational shifts $\lambda_j \to \lambda_*$, where Gaussian regression contradicts the upper bound for large $K$.

The proof of the supercritical communication bounds in Theorem~\ref{thm:comm}(3) builds on the binned path construction of Section~\ref{sec:exp-path} and is presented in Appendix~\ref{sec:exp-comm}.

%% file: fig/interactive.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small, scale=0.95, transform shape]
% Row 1: Step 1 -> Step 2
\node[cardBlue, text width=5.5cm, minimum height=1.35cm] (c1) at (0, 0) {%
  \textbf{1.\; Boundary Crossing}\\[3pt]
  {\scriptsize Find a smooth crossing at level $u$\\[1pt]
   with nonzero-frequency gradient $f_0$}%
};

\node[cardGray, text width=5.5cm, minimum height=1.35cm] (c2) at (7.0, 0) {%
  \textbf{2.\; High-Rank Clipping}\\[3pt]
  {\scriptsize Couple inputs to local Gaussians;\\[1pt]
   clip singular values of $f_0$ past rank $K D_0$}%
};

% Row 2: Step 4 <- Step 3 (clean U-turn flow)
\node[cardTeal, text width=5.5cm, minimum height=1.35cm] (c3) at (7.0, -2.35) {%
  \textbf{3.\; Freeze \& Bound}\\[3pt]
  {\scriptsize Freeze low-rank directions; Lemma~\ref{lem:int-corr}\\[1pt]
   bounds correlation uniformly in $e$}%
};

\node[cardAmber, text width=5.5cm, minimum height=1.35cm] (c4) at (0, -2.35) {%
  \textbf{4.\; Zoom \& Contradict}\\[3pt]
  {\scriptsize Linearize along crossing line as $e \downarrow 0$;\\[1pt]
   Gaussian regression breaks $O(D_0)$ bits}%
};

\draw[figarr] (c1.east) -- (c2.west);
\draw[figarr] (c2.south) -- (c3.north);
\draw[figarr] (c3.west) -- (c4.east);
\end{tikzpicture}
\caption{High level roadmap of Theorem~\ref{thm:interactive}(2) (interactive $\omega(D_0)$ lower bound without likelihood recovery). Full six step details appear in Appendix~\ref{app:int-step}.}
\label{fig:interactive}
\end{figure}

%% file: sec/6algs.tex
% =====================================================================
% SECTION 6: FAST DETERMINISTIC DISTINGUISHERS
% =====================================================================
\section{Fast Deterministic Distinguishers}\label{sec:algs}

We now formally state our algorithmic theorem and construct our deterministic distinguishers for Theorem~\ref{thm:algs} and Theorem~\ref{thm:noisy}, summarized in Algorithms~\ref{alg:bucket-dp},~\ref{alg:band-test}, and~\ref{alg:path-max}. Throughout, we count bit operations with random access to arrays of polynomial length, writing $\tO(\cdot)$ to hide only polylogarithmic factors in $n$; note that $O(n)$ word operations on $O(\log n)$ bit words take $\tO(n)$ bit operations. To keep the main body focused on the algorithmic constructions and correctness proofs, we defer truncation precision accounting, the general density grid polynomial algorithm of Theorem~\ref{thm:noisy}, technical block approximation lemmas, and the supercritical communication proof of Theorem~\ref{thm:comm}(3) to Appendix~\ref{app:algs}.

\begin{theorem}[Two uniform deterministic distinguishers]\label{thm:algs}
Let $m \to \infty$ and $p = m/n \to 0$. Both algorithms below are uniform and deterministic.
\begin{enumerate}[leftmargin=2em, itemsep=2pt, topsep=3pt]
  \item \emph{Up to and including $m = O(n^{2/3})$.} For $T \le 10^{-3}\log w$, a bucket count dynamic program running in $\tO(n)$ bit operations achieves additive error gap $O(w^{-1/1000})$ at every positive rational threshold $u$ of polylogarithmic bit length. Its equal weight detection error is $(1+o(1))R_{n,m}(1)$.
  \item \emph{Above $n^{2/3}$.} For $T \to \infty$, a deterministic algorithm running in $\tO(n + T^2)$ bit operations achieves equal weight detection error $\exp(-(1/(36\sqrt{3}) + o(1))T)$.
\end{enumerate}
\end{theorem}

In Theorem~\ref{thm:algs}(2), since $T^2/(nm) = (1+o(1))(m/n)^5$, the bit complexity $\tO(n+T^2)$ remains $\tO(n)$ up to $m = O(n^{5/6})$ and beats the $O(nm)$ arithmetic operation exact counting baseline whenever $m = o(n/\log^C n)$ for an absolute constant $C > 0$. It also improves substantially over a stronger banded dynamic programming baseline: restricting exact dynamic programming to a Hoeffding diagonal band of width $b = \Theta(\sqrt{m(T+\log n)})$ still takes $\tO(n\sqrt{m(T+\log n)})$ operations, which is $\tO(m^2)$ when $p \to 0$ and $T \gg \log n$, whereas $T^2/m^2 = (1+o(1))(m/n)^4$, achieving up to an $n^{2/3}$ speedup at $m = n^{5/6}$ and beating $\tO(m^2)$ whenever $m = o(n/\log^{C'} n)$.

\begin{remark}[Scope, truncation, and asymptotic constants]\label{rem:scope}
We highlight an important distinction among our algorithmic constructions. In the noiseless critical regime of Theorem~\ref{thm:algs}(1), the \emph{untruncated} bucket count recursion~\eqref{eq:bucket-wt} in Section~\ref{sec:alg-bucket} computes the exact likelihood $L_c = \EE_{\QQ}[L \mid (C_h)_h, Y]$ of the bucket count summary at \emph{every} finite length, with no continuum kernels and no minimum length startup cutoff. Its $\tO(n)$ implementation truncates increments, restricts the index band, and rounds in normalized floating point, incurring an additional $O(n^{-10})$ $L^1(\QQ)$ error; only the analytic approximation bound $\|L - L_c\|_2 = O(w^{-1/1000})$ for $T \le 10^{-3}\log w$ uses a conservative grid parameter $d = \lfloor(\log_2 w)/128\rfloor$, requiring $w \ge e^{1000}$ even at $T = 1$. By contrast, the general density grid polynomial of Appendix~\ref{sec:alg-grid} and the supercritical path test of Section~\ref{sec:exp-path} are purely asymptotic constructions: the former outputs $1$ for $w < 2^{384}$, and the latter falls back on the linear time consistent band test whenever $H \le 2^{4095}$ or $T < 5$. Without flips, passing the two checks $H > 2^{4095}$ and $T \ge 5$ requires $n = T H(H+1)^2 > 5 \cdot 2^{12285}$; below this size the algorithm always uses the fallback. These thresholds reflect simple dyadic parameter choices for a clean asymptotic proof; we claim no finite sample speedup.
\end{remark}

% ---------------------------------------------------------------------
\subsection{The critical bucket count dynamic program}\label{sec:alg-bucket}

Why can we improve upon exact $O(nm)$ dynamic programming down to $\tO(n)$ bit operations throughout $T \le 10^{-3}\log w$? The key structural insight comes from the common space time grid~\eqref{eq:retained-cells} in Appendix~\ref{sec:transfer-quant}: in the noiseless problem ($a = 1$), grouping input positions $i \in [n]$ into buckets $h = \lfloor pi \rfloor \in \{0,\dots,m\}$ and recording only each bucket's size $N_h$ and plus sign count $C_h$ preserves the entire grid polynomial $P_0$.

Under $\QQ$, $X$ is uniform given $(C_h)_h$. Because $P_0$ retains cells via~\eqref{eq:retained-cells}, every square uses entire buckets for each included index $j$, so $P_0$ is already a function of $((C_h)_h, Y)$. Orthogonal projection therefore yields
\[
  L_c = \EE_{\QQ}[L \mid (C_h)_h, Y], \qquad \|L - L_c\|_2 \le \|L - P_0\|_2 = O(w^{-\eta}),
\]
where $\eta = 10^{-3}$. Crucially, $L_c$ is the \emph{exact} likelihood of the summarized bucket count experiment at every finite length, with no continuum kernels and no minimum length startup cutoff. As shown in Appendix~\ref{sec:transfer-quant}, the $1$ Lipschitz property of $\min(\cdot, u)$ and Cauchy--Schwarz $1 \le R_{n,m}(1)(1 + \EE_{\QQ}[L^2])$ immediately convert $\|L - L_c\|_2 = O(w^{-\eta})$ into additive error gap $O(w^{-\eta})$ across all $u > 0$ and relative equal weight error $(1+o(1))R_{n,m}(1)$ throughout $T \le 10^{-3}\log w$. Algorithm~\ref{alg:bucket-dp} gives the truncated $\tO(n)$ implementation.

\input{algo/bucket_dp}

\noindent\textbf{Explicit untruncated recursion.}
Maintain the cumulative weight of each output index $j$ after processing a prefix of buckets, starting at index $0$ with weight $1$. For a bucket of size $N$ and plus count $C$, extend index $j$ by $r \in [0, \min(N, m-j)]$ output signs; if $Y_{j+1},\dots,Y_{j+r}$ contain $v$ plus signs, multiply by the hypergeometric transition weight
\begin{equation}\label{eq:bucket-wt}
  2^r \binom{C}{v}\binom{N - C}{r - v}\Big/\binom{r}{v}.
\end{equation}
Sum contributions at equal next indices, read off index $m$ at the end, and divide by $\binom{n}{m}$. Before truncation and rounding, this recursion computes $L_c$ \emph{exactly}: a uniform $r$ subset of a randomly permuted bucket has $v$ plus signs with hypergeometric probability $\binom{C}{v}\binom{N-C}{r-v}/\binom{N}{r}$, its $\binom{r}{v}$ orderings are equiprobable, and the $\binom{N}{r}$ choices of positions cancel the denominator, while buckets are independent given $(C_h)_h$ under $\QQ$.

Appendix~\ref{app:algs} verifies that truncating increments at $r \le 32\lceil\log_2(2n)\rceil$, restricting to a diagonal band of half width $\lceil\sqrt{12m\lceil\log_2(2n)\rceil}\rceil$, and using $64\lceil\log_2(2n)\rceil$ bit normalized floating point incurs only $O(n^{-10})$ additional $L^1(\QQ)$ error in $(n + m^{3/2})\,\mathrm{polylog}\,n = \tO(n)$ bit operations throughout $T \le 10^{-3}\log w$, completing Theorem~\ref{thm:algs}(1). At general densities $p \in (0,1)$ and nonzero flip probabilities (Theorem~\ref{thm:noisy}), Appendix~\ref{sec:alg-grid} evaluates the grid polynomial $P_0$ directly via fast signed integer convolutions in $\tO(n)$ bit operations.

% ---------------------------------------------------------------------
\subsection{Linear word time consistent band test}\label{sec:alg-band}

When $T \to \infty$, even outside $\kappa \to 0$, and only vanishing error probability is required, an elementary linear time correlation statistic inside a diagonal band of half width $b = w T^{1/4}$ already suffices (Algorithm~\ref{alg:band-test}), establishing the algorithmic assertion in Theorem~\ref{thm:sharp}(3) and serving as the finite length fallback for Algorithm~\ref{alg:path-max}.

\input{algo/band_test}

Set $b = w T^{1/4}$ and compute
\[
  T_{\mathrm{band}} = \sum_{i=1}^n X_i \sum_{\substack{1 \le j \le m \\ |j - pi| \le b}} Y_j,
\]
declaring the correlated world when $T_{\mathrm{band}} > am/2$. Prefix sums or two moving endpoints compute $T_{\mathrm{band}}$ in $O(n+m)$ word operations, hence $\tO(n)$ bit operations. Under $\QQ$, $\EE_{\QQ}[T_{\mathrm{band}}] = 0$ and $\Var_{\QQ}(T_{\mathrm{band}}) \le n(2b+1)$ by orthogonality. Under $\PP$ given $A$, write $Y_j = X_{A(j)}\epsilon_j$ with $\EE[\epsilon_j] = a$: the conditional mean equals $a$ times the number of retained pairs in the band, the diagonal variance is at most $m$, and each unordered off diagonal input pair contributes at most twice, giving conditional variance at most $m + 2n(2b+1)$.

For each retained position $i$, its index minus one is hypergeometric with parameters $(n-1, m-1, i-1)$, mean within $1$ of $pi$, and variance $O(w^2)$, so the expected fraction of retained pairs outside the band is $O(T^{-1/2})$. By Markov's inequality, at most a quarter are missed except with probability $O(T^{-1/2})$, on which event the conditional mean is at least $3am/4$. Because $a^2 m^2/(nw) = \sqrt{T}$, Chebyshev's inequality on both worlds gives total error $O(T^{-1/4})$. Rounding a known rational $a$ to $2\lceil\log_2 n\rceil$ fractional bits preserves consistency and the linear word operation bound.

% ---------------------------------------------------------------------
\subsection{Supercritical path maximum algorithm for the optimal exponent}\label{sec:exp-path}

To achieve the \emph{exact} supercritical error exponent $T/(36\sqrt{3})$ in $\tO(n + T^2)$ bit operations, we turn the rounded cut upper bound of Appendix~\ref{sec:cuts} into an explicit layered dynamic program (Algorithm~\ref{alg:path-max}). Instead of summing over all alignments, the test searches for the highest scoring sequence of rounded cuts $q_0, q_1, \dots, q_k$ across $k$ blocks of slowly growing time $B = O(\sqrt{\log\log H})$.

\input{algo/path_max}

Assume $H, T \to \infty$ with known rational $a$ of polylogarithmic bit length. Set
\[
  d = \big\lfloor \log_2 \lceil \log_2 H \rceil \big\rfloor, \qquad
  b_* = \max\big(5, \lfloor \sqrt{d} \rfloor\big), \qquad
  k = \max\big(1, \lfloor T/b_* \rfloor\big), \qquad
  B = T/k.
\]
Then $B \to \infty$, eventually $B \le 2\sqrt{d} = O(\sqrt{\log\log H})$ and $d/B \to \infty$, and $d = O(\log\log n)$. Split $[n]$ into $k$ balanced input blocks of lengths $b_i \in \{\lfloor n/k \rfloor, \lceil n/k \rceil\}$, put $n_i = \sum_{j=1}^i b_j$, $g = \lfloor 1/s \rfloor$, and set
\[
  \epsilon = 2^{-d}, \qquad \gamma = \epsilon^4, \qquad G_{\mathrm{bin}} = 2^{8d}, \qquad
  D_{\mathrm{bin}} = \big\lfloor \sqrt{gv}/G_{\mathrm{bin}} \big\rfloor, \qquad h = G_{\mathrm{bin}} D_{\mathrm{bin}},
\]
so that $h = (1+o(1))H$. If any public legality check ($H \ge 4$, $T \ge 5$, $d \ge 12$, $D_{\mathrm{bin}} \ge 1$, or legal block dimensions) fails, Algorithm~\ref{alg:path-max} runs the consistent $\tO(n)$ band test of Section~\ref{sec:alg-band}.

\noindent\textbf{Layered path graph and two moment risk bound.}
Vertices at layer $i$ are multiples $q_i \in h\ZZ \cap [0,m]$ with $|q_i - p n_i| \le 10 h T$, fixing $q_0 = 0$ and $q_k = h\lfloor m/h \rfloor$, with nondecreasing edges. By Hoeffding's inequality for sampling without replacement summed over $k \le T$ cuts, the true rounded cut path leaves this band under $\PP$ with probability at most $e^{-2T}$ eventually.

For an edge in layer $i$ starting at $q$ with increment $l$, let $P_{q,l} = h D_l$ be the offset free block upper envelope from~\eqref{eq:block-marg} in Appendix~\ref{sec:cuts} at start $q$. A positive edge weight $W_{q,l}$ may depend \emph{only} on the middle input $(g, b_i - g]$ and retained output $(q+h, q+l]$ of that edge, and the test accepts if some path $\mathbf{q} = (q_0, q_1, \dots, q_k)$ achieves $\prod_{i=1}^k W_{q_{i-1}, l_i} \ge 1$ where $l_i = q_i - q_{i-1}$. For each layer $i$ and fixed $0 < \theta < 1$, put
\[
  C_i = \sup_q \sum_{l \in \cE_i(q)} \max\big\{\EE_{\QQ}[W_{q,l}^\theta],\; \EE_{\QQ}[P_{q,l} W_{q,l}^{\theta-1}]\big\},
\]
where $\cE_i(q)$ is the set of legal increments from $q$. Since independence holds across the $k$ blocks of any single fixed path $\mathbf{q}$, applying Markov's inequality at power $\theta$ under $\QQ$ and at power $\theta - 1 < 0$ under $\PP$ (using $\pi_n(m)L = \sum_{\mathbf{q}} S_{\mathbf{q}}$ and $\EE_{\QQ}[S_{\mathbf{q}} \mid \cF_{\mathbf{q}}] \le h^{-1}\prod_{i=1}^k P_{q_{i-1}, l_i}$) gives by backward induction on the layers
\begin{align}
  \Pr_{\QQ}\Big[\exists\,\mathbf{q} : \prod_{i=1}^k W_{q_{i-1}, l_i} \ge 1\Big] &\le \prod_{i=1}^k C_i, \nonumber\\
  \Pr_{\PP}\Big[\text{in band},\; \forall\,\mathbf{q}'\,\prod_i W < 1\Big] &\le \big(h\pi_n(m)\big)^{-1} \prod_{i=1}^k C_i, \nonumber\\
  R_{\mathrm{path}} &\le e^{-2T} + \big(1 + (h\pi_n(m))^{-1}\big) \prod_{i=1}^k C_i. \label{eq:Rpath}
\end{align}

Put $J_b = \lfloor bp/h \rfloor$ and $x = l/h - J_b$. For each central increment $|x| \le \lceil B^2 \rceil$, Algorithm~\ref{alg:path-max} keeps only central margin bins $|j|, |j'| \le d^2$, groups margin pairs $(u,z)$ into coarse bins $(u_0, z_0)$ of width $D_{\mathrm{bin}}$ with summed nonnegative weight $\omega_{u_0, z_0}$, evaluates one shared grid polynomial $P_{u_0, z_0}$ per group, and forms $U_{q,l} = \sum_{(u_0,z_0)} \omega_{u_0, z_0} P_{u_0, z_0}$. Two structural lemmas, proved in Appendix~\ref{app:algs}, control the block moments and the shared polynomial approximation as $B$ and $d$ grow simultaneously.

\begin{lemma}[Uniform rounded block moments at slowly growing $B$; proved in Appendix~\ref{app:algs}]\label{lem:growing-B}
Assume $H, T \to \infty$ with the parameters $d, b_*, k, B, h$ above. Fix $0 < \theta < 1$. Uniformly over both block lengths $b \in \{\lfloor n/k \rfloor, \lceil n/k \rceil\}$ and all legal starting vertices $q$,
\begin{equation}\label{eq:Pl-moments}
  \EE_{\QQ}[P_{q,l}] \le C B^{-1/2} e^{-c|x|/\sqrt{B}}, \qquad
  \sum_{|x| \le \lceil B^2 \rceil} \EE_{\QQ}[P_{q,l}^\theta] \le \exp\big(B\Lambda(\theta) + o_\theta(B)\big).
\end{equation}
\end{lemma}

\begin{lemma}[Shared grid polynomial across a margin group; proved in Appendix~\ref{app:algs}]\label{lem:shared-poly}
In the setting of Lemma~\ref{lem:growing-B}, uniformly over every central increment $|x| \le \lceil B^2 \rceil$, central group $(u_0, z_0)$, and pair $(u,z)$ in that group,
\[
  \big\|L_{u,z}^{\mathrm{mid}} - P_{u_0, z_0}\big\|_2 \le 2^{-d/6 + o(d)}.
\]
Consequently, for all sufficiently large $H$ and $T$, uniformly on every central edge,
\begin{equation}\label{eq:Ul-acc}
  \EE_{\QQ}|U_{q,l} - P_{q,l}| \le \tfrac{1}{2}\cdot 2^{-d/7}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:algs}(2)]
Let $\widetilde{U}_{q,l}$ be the rounded dyadic evaluation of $U_{q,l}$, which satisfies $\EE_{\QQ}|\widetilde{U}_{q,l} - P_{q,l}| \le 2^{-d/7}$ uniformly by Lemma~\ref{lem:shared-poly} and Table~\ref{tab:super-cost}. On each central edge $|x| \le \lceil B^2 \rceil$, set $V_{q,l} = \max(0, \widetilde{U}_{q,l}) + \delta_d$ with $\delta_d = 2^{-\lfloor d/12 \rfloor}$, and round down to a power of two: $W_{q,l} = 2^{\lfloor \log_2 V_{q,l} \rfloor}$. Fix $\theta \in (0,1)$. Because $V_{q,l} \le P_{q,l} + |\widetilde{U}_{q,l} - P_{q,l}| + \delta_d$, $(P_{q,l} - V_{q,l})_+ \le |\widetilde{U}_{q,l} - P_{q,l}|$, and $V_{q,l} \ge \delta_d$, subadditivity gives
\[
  \EE_{\QQ}[V_{q,l}^\theta] \le \EE_{\QQ}[P_{q,l}^\theta] + (\delta_d + 2^{-d/7})^\theta,
  \qquad
  \EE_{\QQ}[P_{q,l} V_{q,l}^{\theta-1}] \le \EE_{\QQ}[V_{q,l}^\theta] + \delta_d^{\theta-1} 2^{-d/7}.
\]
Both $\delta_d^\theta \le 2\cdot 2^{-\theta d/12}$ and $\delta_d^{\theta-1} 2^{-d/7} \le 2^{-5d/84}$ decay exponentially in $d$, while $B = O(\sqrt{d})$. Rounding down to $W_{q,l} \in (V_{q,l}/2, V_{q,l}]$ preserves $W_{q,l}^\theta \le V_{q,l}^\theta$ and inflates $P_{q,l} W_{q,l}^{\theta-1}$ by at most $2^{1-\theta} \le 2$ per block.

On noncentral edges $|x| > \lceil B^2 \rceil$, assign the data independent weight $W_{q,l} = 2^{-\lfloor |x|/K_{\mathrm{far}}\rfloor}$ with $K_{\mathrm{far}} = \lceil B^{3/4} \rceil$. Summing over $|x| > \lceil B^2 \rceil$, we have $\sum W_{q,l}^\theta = O_\theta(B^{3/4}) 2^{-\theta B^2/K_{\mathrm{far}}} = e^{-\Omega_\theta(B^{5/4})}$, and using~\eqref{eq:Pl-moments} together with $W_{q,l}^{\theta-1} \le 2^{(1-\theta)|x|/K_{\mathrm{far}}} = e^{O(|x|/B^{3/4})}$ gives $\sum \EE_{\QQ}[P_{q,l}] W_{q,l}^{\theta-1} = O(e^{-(c/2)B^{3/2}})$. Combining Lemma~\ref{lem:growing-B} with the central and noncentral bounds yields $C_i \le 2\exp(B\Lambda(\theta) + o_\theta(B)) = \exp(B\Lambda(\theta) + o_\theta(B))$ for every layer $i$. Substituting $\theta_* = 1/\sqrt{3}$ into~\eqref{eq:Rpath} with $(h\pi_n(m))^{-1} = O(\sqrt{T})$ and $kB = T$ yields $R_{\mathrm{path}} \le \exp(-(1/(36\sqrt{3}) + o(1))T)$.

As detailed in Appendix~\ref{app:algs} and accounted for in Table~\ref{tab:super-cost}, computing all starting shifts $q$ for a fixed layer, increment, group, and square via one signed integer convolution and resolving far predecessors via $K_{\mathrm{far}}$ residue class range maximum trees runs in $\tO(n + T^2)$ bit operations total, proving Theorem~\ref{thm:algs}(2).
\end{proof}

\input{tab/super_cost}

%% file: algo/bucket_dp.tex
\begin{algorithm}[t]
\caption{Critical Bucket-Count Dynamic Program (Noiseless, $T \le 10^{-3}\log w$)}
\label{alg:bucket-dp}
\begin{algorithmic}[1]
\Require Strings $X \in \{-1,1\}^n$, $Y \in \{-1,1\}^m$, rational cost threshold $u > 0$ of polylogarithmic bit length.
\Ensure Decision bit $\phi \in \{0,1\}$ ($1$ declares the correlated world).
\State Set $p \gets m/n$, $s_n \gets \lceil\log_2(2n)\rceil$, $r_{\max} \gets 32 s_n$, and band half-width $B_n \gets \lceil\sqrt{12 m s_n}\rceil$.
\State Partition $[n]$ into buckets $h \in \{0,\dots,m\}$ via $h = \lfloor pi \rfloor$; for each bucket record its size $N_h$ and plus-sign count $C_h$.
\State Precompute prefix sums of plus signs in $Y$ (so the plus count $v$ in any slice $Y_{j+1},\dots,Y_{j+r}$ is queried in $O(1)$ time).
\State Initialize DP table $W_0(0) \gets 1$ (using normalized binary floating-point with $64 s_n$ significand bits and $O(\log n)$ exponent bits, rounding down after each positive operation), and cumulative input count $I_{\mathrm{proc}} \gets 0$.
\For{$h = 0, 1, \dots, m$}
  \State $I_{\mathrm{proc}} \gets I_{\mathrm{proc}} + N_h$; initialize $W_{\mathrm{next}}(j') \gets 0$ for all retained ranks $|j' - p I_{\mathrm{proc}}| \le B_n$.
  \For{each retained rank $j$ from bucket $h-1$ with $W_{\mathrm{curr}}(j) > 0$}
    \For{$r = 0, 1, \dots, \min(N_h, m - j, r_{\max})$}
      \If{$|(j+r) - p I_{\mathrm{proc}}| \le B_n$}
        \State Let $v$ be the number of plus signs in $Y_{j+1},\dots,Y_{j+r}$.
        \State $W_{\mathrm{next}}(j+r) \gets W_{\mathrm{next}}(j+r) + W_{\mathrm{curr}}(j) \cdot 2^r \binom{C_h}{v}\binom{N_h - C_h}{r - v} \big/ \binom{r}{v}$.
      \EndIf
    \EndFor
  \EndFor
  \State $W_{\mathrm{curr}} \gets W_{\mathrm{next}}$.
\EndFor
\State Compute $\binom{n}{m}$ as a running product of $m$ ratios in the same floating-point format, and set $\widehat{L}_c \gets W_{\mathrm{curr}}(m)/\binom{n}{m}$.
\State \Return $\1_{\{\widehat{L}_c > u\}}$ (comparing after aligning exponents).
\end{algorithmic}
\end{algorithm}

%% file: algo/band_test.tex
\begin{algorithm}[t]
\caption{Linear Word-Time Consistent Band Test ($T \to \infty$)}
\label{alg:band-test}
\begin{algorithmic}[1]
\Require Strings $X \in \{-1,1\}^n$, $Y \in \{-1,1\}^m$, known rational sign correlation $a \in (0,1]$.
\Ensure Decision bit $\phi \in \{0,1\}$ ($1$ declares the correlated world).
\State Set $p \gets m/n$, $w \gets \sqrt{m(1-p)}$, $T \gets a^4 m^3/(n(n-m))$, and band half-width $b \gets w T^{1/4}$.
\State Round $a$ to $2\lceil\log_2 n\rceil$ fractional bits (preserving consistency and $O(n+m)$ word operations).
\State Precompute prefix sums $S_Y(k) = \sum_{j=1}^k Y_j$ for $0 \le k \le m$ (or maintain two monotone window pointers).
\State Evaluate the diagonal band correlation in a single linear pass:
\[
  T_{\mathrm{band}} \gets \sum_{i=1}^n X_i \sum_{\substack{1 \le j \le m \\ |j - pi| \le b}} Y_j.
\]
\State \Return $\1_{\{T_{\mathrm{band}} > am/2\}}$.
\end{algorithmic}
\end{algorithm}

%% file: algo/path_max.tex
\begin{algorithm}[t]
\caption{Supercritical Path-Maximum Test ($H, T \to \infty$, Optimal Unit-Cost Exponent)}
\label{alg:path-max}
\begin{algorithmic}[1]
\Require Strings $X \in \{-1,1\}^n$, $Y \in \{-1,1\}^m$, rational sign correlation $a \in (0,1]$ of polylogarithmic bit length.
\Ensure Decision bit $\phi \in \{0,1\}$ achieving unit-cost risk $\exp(-(1/(36\sqrt{3})+o(1))T)$.
\State Set $d \gets \lfloor\log_2\lceil\log_2 H\rceil\rfloor$, $b_* \gets \max(5, \lfloor\sqrt{d}\rfloor)$, $k \gets \max(1, \lfloor T/b_*\rfloor)$, $B \gets T/k$, $g \gets \lfloor 1/s \rfloor$, $\epsilon \gets 2^{-d}$, $\gamma \gets \epsilon^4$, $G_{\mathrm{bin}} \gets 2^{8d}$, $D_{\mathrm{bin}} \gets \lfloor\sqrt{gv}/G_{\mathrm{bin}}\rfloor$, $h \gets G_{\mathrm{bin}} D_{\mathrm{bin}}$, $\delta_d \gets 2^{-\lfloor d/12\rfloor}$, $K_{\mathrm{far}} \gets \lceil B^{3/4}\rceil$, and $L_n \gets \lceil\log_2(2n)\rceil^3$.
\State \textbf{Fallback check:} if $H < 4$, $T < 5$, $d < 12$, $D_{\mathrm{bin}} < 1$, or any block/window dimension is illegal, run Algorithm~\ref{alg:band-test} and \Return its output.
\State Split $[n]$ into $k$ balanced blocks of lengths $b_i \in \{\lfloor n/k\rfloor, \lceil n/k\rceil\}$ with cumulative lengths $n_i = \sum_{r=1}^i b_r$. Define layer-$i$ vertices $q_i \in h\ZZ \cap [0,m]$ satisfying $|q_i - p n_i| \le 10 h T$ (fixing $q_0 = 0$ and $q_k = h\lfloor m/h\rfloor$).
\State \textbf{Stage 1 (Precomputation):} For each of the at most two block lengths $b_i$, compute binomial mass arrays in normalized floating point ($L_n$ significant bits) and round onto $2^{-L_n}\ZZ$ to obtain all central group weights $\omega_{u_0, z_0}$ ($|x| \le \lceil B^2\rceil$, $|j|, |j'| \le d^2$).
\State \textbf{Stage 2 (Batched shift correlations and central edge scores):} For each layer $i = 1,\dots,k$, each central increment $|x| \le \lceil B^2\rceil$, each central group $(u_0, z_0)$, and each grid square $B_{\mathrm{sq}}$:
\State \hspace{1.2em} Run one reversed signed integer FFT convolution of local input bin sums against the global output bin slice to obtain the square sum simultaneously for all $O(T)$ legal starting vertices $q$ in layer $i-1$.
\State \hspace{1.2em} Combine square sums via exact dyadic DAG DP to get $\widetilde{U}_{q,l}$, form $V_{q,l} = \max(0, \widetilde{U}_{q,l}) + \delta_d$, and assign integer log-score $\sigma(q,l) = \lfloor\log_2 V_{q,l}\rfloor$.
\State \textbf{Stage 3 (Layered path maximization):} Initialize $\mathrm{Score}_0(0) \gets 0$. For $i = 1,\dots,k$:
\State \hspace{1.2em} Build $2 K_{\mathrm{far}}$ range-maximum binary trees over previous-layer scores shifted by $\pm u$ on each residue class $v \in \{0,\dots,K_{\mathrm{far}}-1\}$ (where $z = u K_{\mathrm{far}} + v$).
\State \hspace{1.2em} For each vertex $t h$ in layer $i$, maximize over all central predecessors ($|t - z - J_b| \le \lceil B^2\rceil$) directly using $\sigma(zh, (t-z)h)$, and over all far predecessors ($|t - z - J_b| > \lceil B^2\rceil$) via $O(K_{\mathrm{far}})$ range-maximum queries with data-independent penalty $-\lfloor |t - z - J_b|/K_{\mathrm{far}}\rfloor$.
\State \Return $\1_{\{\mathrm{Score}_k(q_k) \ge 0\}}$.
\end{algorithmic}
\end{algorithm}

%% file: tab/super_cost.tex
\begin{table}[t]
\centering
\caption{Bit operation complexity of the supercritical path maximum distinguisher (Section~\ref{sec:exp-path}), totaling $\tO(n + T^2)$ bit operations versus $O(nm)$ arithmetic operations for exact dynamic programming. Full precision and counting proofs appear in Appendix~\ref{app:path-details}.}
\label{tab:super-cost}
\vspace{4pt}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{8.2cm}>{\raggedright\arraybackslash}p{2.6cm}@{}}
\toprule
\textbf{Stage} & \textbf{Key Mechanism} & \textbf{Bit Cost} \\
\midrule
Group weights & Precompute binomial masses and margin bin sums for $\le 2$ block lengths & $\tO(n)$ \\
Shift batched convolutions & One FFT convolution per square evaluates all $O(T)$ starting shifts & $\tO(n + T^2)$ \\
Layered path maximization & $O(B^2)$ central edges plus $2K_{\mathrm{far}}$ range maximum trees per vertex & $\tO(T^2)$ \\
Precision overhead & $L_n = \lceil\log_2(2n)\rceil^3$ bit dyadics keep rounding error $\ll 2^{-d/7}$ & $\mathrm{polylog}\, n$ factor \\
\bottomrule
\end{tabular}
\end{table}

%% file: sec/7hidden.tex
% =====================================================================
% SECTION 7: TWO CRITICAL LAWS FOR DETERMINISTIC HIDDEN WORDS
% =====================================================================
\section{Two Critical Laws for Deterministic Hidden Words}\label{sec:hidden}

In this section we prove Corollary~\ref{cor:js-B} and Theorem~\ref{thm:js-A}, establishing two genuinely distinct critical limiting distributions at the same scale $m = (c + o(1)) n^{2/3}$ ($c > 0$) and refuting the normality and log normality predictions of Janson and Szpankowski~\cite[Conj.~23, p.~24]{JS21} (Conjecture~5.3 in the preprint \emph{arXiv:2003.09584}).

\noindent\textbf{Setup and Conjecture~23 of~\cite{JS21}.}
Let $X = (X_1,\dots,X_n) \in \{-1,1\}^n$ be a fair i.i.d.\ binary text under $\QQ_X$, and let $y = (y_1,\dots,y_m) \in \{-1,1\}^m$ be a deterministic pattern of length $m = m_n$ with $m \to \infty$ and $m = o(n)$ (as allowed by~\cite[Remark~1, p.~4]{JS21}, where the pattern may vary with $n$). Write $Z_{n,y} = Z(X,y)$ for the number of strictly increasing subsequence embeddings of $y$ in $X$, and set
\[
  C_n = \binom{n}{m}, \qquad \mu_n = C_n 2^{-m} = \EE_{\QQ_X}[Z_{n,y}], \qquad
  L_y = \frac{Z_{n,y}}{\mu_n}, \qquad \beta_{n,y} = \frac{\sigma_1^2}{C_n^2},
\]
where $\sigma_1^2$ is the variance of the linear (first Hoeffding) projection of $Z^* = 2^m Z_{n,y} = C_n L_y$ in~\cite[Eqs.~(3.37)--(3.42), pp.~13--14]{JS21}. In~\cite[Eqs.~(2.9)--(2.10), p.~5]{JS21}, the second parameter of $\mathrm{AsN}$ is the variance, so the two predictions of~\cite[Conj.~23, p.~24]{JS21} specialize for fair binary texts to:
\begin{align}
  \frac{L_y - 1}{\sqrt{\beta_{n,y}}} &\Longrightarrow \mathcal{N}(0,1)
  &&\text{when } \beta_{n,y} = o(1) \qquad \text{(\cite[Eq.~(5.2)]{JS21})}, \label{eq:js52}\\
  \frac{\log Z_{n,y} - a_n}{\sqrt{\beta_{n,y}}} &\Longrightarrow \mathcal{N}(0,1)
  &&\text{for some deterministic } a_n \text{ when } m = o(n) \quad \text{(\cite[(5.3)]{JS21})}. \label{eq:js53}
\end{align}
Greedy left to right matching checks each symbol of $y$ against fresh fair bits of $X$, so $\QQ_X(Z_{n,y} = 0) = \Pr(\mathrm{Bin}(n, 1/2) < m) \le e^{-\Omega(n)}$ for every fixed word $y$; assigning any real value to $\log Z_{n,y}$ on $\{Z_{n,y} = 0\}$ does not affect convergence in distribution.

Table~\ref{tab:js-compare} contrasts our two deterministic pattern families at $m = (c + o(1)) n^{2/3}$. Even if a reader carries the small variance hypothesis $\beta_{n,y} = o(1)$ from~\eqref{eq:js52} into~\eqref{eq:js53}, the alternating pattern (Theorem~\ref{thm:js-A}) refutes \emph{both}~\eqref{eq:js52} and~\eqref{eq:js53}, while Corollary~\ref{cor:js-B} rules out \emph{every} nondegenerate affine Gaussian limit for both $Z_{n,y_n}$ and $\log Z_{n,y_n}$ independently of how~\eqref{eq:js53} is parsed.

\input{tab/js_compare}

\begin{corollary}[Deterministic non Gaussian and non log normal hidden word patterns]\label{cor:js-B}
Fix $c > 0$ and any integer sequence $m = m_n = (c + o(1)) n^{2/3}$. There exists a sequence of deterministic binary patterns $y_n \in \{-1,1\}^m$ such that, for a uniform random binary text $X \in \{-1,1\}^n$, the normalized count $L_{y_n} = 2^m Z(X, y_n)/\binom{n}{m}$ converges in distribution to $\cW_{c^3}$ while its linear projection variance satisfies $\beta_{n,y_n} \to \frac{\sqrt{\pi}}{2} c^{3/2}$. In particular, neither $Z(X, y_n)$ nor $\log Z(X, y_n)$ admits any affine normalization converging in distribution to a nondegenerate Gaussian distribution.
\end{corollary}

\begin{theorem}[Critical distribution for alternating words and Conjecture~23 of~\cite{JS21}]\label{thm:js-A}
Fix $c > 0$ and any integer sequence $m = m_n = (c + o(1)) n^{2/3}$, let $y = (y_1,\dots,y_m) \in \{-1,1\}^m$ be the alternating pattern $y_j = (-1)^j$, and put $\tau = c^3/4$ and $G \sim \mathcal{N}(0,\tau)$. For a uniformly random text $X \in \{-1,1\}^n$ under $\QQ_X$, write $C_n = \binom{n}{m}$, $\mu_n = C_n 2^{-m}$, $L_y = Z(X,y)/\mu_n$, and let $\beta_{n,y} = \sigma_1^2/C_n^2$ be the normalized variance of the linear (first Hoeffding) projection of $2^m Z(X,y)$ in~\cite{JS21}. Then under $\QQ_X$:
\begin{enumerate}[leftmargin=2em, itemsep=1.5pt, topsep=2pt]
  \item $\beta_{n,y} = (1+o(1))\,m/(2n) = o(1)$, so both hypotheses of~\cite[Conj.~23]{JS21} hold simultaneously;
  \item $L_y \Rightarrow e^{G - \tau/2}$, $\log Z(X,y) - \log \mu_n \Rightarrow \mathcal{N}(-\tau/2, \tau)$, and $\EE_{\QQ_X}[L_y^2] \to e^\tau$; in particular, the correlated alternating distribution $\PP_y$ satisfies $\TV(\PP_y, \QQ_X) \to 2\Phi(\sqrt{\tau}/2) - 1$;
  \item consequently, neither $(L_y - 1)/\sqrt{\beta_{n,y}}$ nor $(\log Z(X,y) - a_n)/\sqrt{\beta_{n,y}}$ (for any deterministic sequence $a_n$) converges in distribution to $\mathcal{N}(0,1)$, and $Z(X,y)$ admits no nondegenerate affine Gaussian limit, whereas $\log Z(X,y)$ is asymptotically Gaussian at the constant scale $\sqrt{\tau}$.
\end{enumerate}
\end{theorem}

% ---------------------------------------------------------------------
\subsection{Family B: deterministic SHE patterns from Theorem~\ref{thm:limit}}\label{sec:hidden-B}

Because Theorem~\ref{thm:transfer} gives conditional convergence of $L_y$ to $\cW_{T_n}$ in mean squared $W_2$ over a uniformly random pattern $Y$, while the first projection variance $\beta_{n,Y}$ concentrates sharply around its mean $b_1$, a deterministic minimizer $y_n$ inherits both the non log normal SHE limit $\cW_{c^3}$ and nonvanishing $\beta_{n,y_n}$.

\begin{proof}[Proof of Corollary~\ref{cor:js-B}]
Fix $c > 0$, $m = (c + o(1)) n^{2/3}$, $T_n = m^3/(n(n-m))$, and $t = c^3 > 0$. Let $Y \in \{-1,1\}^m$ be an auxiliary uniformly random word independent of $X$, and define $D_n(y) = W_2(\cL_X(L_y), \cL(\cW_{T_n}))$. Let $M \in \RR^{n \times m}$ have entries $M_{i,j} = p_{i,j} = \Pr[A(j) = i]$. For any fixed $y$, the Walsh linear coefficient is $h_i(y) = \EE_X[L_y X_i] = (My)_i$, so $\beta_{n,y} = \|My\|_2^2$. Since $M$ has row sums $p = m/n$ and column sums $1$, Schur's test gives $\|M\|_\op^2 \le p$, while $\|M\|_\Frob^2 = b_1$. Expanding $\beta_{n,Y} = Y^\top (M^\top M) Y$ under i.i.d.\ fair signs $Y$ yields $\EE_Y[\beta_{n,Y}] = b_1$ and (matching~\cite[Thm.~19, (4.17), p.~20]{JS21})
\[
  \Var_Y(\beta_{n,Y}) = 4\sum_{1 \le j < k \le m} \big((M^\top M)_{jk}\big)^2 \le 2\|M^\top M\|_\Frob^2 \le 2\|M\|_\op^2 \|M\|_\Frob^2 \le 2p b_1 = o(1).
\]
For each $n$, choose a deterministic word $y_n \in \{-1,1\}^m$ minimizing $D_n(y)^2 + (\beta_{n,y} - b_1)^2$. By~\eqref{eq:W2-transfer} at moving time $T_n$, the minimum is at most
\[
  \EE_Y[D_n(Y)^2] + \Var_Y(\beta_{n,Y}) \le O(w^{-2\eta}) + 2p b_1 = o(1).
\]
Hence $D_n(y_n) \to 0$ and $\beta_{n,y_n} = b_1 + o(1) \to c_1 t^{1/2} = \frac{\sqrt{\pi}}{2} c^{3/2}$. By the locally uniform $L^2$ convergence of~\eqref{eq:W-chaos}, $\EE[(\cW_{T_n} - \cW_t)^2] \to 0$ as $T_n \to t$, so the triangle inequality for $W_2$ gives $W_2(\cL_X(L_{y_n}), \cL(\cW_t)) \to 0$. Since $\cW_t > 0$ almost surely and $\QQ_X(Z_{n,y_n} = 0) = e^{-\Omega(n)} \to 0$, the continuous mapping theorem yields
\[
  \frac{Z_{n,y_n}}{\mu_n} = L_{y_n} \Longrightarrow \cW_t,
  \qquad
  \log Z_{n,y_n} - \log \mu_n \Longrightarrow \log \cW_t.
\]

Because $\cW_t$ is strictly positive and nondegenerate, $\cW_t$ is not Gaussian. Moreover, from~\eqref{eq:airy-rep} and~\eqref{eq:Mt-formula}, for every $q > 1$,
\[
  \EE[\cW_t^q] \ge \EE\sum_i V_i^q = \Mom^{\mathrm{pt}}_t(q) = \Gamma(1+q)\, q^{-3/2}\,(2\pi t)^{(q-1)/2} \exp\!\left(\frac{t(q^3 - q)}{24}\right),
\]
so $\log \EE[\cW_t^q]$ grows at least cubically as $t q^3/24 + O_t(q\log q)$ as $q \to \infty$, contradicting quadratic log moment growth for any log normal law.

Finally, suppose $U_n \Rightarrow U$, where $U$ has a continuous strictly increasing distribution function on its support interval, true for both $U = \cW_t$ and $U = \log \cW_t$ by Theorem~\ref{thm:limit}, and $(U_n - u_n)/s_n \Rightarrow \mathcal{N}(0,1)$ with $s_n > 0$. Comparing the $1/4$, $1/2$, and $3/4$ quantiles of $U_n$ with those of $U$ forces $s_n \to s \in (0,\infty)$ and $u_n \to q_{1/2} \in \RR$, whence $(U - q_{1/2})/s \sim \mathcal{N}(0,1)$, contradicting both non Gaussianity of $\cW_t$ and non Gaussianity of $\log \cW_t$. Absorbing $\mu_n$ and $\log \mu_n$ into the affine parameters completes the proof.
\end{proof}

% ---------------------------------------------------------------------
\subsection{Family A: the exact critical law for alternating words}\label{sec:hidden-A}

For any integer $0 \le k \le n$, write $Z_k$ for the number of strictly increasing embeddings of the length $k$ alternating prefix $((-1)^r)_{r=1}^k$ in $X$ (with $Z_0 = 1$), and set
\[
  p = \frac{m}{n}, \qquad \mu_{n,k} = 2^{-k}\binom{n}{k}, \qquad L_k = \frac{Z_k}{\mu_{n,k}}, \qquad \tau = \frac{c^3}{4}.
\]
Thus $L_y = L_m$ and $\mu_n = \mu_{n,m}$. Letting $\PP_k$ be the correlated distribution that fills a uniformly random $k$ subset of $[n]$ in order with $((-1)^r)_{r=1}^k$ and fills the remaining $n-k$ coordinates with independent fair signs, we have $\mathrm{d}\PP_k/\mathrm{d}\QQ_X = L_k$.

Our proof of Theorem~\ref{thm:js-A} relies on two combinatorial moment calculations for alternating prefixes proved in Appendix~\ref{app:hidden}: the sharp vanishing linear projection variance and the exact mixed second moment across nearby prefix lengths.

\begin{lemma}[Linear variance of the alternating pattern; proved in Appendix~\ref{app:hidden}]\label{lem:alt-var}
For $m = (c + o(1)) n^{2/3}$ and the alternating pattern $y_j = (-1)^j$, $\beta_{n,y} = (1+o(1))\,m/(2n)$.
\end{lemma}

\begin{lemma}[Mixed second moment of alternating prefixes; proved in Appendix~\ref{app:hidden}]\label{lem:alt-mixed}
For any $0 \le k, \ell \le n$ with $s = k + \ell$, letting $J \sim \mathrm{Hypergeom}(n, k, \ell)$,
\begin{equation}\label{eq:alt-mixed}
  \EE_{\QQ_X}[L_k L_\ell] = \EE\big[f_{k,\ell}(J)\big],
  \qquad
  f_{k,\ell}(j) = 2^j \frac{\binom{\lfloor s/2 \rfloor}{j}}{\binom{s - j}{j}}.
\end{equation}
Consequently, for every pair of sequences $k, \ell = (c + o(1)) n^{2/3}$, $\EE_{\QQ_X}[L_k L_\ell] \to e^\tau$ where $\tau = c^3/4$, and in particular $\EE_{\QQ_X}[L_m^2] \to e^\tau$ and $\EE_{\QQ_X}[(L_k - L_m)^2] \to 0$.
\end{lemma}

From Lemmas~\ref{lem:alt-var} and~\ref{lem:alt-mixed}, the exact log normal limit and refutation of Conjecture~23 follow via an explicit two state posterior recursion and the martingale central limit theorem (see also Remark~\ref{rem:alt-quad} in Appendix~\ref{app:hidden} for an explicit degree $2$ quadratic witness explaining the surviving signal).

\begin{proof}[Proof of Theorem~\ref{thm:js-A}]
Part~1 is Lemma~\ref{lem:alt-var}. Fix $c > 0$ and $m = (c + o(1)) n^{2/3}$ with $m \le n/2$.

\emph{Independent selection mixture in $L^1(\QQ_X)$.}
Let $\PP_{\mathrm{ind}}$ select each site $i \in [n]$ independently with probability $p = m/n$, write the alternating signs $((-1)^r)_{r=1}^K$ in order on the $K \sim \mathrm{Bin}(n,p)$ selected sites, and fill the remaining sites with independent fair signs. Let $B = \mathrm{d}\PP_{\mathrm{ind}}/\mathrm{d}\QQ_X$. Conditional on $K = k$, the selected subset is uniform, so $B = \sum_{k=0}^n \Pr(K = k) L_k$. Splitting at $|k - m| \le m^{2/3}$ and using $\|L_k - L_m\|_{L^1(\QQ_X)} \le 2$ on the tail gives
\begin{equation}\label{eq:alt-B-L1}
  \|B - L_m\|_{L^1(\QQ_X)}
  \le \max_{|k - m| \le m^{2/3}} \|L_k - L_m\|_{L^2(\QQ_X)} + 2\Pr\big(|K - m| > m^{2/3}\big) = o(1),
\end{equation}
by Lemma~\ref{lem:alt-mixed} and $\Pr(|K - m| > m^{2/3}) \le m^{-1/3} = o(1)$.

\emph{Two state posterior recursion and martingale CLT.}
Let $\cF_i = \sigma(X_1,\dots,X_i)$. Under $\PP_{\mathrm{ind}}$, let $I_j \in \{0,1\}$ indicate whether site $j$ is selected, set $S_i = (-1)^{1 + \sum_{j < i} I_j} \in \{-1,1\}$ for $1 \le i \le n + 1$ (so $S_1 = -1$ and $S_i$ is the sign scheduled for the next selected site at or after position $i$), and define the $\PP_{\mathrm{ind}}$ posterior mean $z_i := \EE_{\PP_{\mathrm{ind}}}[S_i \mid \cF_{i-1}] \in [-1,1]$ with $z_1 = -1$. At site $i$ with observed sign $x \in \{-1,1\}$, the unselected branch (probability $1-p$) leaves $S_{i+1} = S_i$ with likelihood factor $1$, contributing $(1-p)z_i$; the selected branch (probability $p$) flips $S_{i+1} = -S_i$ with likelihood factor $1 + S_i x$, contributing $-p(z_i + x)$. The marginal likelihood ratio at step $i$ is therefore $1 + p x z_i \ge 1 - p > 0$, yielding the exact two state recursion
\begin{equation}\label{eq:alt-rec}
  B = \prod_{i=1}^n (1 + p X_i z_i),
  \qquad
  z_{i+1} = \frac{(1 - 2p) z_i - p X_i}{1 + p X_i z_i}.
\end{equation}

Evaluate $(z_i)$ and $B$ under $\QQ_X$, writing $\EE_{i-1}[\cdot] = \EE_{\QQ_X}[\cdot \mid \cF_{i-1}]$, $D_i = z_{i+1}^2 - z_i^2$, and $A_n = p^2 \sum_{i=1}^n z_i^2$. From~\eqref{eq:alt-rec}, $|z_{i+1} - z_i| \le 8p$ and $|D_i| \le 16p$ for $p \le 1/2$. Putting $\alpha = 1 - 2p$, expanding $(1 + p X_i z_i)^{-2} = 1 - 2p X_i z_i + O(p^2 z_i^2)$, and taking $\EE_{i-1}$ gives
\[
  \EE_{i-1}[z_{i+1}^2] = \alpha^2 z_i^2 + p^2 + 4\alpha p^2 z_i^2 + O(p^2 z_i^2),
  \qquad
  \EE_{i-1}[D_i] = -4p z_i^2 + p^2 + O(p^2 z_i^2).
\]
The martingale $\sum_{i=1}^n p(D_i - \EE_{i-1}[D_i])$ has total variance $O(n p^4) = O(n^{-1/3}) = o(1)$, while $|p\sum_{i=1}^n D_i| = p|z_{n+1}^2 - z_1^2| \le p = o(1)$. Summing $p\,\EE_{i-1}[D_i]$ gives $4 A_n + O(p A_n) = n p^3 + o_{\QQ_X}(1) = 4\tau + o_{\QQ_X}(1)$, whence $A_n \to \tau$ in $\QQ_X$ probability.

The martingale differences $\xi_{n,i} = p X_i z_i$ satisfy $|\xi_{n,i}| \le p \to 0$ deterministically and predictable quadratic variation $\sum_{i=1}^n \EE_{i-1}[\xi_{n,i}^2] = A_n \to \tau$ in probability. By Taylor's expansion $\log(1+u) = u - \frac{1}{2}u^2 + O(|u|^3)$ and the martingale central limit theorem,
\[
  \log B = \sum_{i=1}^n p X_i z_i - \tfrac{1}{2} A_n + O(p A_n) \Longrightarrow \mathcal{N}(-\tau/2, \tau),
  \qquad
  B \Longrightarrow e^{G - \tau/2}.
\]
By~\eqref{eq:alt-B-L1}, $L_m - B \to 0$ in $\QQ_X$ probability, so $L_m \Rightarrow e^{G - \tau/2}$. Because the limit is strictly positive almost surely and $\QQ_X(Z_m = 0) = e^{-\Omega(n)}$, the continuous mapping theorem gives $\log Z_m - \log \mu_n \Rightarrow \mathcal{N}(-\tau/2, \tau)$, and applying weak convergence to $x \mapsto (1 - x)_+$ yields $\TV(\PP_y, \QQ_X) = \EE_{\QQ_X}[(1 - L_m)_+] \to 2\Phi(\sqrt{\tau}/2) - 1$, proving part~2.

\emph{Refuting both normalizations in Conjecture~23.}
Since $\beta_{n,y} = (1+o(1))m/(2n) \to 0$, tightness of $(L_m - 1)/\sqrt{\beta_{n,y}}$ would force $L_m \to 1$ in probability, contradicting part~2; likewise, tightness of $(\log Z_m - a_n)/\sqrt{\beta_{n,y}}$ for any deterministic $a_n$ would force $\log Z_m - \log\mu_n$ to concentrate around a point mass along subsequences, contradicting $\mathcal{N}(-\tau/2, \tau)$. Finally, by the quartile comparison of Section~\ref{sec:hidden-B}, any nondegenerate affine limit of $L_m$ must be an affine image of the log normal law $e^{G-\tau/2}$, which is never Gaussian. This proves part~3.
\end{proof}

%% file: tab/js_compare.tex
\begin{table}[t]
\centering
\caption{Contrast between our two deterministic hidden word families at $m = (c + o(1)) n^{2/3}$ ($c > 0$, $\tau = c^3/4$, $t = c^3$).}
\label{tab:js-compare}
\vspace{4pt}
\footnotesize
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
\textbf{Property at $m = (c + o(1)) n^{2/3}$} & \textbf{Family A: Alternating (Thm.~\ref{thm:js-A})} & \textbf{Family B: SHE Pattern (Cor.~\ref{cor:js-B})} \\
\midrule
Limiting law of $L_y = Z_{n,y}/\mu_n$ & Log normal $e^{G-\tau/2}$, $G \sim \mathcal{N}(0,\tau)$ & Non log normal SHE law $\cW_t$ \\
Linear variance $\beta_{n,y} \to 0$? & Yes, $(1+o(1))\,m/(2n)$ & No, $\beta_{n,y_n} \to \frac{\sqrt{\pi}}{2} c^{3/2}$ \\
Normal prediction~\eqref{eq:js52} holds? & Applies, fails & Hypothesis $\beta_{n,y} = o(1)$ not met \\
Prescribed log normal~\eqref{eq:js53} holds? & No (variance $\tau$, not $\beta_{n,y}$) & No \\
Any affine Gaussian limit for $Z_{n,y}$? & No & No \\
Any affine Gaussian limit for $\log Z_{n,y}$? & Yes (constant scale $\sqrt{\tau}$) & No \\
\bottomrule
\end{tabular}
\end{table}

%% file: sec/8open.tex
% =====================================================================
% SECTION 8: OPEN PROBLEMS
% =====================================================================
\section{Open Problems}\label{sec:open}

Our results resolve the minimum detection error limits, $\tO(n)$ and $\tO(n + T^2)$ deterministic distinguishers, and simultaneous, one way, and worst case interactive communication complexity at criticality, together with simultaneous and one way supercritical exponents, while leaving four natural questions open:
\begin{enumerate}[leftmargin=2em, itemsep=3pt, topsep=4pt]
  \item \textbf{Interactive information complexity and expected communication length.}
  In contrast to Theorem~\ref{thm:comm}(2a), \emph{all cost likelihood rigidity fails for interactive transcripts and the output party's final view}: in a two round protocol, Bob can send all of $Y$ ($m$ bits) to Alice, who computes the exact single threshold decision $D = \1_{\{L > u\}}$ and returns that single bit to Bob. This protocol achieves zero excess error at threshold $u$, yet both the public transcript and Bob's view equal $(Y, D)$. By conditional weak convergence with second moments in Theorem~\ref{thm:limit}, whose conditional second moment $\EE_{\QQ}[L^2 \mid Y]$ is uniformly integrable,
  \[
    \EE_{\QQ}\big[\Var_{\QQ}(L \mid Y, D)\big] \longrightarrow \EE\big[\Var(\cW_t \mid \1_{\{\cW_t > u\}})\big] > 0.
  \]
  Theorem~\ref{thm:interactive} shows that interaction nevertheless cannot save worst case total communication at criticality: $\Omega(D_0)$ worst case total bits are required for any fixed distinguishing advantage, and $\omega(D_0)$ worst case total bits are required for vanishing excess error at a single fixed threshold $u > 0$. Because Step~6 of Theorem~\ref{thm:interactive}(2) in Appendix~\ref{app:comm} restricts to a potentially tiny positive probability crossing event, our proof relies on the uniform worst case depth bound $b_n \le B_0 D_0$. It remains open whether \emph{expected communication length} or \emph{external and internal information complexity} must also diverge faster than $D_0$ for single threshold vanishing excess error under arbitrary round interaction, and whether the supercritical lower bound $\Omega_\alpha(T/p)$ in Theorem~\ref{thm:comm}(3) extends to interactive protocols.

  \item \textbf{Exponent testing in $\tO(n)$ time across the full sparse regime.}
  Theorem~\ref{thm:algs}(2) attains the exact minimum detection error exponent in $\tO(n + T^2)$ bit operations, which remains $\tO(n)$ up to $m = O(n^{5/6})$. Can an $\tO(n)$ time algorithm achieve the full exponent $1/(36\sqrt{3})$ throughout all $m = o(n)$?

  \item \textbf{Diverging factor necessity for the full supercritical exponent.}
  In Theorem~\ref{thm:comm}(3), $\Theta_\alpha(T/p)$ bits per party attain any fixed fraction $\alpha \in (0,1)$ of the optimal exponent, while $\omega(T/p)$ simultaneous bits attain the full exponent. Can a fixed constant multiple of $T/p$ bits attain the full exponent $1/(36\sqrt{3})$, or does exact exponent optimality also force a diverging factor?

  \item \textbf{Cutoff free algorithms at moderate lengths and general sources.}
  Although the untruncated noiseless critical bucket count dynamic program has no minimum length startup cutoff, our analytic bound in Theorem~\ref{thm:algs}(1) and our grid constructions in Appendix~\ref{sec:alg-grid} and Section~\ref{sec:exp-path} incur large asymptotic constants. Can one design simpler, practical optimal tests for general $p$ and $T \to \infty$, and extend our sharp constants to nonbinary alphabets and non-uniform input distributions?
\end{enumerate}

\section*{AI Disclosure}
The results and proofs in this paper were developed and written with extensive assistance from GPT-6.3 Astra and Gemini Neon,
while Fable 5.2 was used to perform independent fresh context reviews and analyses of the arguments.
The authors take full responsibility for verifying the correctness of all mathematical statements, proofs, and complexity claims in this paper.

%% file: app/A_overlaps.tex
% =====================================================================
% APPENDIX A: OVERLAP RECURRENCE, TAIL BOUNDS & BROWNIAN BRIDGE KERNELS
% =====================================================================
\section{Proofs of the Overlap Recurrence, Tail Bounds, and Kernel Convergence}\label{sec:overlaps}

This appendix supplies the complete proofs of Lemma~\ref{lem:overlap}, Corollary~\ref{cor:tail}, and Lemma~\ref{lem:kernel} stated in Section~\ref{sec:transfer-curve}.

\subsection{Overlap recurrence and uniform tail bounds}\label{sec:overlap-rec}

\begin{proof}[Proof of Lemma~\ref{lem:overlap}]
To evaluate $\binom{n}{m}^2 b_r$, count triples $(A, A', J)$ where $A, A'$ are $m$-subsets of $[n]$ and $J$ is a set of $r$ marked common pairs where $A$ and $A'$ agree in both position and index. Removing these $r$ marked pairs splits the remaining coordinates into $r+1$ independent unmarked gaps. Inside each unmarked gap, $A$ and $A'$ must consume the same number $k$ of retained positions and the same number $l$ of skipped positions, whereas each marked pair consumes one retained position and zero skipped positions. Tracking skipped positions by $u$ and retained positions by $z$, the bivariate generating series of a single unmarked gap is
\[
  G(u,z) = \sum_{l,k \ge 0} \binom{l+k}{k}^2 u^l z^k = \big((1 - u - z)^2 - 4uz\big)^{-1/2}.
\]
To verify the closed form, observe that the homogeneous term of degree $d$ equals the angular average $\frac{1}{2\pi}\int_0^{2\pi} |\sqrt{u} + \sqrt{z} e^{i\theta}|^{2d}\,\mathrm{d}\theta$; summing the geometric series near $(0,0)$ and integrating over $\theta$ yields $((1-u-z)^2 - 4uz)^{-1/2}$. By the marked-gap decomposition~\cite[Lem.~4.1]{JP26}, we have $\binom{n}{m}^2 b_r = [u^{n-m} z^{m-r}]\, G(u,z)^{r+1}$.

Put $l = n - m$ and $k = m - r$, and expand $G(u,z)^{r+1} = (1-u-z)^{-(r+1)}(1 - 4uz/(1-u-z)^2)^{-(r+1)/2}$ first in powers of $4uz/(1-u-z)^2$. Using rising factorials $x^{\overline{j}} = x(x+1)\cdots(x+j-1)$ and the duplication identity $(r+2j)! = r!\, 4^j ((r+1)/2)^{\overline{j}} (1+r/2)^{\overline{j}}$, the desired coefficient equals
\[
  \frac{n!}{r!\,l!\,k!} \sum_{j=0}^{\min(l,k)} \frac{(-l)^{\overline{j}}\, (-k)^{\overline{j}}}{j!\,(1 + r/2)^{\overline{j}}}
  = \frac{n!}{r!\,l!\,k!}\,\frac{(1 + r/2 + l)^{\overline{k}}}{(1 + r/2)^{\overline{k}}},
\]
by the terminating Chu--Vandermonde identity (equivalently, extracting $[x^k]$ from $(1+x)^l (1+x)^{k+r/2}$). Dividing by $\binom{n}{m}^2$ produces~\eqref{eq:br-closed}. Finally, taking the ratio of $d_{r+2}$ to $d_r$ cancels all half-integer Gamma factors and applying the elementary bound $(2m-r)/(2n-r) \le m/n$ yields~\eqref{eq:dr-rec}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tail}]
Stirling's ratio estimate in~\eqref{eq:br-closed} gives the fixed-order asymptotics and the uniform bound $d_1 \le C\sqrt{T}$ across all $1 \le m < n$ (since $\Gamma(x+1/2)/\Gamma(x+1) \asymp x^{-1/2}$ uniformly for $x \ge 1$). Since $c_{r+2}/c_r = 1/(2(r+1))$, iterating~\eqref{eq:dr-rec} separately on even and odd indices gives $d_r \le C c_r T^{r/2}$. Expanding $e^{\sqrt{tz}}$ in power series and substituting $z = y^2$ yields~\eqref{eq:H2} by dominated convergence as $w \to \infty$ and $T \to t$, which in turn gives $\Mom_2(T) = O((1+\sqrt{T})e^{T/4})$ for $T \ge 1$ and $\Mom_2(T) - 1 = O(\sqrt{T})$ for $T \le 1$. Because the order-$r$ component has Boolean degree $2r$ in $(X,Y)$, Bonami--Beckner hypercontractivity~\cite[Ch.~9]{ODo14} yields $\|L\|_{q,\QQ}^2 \le \sum_r (q-1)^{2r} d_r \le C \Mom_2((q-1)^4 T)$ for every $q \ge 2$.

Finally, observe that $T/m = (1-p)\kappa^2$ and $T/(n-m) = \kappa^2 p$, so $T = o(\min(m, n-m))$ whenever $\kappa \to 0$. For all $r \le T$, the inequality in~\eqref{eq:dr-rec} is tight up to a uniform factor $1 + o(1)$; taking $r = 2\lfloor T/4 \rfloor$, multiplying even ratios, and applying Stirling's formula gives $\log d_r = \log(c_r T^{r/2}) + o(T) = T/4 + o(T)$.
\end{proof}

Note that the condition $w \to \infty$ in~\eqref{eq:H2} cannot be dropped: when $m = n - 1$ and $a = n^{-1/2}$, we have $T \to 1$ while $w \to 1$, the same-index overlap of two independent $(n-1)$-subsets deleting $I, J \in [n]$ equals $n - 1 - |I - J|$, and $\EE_{\QQ}[L^2] \to \int_0^1\int_0^1 e^{1-|u-v|}\,\mathrm{d}u\,\mathrm{d}v = 2 \neq \Mom_2(1)$.

\subsection{Convergence to the Brownian bridge kernel}\label{sec:kernel}

\begin{proof}[Proof of Lemma~\ref{lem:kernel}]
A uniform strictly increasing injection $A : [m] \hookrightarrow [n]$ has the same law as a sequence of $m+1$ independent positive geometric spacings of parameter $p$ conditioned to sum to $n+1$ (including the final spacing to a sentinel at $n+1$). Letting $N_j(i)$ be the probability mass of a sum of $j$ such spacings at $i$, whenever $j/m \to s > 0$ and $(pi - j)/w \to x$ we have
\begin{equation}\label{eq:geom-local}
  N_j(i) = \frac{j}{i}\Pr[\mathrm{Bin}(i,p) = j] = \delta\big(g_s(x) + o(1)\big).
\end{equation}
Indeed, $ip = (1+o(1))sm$ and $i(1-p) = (1+o(1))s(n-m)$ both diverge, $ip(1-p) = (1+o(1))s w^2$, and $j/i = (1+o(1))p$; Stirling's formula applied to the binomial mass yields a quadratic exponent with remainder $O((1+|x|)^3/\sqrt{ip(1-p)})$ for bounded standardized displacements. For almost every fixed ordered tuple in $\Omega^r$, the containing cells eventually have strictly increasing indices in both coordinates; applying~\eqref{eq:geom-local} to every gap and dividing by the sentinel probability $N_{m+1}(n+1) = (1+o(1))\delta g_1(0)$ proves pointwise convergence away from the null boundaries.

Remarkably, no delicate truncation estimate is needed near the simplex faces where two times collide, because Corollary~\ref{cor:tail} already guarantees that the exact $L^2$ norms converge:
\[
  \|g_{n,r}\|_2^2 = (m\delta)^{-r} b_r \longrightarrow c_r = \frac{\sqrt{\pi}}{2^r \Gamma((r+1)/2)} = \|\psi_r\|_2^2.
\]
Here the final equality follows from $g_s^2 = (2\sqrt{\pi s})^{-1} g_{s/2}$, spatial convolution, and the Dirichlet integral of $\prod_{\ell=1}^{r+1}(s_\ell - s_{\ell-1})^{-1/2}$. Pointwise convergence and norm convergence of the nonnegative functions $g_{n,r}^2$ imply $L^1$ convergence of squares by Scheff\'e's lemma, and hence $g_{n,r} \to \psi_r$ in $L^2(\Omega^r)$ via the elementary inequality $(u-v)^2 \le |u^2 - v^2|$ for $u, v \ge 0$.
\end{proof}

%% file: app/B_transfer.tex
% =====================================================================
% APPENDIX B: QUANTITATIVE TRANSFER TO SPACE-TIME WHITE NOISE
% =====================================================================
\section{Proof of the Quantitative Conditional Transfer Theorem}\label{sec:transfer}

This appendix verifies the chaos identification of the stochastic heat equation solution $\cW_t$ and proves Lemma~\ref{lem:mesh} and Theorem~\ref{thm:transfer} from Section~\ref{sec:transfer-curve}.

\subsection{Identifying the continuum chaos series}\label{sec:transfer-id}

On $\Omega = (0,1] \times \RR$, let $W$ denote space-time white noise, i.e., a centered Gaussian random measure with covariance $\EE[W(B)W(B')] = |B \cap B'|$. On products of boxes in strictly separated time intervals define $J_r(\1_{B_1 \times \dots \times B_r}) = \prod_{\ell=1}^r W(B_\ell)$, and extend linearly by the ordered It\^o isometry to all square-integrable functions on the ordered simplex (with no $r!$ factor, so $\EE[J_r(f)^2] = \|f\|_2^2$).

The continuum chaos series~\eqref{eq:W-chaos}, $\cW_t = 1 + \sum_{r \ge 1} t^{r/4} J_r(\psi_r)$ with $\cW_0 = 1$, converges in $L^2$ locally uniformly in $t$ by~\eqref{eq:H2}. For every $t > 0$, its law coincides with the stochastic heat equation~\eqref{eq:SHE}: iterating the mild integral (Picard) equation with white noise $\widehat{W}$ on $(0,\infty) \times \RR$,
\[
  \cZ(t,x) = g_t(x) + \int_0^t \int_\RR g_{t-s}(x-y)\,\cZ(s,y)\,\widehat{W}(\mathrm{d}s,\mathrm{d}y),
\]
dividing by $g_t(0)$ at $x = 0$, and changing variables $(s,y) \mapsto (ts, \sqrt{t}\,y)$ multiplies each intermediate transition density by $t^{-1/2}$ and each white-noise integral by $t^{3/4}$, producing $t^{r/4} J_r(\psi_r)$ (matching the continuum polymer expansion of~\cite{AKQ14cont}). We use the common-noise coupling~\eqref{eq:W-chaos} only for one-point laws at different times.

\subsection{Common space-time grid, mesh error, and conditional transfer}\label{sec:transfer-quant}

First observe the immediate risk-approximation payoff of Theorem~\ref{thm:transfer} (used in Section~\ref{sec:alg-bucket} and Theorem~\ref{thm:algs}(1)). Because $x \mapsto \min(x,u)$ is $1$-Lipschitz uniformly over all $u > 0$, both the mean absolute risk error and the excess risk of thresholding $P > u$ are bounded by $\EE_{\QQ}[|P - L|] = O(w^{-\eta})$ uniformly over all costs $u > 0$ (any wrong threshold decision incurs cost $|L - u| \le |L - P|$). For relative accuracy at unit cost, the identity $\min(L,1)\max(L,L^2) = L^2$ and Cauchy--Schwarz give
\[
  1 = (\EE_{\QQ}[L])^2 \le R_{n,m}(1)\,\EE_{\QQ}[\max(L, L^2)] \le R_{n,m}(1)(1 + \EE_{\QQ}[L^2]).
\]
By Corollary~\ref{cor:tail}, $1 + \EE_{\QQ}[L^2] \le w^{1/4000 + o(1)}$ throughout $T \le 10^{-3}\log w$, so the additive excess risk $O(w^{-1/1000})$ is strictly $o(R_{n,m}(1))$.

\noindent\textbf{A common space-time grid.}
To compare~\eqref{eq:L-chaos} and~\eqref{eq:W-chaos} quantitatively, we approximate both by a common multilinear polynomial over well-separated grid squares. Set $d = \lfloor(\log_2 w)/128\rfloor$, $\epsilon = 2^{-d}$, and $\gamma = 2^{-4d}$. Partition $(0,1] \times [-d, d]$ into squares of side $\gamma$. Call an ordered $r$-tuple of squares \emph{allowed} if their centers have all successive time gaps at least $2\epsilon$, including the gaps to times $0$ and $1$. Let $f_r$ equal the value of $\psi_r$ at the square centers on each allowed product, and zero elsewhere. Within a square $B$ having spatial interval $(x_-, x_+]$, retain those lattice cells whose time interval lies inside that of $B$ and which satisfy
\begin{equation}\label{eq:retained-cells}
  w x_- + 2 \le \lfloor pi \rfloor - j \le w x_+ - 2.
\end{equation}
Every retained cell lies wholly inside $B$, and using $\lfloor pi \rfloor$ rather than $pi$ ensures that the resulting box sums depend on $X$ solely through bucket sums (used in Section~\ref{sec:alg-bucket}). Write $f_r^n$ for the restriction of $f_r$ to products of retained cells, zero elsewhere. Since $|i/n - j/m| \le (d+1)w/m = o(\epsilon)$ (using $w^2 = m(1-p) \le m$), strict index ordering in both $i$ and $j$ is automatic on every allowed product.

\begin{lemma}[Mesh error]\label{lem:mesh}
Uniformly for $1 \le r \le d$ and all sufficiently large $w$,
\[
  \|g_{n,r} - f_r^n\|_2^2 + \|\psi_r - f_r\|_2^2 \le c_r 2^{-d/3}.
\]
\end{lemma}

\begin{proof}
Throughout, fix $1 \le r \le d$. Applying Stirling's formula to~\eqref{eq:br-closed} gives $\|g_{n,r}\|_2^2 = c_r(1 + O(d^2/w^2))$, because every Gamma ratio at $N \in \{n, m, n-m\}$ with shift $O(d)$ has logarithm equal to the shift difference times $\log N$ up to $O(d^2/N)$, and all three $N$ satisfy $N \ge w^2$.

\emph{Mass of the grid.} Under the probability density $\psi_r^2 / c_r$, the $r+1$ time gaps follow a Dirichlet law with all parameters $1/2$, and given the times, the spatial coordinates form a Brownian bridge of diffusivity $1/2$. Each time gap has marginal law $\mathrm{Beta}(1/2, r/2)$, so a union bound and Gaussian bridge tails bound the total mass where some gap is below $3\epsilon$ or some $|x_\ell| > d$ by $C r^{3/2}\sqrt{\epsilon} + C r e^{-d^2}$. Every complementary point belongs to an allowed product. On an allowed product, differentiating the heat kernels shows that the oscillation of $\log \psi_r$ is $O(d^3 \gamma/\epsilon^2)$, since every gap is at least $\epsilon$.

For each used square, there are $m\gamma + O(1)$ eligible output indices and $(w\gamma + O(1))/p$ eligible input positions per index, with no endpoint loss because $m\epsilon \gg dw$. The retained volume fraction on each allowed product is therefore $1 - O(r/(w\gamma))$, and the same relative mass loss holds up to a constant by the oscillation estimate.

\emph{Lattice estimate.} Consider a gap between successive selected cells, using $(0,0)$ and $(n+1, m+1)$ at the endpoints. Let $(i,j)$ be its index increments and $(\tau, x)$ the increments of the square centers. Then $|j/m - \tau| \le 2\gamma + 3/m$ and $|(pi - j)/w - x| \le 2\gamma + 3/w$. In particular, $ip(1-p) = w^2(i/n)$ with $i/n = \tau + O(\gamma + d/w)$, $|j - ip| = O(dw)$, and both expected counts $ip, i(1-p)$ are at least $\epsilon w^2/2$. Applying Stirling to the binomial mass gives
\[
  \log \Pr[\mathrm{Bin}(i,p) = j]
  = -\tfrac{1}{2}\log(2\pi i p(1-p)) - \frac{(j - ip)^2}{2 i p(1-p)} + O\!\left(\frac{d^3}{w\epsilon^2}\right),
\]
since for either expected count $N \in \{ip, i(1-p)\}$, the cubic remainder in the exponent is $O((dw)^3/N^2)$ and the prefactor error is $O(dw/N)$. Also $j/i = p(1 + O(d/(w\epsilon)))$. Substituting into~\eqref{eq:geom-local} and comparing against $\delta g_\tau(x)$ yields $|\log(N_j(i)/(\delta g_\tau(x)))| \le C d^3(\gamma + 1/w)/\epsilon^2$, and the same bound holds for the normalizing sentinel mass $N_{m+1}(n+1)$. Consequently, on retained products, $|\log(g_{n,r}/f_r^n)| = O(d^4(\gamma + 1/w)/\epsilon^2)$.

Substituting $\epsilon = 2^{-d}$, $\gamma = 2^{-4d}$, and $w \ge 2^{128d}$, all relative losses against $c_r$ are bounded by
\[
  C\big(d^2 2^{-256d} + d^{3/2} 2^{-d/2} + d e^{-d^2} + d 2^{-124d} + d^4(2^{-2d} + 2^{-126d})\big) = o(2^{-d/3}).
\]
Thus $\langle g_{n,r}, f_r^n \rangle$, $\|g_{n,r}\|_2^2$, and $\|f_r^n\|_2^2$ each equal $c_r(1 + o(2^{-d/3}))$, and the continuum estimates follow from mass and oscillation. Expanding the two squared differences proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
For a vector $z$ indexed by the squares of the grid, define the multilinear polynomial
\[
  \cP(z) = 1 + \sum_{r=1}^d T^{r/4} \sum_{\text{allowed } B_1,\dots,B_r} f_r(B_1,\dots,B_r)\,\gamma^r \prod_{\ell=1}^r z_{B_\ell}.
\]
Write $P_0 = \cP(Z)$ for the discrete box vector $Z_B = (\sqrt{\Delta}/\gamma)\sum_{(i,j)\text{ retained in } B} X_i Y_j$, and $P_* = \cP(N)$ for the continuum i.i.d.\ standard normal vector $N_B = W(B)/\gamma$. By the two isometries, Lemma~\ref{lem:mesh}, and Corollary~\ref{cor:tail},
\begin{equation}\label{eq:poly-approx}
  \EE_{\QQ}[(P_0 - L)^2] + \EE[(P_* - \cW_T)^2] \le C\big(2^{-d/3} \Mom_2(T) + 2^{-d}\big) = O(w^{-2\eta}),
\end{equation}
because $\Mom_2(T) \le w^{1/4000 + o(1)}$, for $r > d$ Stirling gives $c_r T^{r/2} \le C(eT/(2r))^{r/2} \le C 2^{-r}$, and the exponent saves $1/384 - 1/4000 > 2\eta$. Both $P_0$ and $P_*$ have second moment at most $w^{1/4000 + o(1)}$. We now transfer $P_0$ to $P_*$ conditionally in three steps.

\emph{Step 1: Replace only one string via Lindeberg.}
Condition on $Y$ first, and replace $X_1,\dots,X_n$ one at a time by independent standard normals. Let $u_i$ be the second moment (averaged also over $Y$) of the coefficient of $X_i$; by multilinearity and orthogonality of distinct monomials, $u_i$ is unchanged at every stage and satisfies
\[
  \sum_{i=1}^n u_i \le d\,\EE[P_0^2], \qquad \max_{1 \le i \le n} u_i \le \frac{Cd}{n\gamma}\,\EE[P_0^2].
\]
Indeed, each used square contains $(1 + O(1/(w\gamma)))\gamma^2/\Delta$ retained pairs; at most $Cw\gamma$ pairs use a fixed $i$ (and at most $Cw\gamma/p$ use a fixed $j$); and in an allowed product, choices inside distinct squares are unrestricted and each monomial uniquely identifies its entire product. For the reverse replacement (conditioning on $X$), $n$ is replaced by $m$.

Any multilinear polynomial $U$ of total degree at most $2d$ in mixed normal and fair-sign variables satisfies the fourth-moment hypercontractivity bound $\|U\|_4 \le 3^d \|U\|_2$: conditioning out one variable $x$ in $A + xB$ and using symmetry with $\EE[x^4] \le 3$ gives $\|A + xB\|_4^2 \le \|A^2 + 3B^2\|_2 \le \|A\|_4^2 + 3\|B\|_4^2$, which iterates via orthogonality. Let $\dBL$ test against functions bounded by $1$ with Lipschitz constant at most $1$. Smoothing any such test on $\RR$ by a Gaussian of standard deviation $w^{-1/10}$ introduces uniform error $O(w^{-1/10})$ and third derivative $O(w^{1/5})$; crucially, both bounds hold uniformly over all bounded $1$-Lipschitz test functions, so we may pick a test function depending measurably on the conditioned string $Y$. Taylor expansion in each replaced variable cancels the first two orders; averaging the conditional remainder over $Y$ before applying the fourth-moment inequality (using $n \ge m \ge w^2$) bounds the expected conditional $\dBL$ error by
\[
  C w^{-1/10} + C w^{1/5} 3^{3d} \sum_i u_i^{3/2} = O(w^{-1/10}).
\]

\emph{Step 2: Identify the conditional Gaussian vector.}
Write $Z_B = X^\top B' Y$ for each used square, where nonzero entries of $B'$ equal $\sqrt{\Delta}/\gamma$. The row/column counts above and Schur's test give
\[
  \|B'\|_\Frob^2 = 1 + O(1/(w\gamma)), \qquad \|B'\|_\op^2 \le C w^2 \Delta/p = C w/m \le C/w.
\]
After replacing $X$ by standard normals, the box vector $(Z_B)_B$ given $Y$ is \emph{exact} centered Gaussian with covariance $\Sigma_{BC} = Y^\top (B')^\top C' Y$. By disjoint supports of distinct squares, $\EE[\Sigma_{BC}] = 0$ for $B \neq C$, and every entry has variance at most $2\|(B')^\top C'\|_\Frob^2 = O(1/w)$. With at most $M = 2d/\gamma^2 = w^{1/16 + o(1)}$ squares, $\EE\|\Sigma - I\|_\Frob \le C(M/\sqrt{w} + \sqrt{M}/(w\gamma))$. By the Gaussian relative entropy formula and Pinsker's inequality when $\|\Sigma - I\|_\Frob < 1/2$ (and trivially otherwise), $\TV(\mathcal{N}(0,\Sigma), \mathcal{N}(0,I)) \le C\|\Sigma - I\|_\Frob$. Since total variation contracts under any measurable map (in particular $\cP$), the mean conditional $\dBL$ distance between $P_0$ and $P_*$ is $O(w^{-1/10})$. Transposing the matrices handles conditioning on $X$.

\emph{Step 3: Upgrade weak distance to $W_2$.}
Clip both variables to $[-R, R]$ with $R = w^{1/25}$. On $[-R, R]$, Lipschitz duality (subtracting the test value at $0$) gives $W_2^2 \le 2R W_1 \le 2R^2 \dBL$, and clipping does not increase $\dBL$. The mean squared cost of clipping is at most $R^{-2}\EE[U^4] \le R^{-2} 3^{4d} w^{1/2000 + o(1)} = O(w^{-1/50})$. Combining with~\eqref{eq:poly-approx} by the triangle inequality establishes~\eqref{eq:W2-transfer}. The computation and rounding of $P_0$ are proved in Appendix~\ref{sec:alg-grid}.
\end{proof}

%% file: app/C_airy.tex
% =====================================================================
% APPENDIX C: AIRY ONE-POINT MOMENTS AND ERROR PREFACTOR
% =====================================================================
\section{Proofs of the Airy Asymptotic Moments and Error Prefactor}\label{sec:airy}

This appendix derives the single-point moment formula~\eqref{eq:Mt-formula}, the fractional moment and mutual information asymptotics~\eqref{eq:At-asymp}--\eqref{eq:Ft-asymp}, and Proposition~\ref{prop:prefactor} from the Borodin--Gorin one-point identity~\eqref{eq:airy-rep}.

Recall from Section~\ref{sec:transfer-curve} that $\alpha_1 > \alpha_2 > \dots$ is the Airy$_2$ point process, $(E_i)$ are independent mean-one exponentials independent of $(\alpha_i)$, $b_t = (t/2)^{1/3}$, $d_t = \sqrt{2\pi t}\,e^{-t/24}$, $V_i = d_t e^{b_t \alpha_i} E_i$, and $\cW_t \stackrel{\text{law}}{=} \sum_i V_i$. Because the Airy points form a determinantal point process with real symmetric kernel $K(x,y) = \int_0^\infty \Ai(x+v)\Ai(y+v)\,\mathrm{d}v$, their points exhibit negative correlation (repulsion): the two-point intensity is at most the product of the one-point intensities.

\noindent\textbf{Single-point moments and fractional moments.}
For $\Re z > 0$, recall $\Mom^{\mathrm{pt}}_t(z) = \EE[\sum_i V_i^z]$ and $\Lambda(z) = (z^3 - z)/24$. For real $z > 0$, scaling time by $z^3$ and applying $\EE[\cW_{z^3 t}] = 1$ in~\eqref{eq:airy-rep} yields $\EE[\sum_i e^{z b_t \alpha_i}] = 1/d_{z^3 t}$, and hence~\eqref{eq:Mt-formula}:
\[
  \Mom^{\mathrm{pt}}_t(z) = \Gamma(1 + z)\, z^{-3/2}\, (2\pi t)^{(z-1)/2} \exp\!\big(t\Lambda(z)\big).
\]
Domination on compact sets by two real powers extends~\eqref{eq:Mt-formula} analytically to $\{\Re z > 0\}$ with the principal branch. The repulsive two-point bound and independence of $(E_i)$ yield
\begin{equation}\label{eq:two-point}
  \EE\sum_{i \neq j} (V_i V_j)^q \le \Mom^{\mathrm{pt}}_t(q)^2 \qquad (q > 0).
\end{equation}

For $0 < \theta < 1$, subadditivity gives $\Mom_\theta(t) \le \Mom^{\mathrm{pt}}_t(\theta)$. In the reverse direction, retaining the single largest summand $V_{i^*} = \max_i V_i$ gives $\sum_i V_i^\theta - (\sum_i V_i)^\theta \le \sum_{i \neq i^*} V_i^\theta \le \sum_{i \neq i^*} (V_i V_{i^*})^{\theta/2} \le \sum_{i \neq j} (V_i V_j)^{\theta/2}$. Taking expectations via~\eqref{eq:two-point} yields $0 \le \Mom^{\mathrm{pt}}_t(\theta) - \Mom_\theta(t) \le \Mom^{\mathrm{pt}}_t(\theta/2)^2$. Since $\Lambda(\theta) - 2\Lambda(\theta/2) = \theta^3/32 > 0$, the pair contribution is exponentially smaller than $\Mom^{\mathrm{pt}}_t(\theta)$, proving~\eqref{eq:At-asymp} (matching~\cite[Thm.~1.2(a)]{DT21} with an explicit error bound). For $q > 1$, superadditivity gives $\EE[\cW_t^q] \ge \EE\sum_i V_i^q = \Mom^{\mathrm{pt}}_t(q)$, whose logarithm grows cubically as $t q^3/24 + O_t(q\log q)$ for every fixed $t > 0$ (used in Section~\ref{sec:hidden-B}).

\noindent\textbf{The endpoint at one (limiting mutual information).}
Put $\Sigma_V = \sum_i V_i$. Since $\log(1+x) \le 2\sqrt{x}$ for all $x \ge 0$, comparing the entropy of the sum to the sum of single-term entropies gives
\[
  0 \le \cI(t) - (\Mom^{\mathrm{pt}}_t)'(1) = \EE\sum_i V_i \log(\Sigma_V / V_i) \le 2\,\EE\sum_{i \neq j} \sqrt{V_i V_j} \le 2\,\Mom^{\mathrm{pt}}_t(1/2)^2.
\]
Differentiating~\eqref{eq:Mt-formula} with respect to $z$ at $z = 1$ under the expectation (justified by domination using two neighboring powers) proves~\eqref{eq:Ft-asymp}.

\begin{proof}[Proof of Proposition~\ref{prop:prefactor}]
Set $G_t = \EE\sum_i \min(V_i, u)$. Subadditivity gives $R_t(u) \le G_t$. Retaining $V_{i^*} = \max_i V_i$ and applying $\min(v,u) \le u^{1-\theta_*} v^{\theta_*}$ together with $V_i^{\theta_*} \le (V_i V_{i^*})^{\theta_*/2}$ for $i \neq i^*$ yields, by~\eqref{eq:two-point},
\[
  0 \le G_t - R_t(u) \le u^{1-\theta_*} \EE\sum_{i \neq j} (V_i V_j)^{\theta_*/2} \le u^{1-\theta_*} \Mom^{\mathrm{pt}}_t(\theta_*/2)^2.
\]
For every $v > 0$, Mellin inversion on the vertical line $z = \theta_* + iy$ ($y \in \RR$) expresses the minimum function as
\[
  \min(v, u) = \frac{1}{2\pi} \int_\RR \frac{v^{\theta_*+iy} u^{1-\theta_*-iy}}{(\theta_*+iy)(1-\theta_*-iy)}\,\mathrm{d}y,
\]
as verified by closing the contour to the left ($v > u$, simple pole at $z = 0$) or right ($v < u$, simple pole at $z = 1$). Because $\EE\sum_i V_i^{\theta_*} = \Mom^{\mathrm{pt}}_t(\theta_*) < \infty$ and $|(\theta_*+iy)(1-\theta_*-iy)|^{-1}$ is integrable on $\RR$, Fubini's theorem yields
\[
  G_t = \frac{1}{2\pi}\int_\RR \frac{\Mom^{\mathrm{pt}}_t(\theta_* + iy)\, u^{1-\theta_*-iy}}{(\theta_*+iy)(1-\theta_*-iy)}\,\mathrm{d}y.
\]
From the integral representation $|\Gamma(1+\theta_*+iy)| \le \Gamma(1+\theta_*)$, $|(\theta_*+iy)^{-3/2}| \le \theta_*^{-3/2}$, $|(2\pi t)^{iy/2}| = 1$, and $\Re(\Lambda(\theta_*+iy) - \Lambda(\theta_*)) = -\theta_* y^2/8$,~\eqref{eq:Mt-formula} gives the Gaussian decay bound
\[
  \left|\frac{\Mom^{\mathrm{pt}}_t(\theta_* + iy)}{\Mom^{\mathrm{pt}}_t(\theta_*)}\right| \le e^{-\theta_* t y^2/8} \qquad (y \in \RR).
\]
Substituting $y = x/\sqrt{t}$ gives
\[
  G_t = \frac{u^{1-\theta_*} \Mom^{\mathrm{pt}}_t(\theta_*)}{2\pi\sqrt{t}} \int_\RR \frac{\Mom^{\mathrm{pt}}_t(\theta_* + ix/\sqrt{t})}{\Mom^{\mathrm{pt}}_t(\theta_*)}\, \frac{u^{-ix/\sqrt{t}}}{(\theta_* + ix/\sqrt{t})(1 - \theta_* - ix/\sqrt{t})}\,\mathrm{d}x.
\]
Because $\Lambda'(\theta_*) = 0$ and $(\log(2\pi t))/\sqrt{t} \to 0$, for every fixed $x \in \RR$ the integrand converges to $e^{-\theta_* x^2/8}/(\theta_*(1-\theta_*))$, while its modulus is dominated by $e^{-\theta_* x^2/8}/(\theta_*(1-\theta_*)) \in L^1(\RR)$. Dominated convergence evaluates the integral to $\sqrt{8\pi/\theta_*}/(\theta_*(1-\theta_*))$, yielding~\eqref{eq:Rt-prefactor} for $G_t$. Since $\Lambda(\theta_*) - 2\Lambda(\theta_*/2) = \theta_*^3/32 > 0$, the cross-term bound $u^{1-\theta_*} \Mom^{\mathrm{pt}}_t(\theta_*/2)^2$ is $o(t^{-1/2} \Mom^{\mathrm{pt}}_t(\theta_*)) = o(G_t)$, proving~\eqref{eq:Rt-prefactor}. Finally, for $1 \ll T \le 10^{-3}\log w$, we have $R_T(u) = \exp(-T/(36\sqrt{3}) - o(T)) \ge w^{-1/(36000\sqrt{3}) - o(1)} \gg w^{-10^{-3}}$, so the additive $O(w^{-10^{-3}})$ transfer error in Theorem~\ref{thm:transfer} is $o(R_T(u))$.
\end{proof}

%% file: app/D_super.tex
% =====================================================================
% APPENDIX D: SUPERCRITICAL FRACTIONAL MOMENTS & MARGIN RESTORATION
% =====================================================================
\section{Proof of the Supercritical Fractional Moment Limit}\label{app:super}

This appendix proves Lemma~\ref{lem:rand-counts} and Theorem~\ref{thm:frac} from Section~\ref{sec:super}, developing the rounded block cut decomposition and typical margin restoration technique.

\begin{proof}[Proof of Lemma~\ref{lem:rand-counts}]
Both $bp$ and $b(1-p)$ are at least $bv = (1+o(1))B/\kappa^2$. Binomial and hypergeometric Chernoff bounds show that both $J$ and $b-J$ stay within a relative $\kappa^{1/4}$ of their means except with probability $\exp(-\Omega_B(\kappa^{-3/2}))$. Throughout this concentration range, $a^4 J^3/(b(b-J)) \to B$ uniformly, and Theorem~\ref{thm:limit} applies along every sequence of counts. On the complement, $\EE[(a^2 J)^2] \le (a^2 bp)^2 + a^4 bv = O_B(\kappa^{-4})$ since $a^2 bp = bv(a^2 + \kappa)$ and $bv = (1+o(1))B/\kappa^2$. Applying~\eqref{eq:jensen-basic} and Cauchy--Schwarz shows the tail contribution vanishes, completing the proof.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:frac}]
Fix $B > 4$ and partition $[n]$ into $k = \lfloor T/B \rfloor$ balanced blocks of lengths $b_i \in \{\lfloor n/k \rfloor, \lceil n/k \rceil\}$ with true survivor counts $C_i$. Conditional on $C = (C_1,\dots,C_k)$, alignments in different blocks are independent, so $L$ is the average over $C$ of $\prod_{i=1}^k L^{(i)}_{b_i, C_i, a}$. By concavity of $x \mapsto x^\theta$, $\EE_{\QQ}[L^\theta] \ge \EE_C[\prod_{i=1}^k \Mom_{b_i, C_i}^a(\theta)]$. Taking logarithms and applying Jensen's inequality yields
\[
  \log \EE_{\QQ}[L^\theta] \ge \sum_{i=1}^k \EE_{C_i}\!\big[\log \Mom_{b_i, C_i}^a(\theta)\big] = k\big(\log \Mom_\theta(B) + o(1)\big)
\]
by Lemma~\ref{lem:rand-counts}, even though the counts $C_i$ are dependent across blocks. Dividing by $T$ and sending $B \to \infty$ via~\eqref{eq:At-asymp} gives the matching lower bound $\Lambda(\theta)$.
\end{proof}

\subsection{Grouping the possible cuts}\label{sec:cuts}

Proving the matching \emph{upper} bound in Theorem~\ref{thm:frac} is subtler: simply expanding $L$ over all exact cut vectors and using subadditivity loses $\Theta(\log H)$ nats per block, drowning out the constant exponent $B\Lambda(\theta)$. Instead, we round each block cut to a multiple of the natural fluctuation scale $h = (1+o(1))H$, discard two unit-time input margins of length $g = \lfloor 1/s \rfloor$ to decouple adjacent blocks, and bound the resulting offset-free block envelope.

Write $\pi_b(r) = \Pr[\mathrm{Bin}(b,p) = r]$ (extended by zero off $\{0,\dots,b\}$). Uniformly for $bv \ge 2$,
\begin{equation}\label{eq:binom-tail}
  \pi_b(r) \le \frac{C}{\sqrt{bv}} \exp\!\left(-c\frac{|r - bp|}{\sqrt{bv}}\right).
\end{equation}
Indeed, splitting $\mathrm{Bin}(b,p)$ into two nearly equal binomials, at least one deviates by half the distance; Bernstein's inequality on that half and the maximal atom bound on the other give~\eqref{eq:binom-tail}. Within two standard deviations of $bp$, local Stirling also yields the central lower bound $\pi_b(r) \ge c/\sqrt{bv}$ as $bv \to \infty$.

Put $g = \lfloor 1/s \rfloor$ and $h = \lceil \sqrt{gv} \rceil$, so $h = (1+o(1))/\kappa = (1+o(1))H$ and $gp/h, g(1-p)/h \ge c H \to \infty$. At each block boundary, round the cumulative output count down to a multiple of $h$. For a block of length $b$, take the left rounded cut as origin and let $l \in h\ZZ_{\ge 0}$ be the increment to the right rounded cut; the true local output interval is $(r, l + r']$ with integers $0 \le r, r' < h$. For a fixed vector $\mathbf{q}$ of cumulative rounded cuts, retain only the observations $\cF_{\mathbf{q}}$ consisting of:
\begin{itemize}[leftmargin=1.4em, itemsep=1.5pt, topsep=2pt]
  \item the middle $b - 2g$ input signs of each block (discarding $g$ signs on either side), and
  \item the output signs in $(h, l]$ for that block (empty if $l \le h$).
\end{itemize}
For any fixed $\mathbf{q}$, these retained coordinates are pairwise disjoint across blocks and therefore mutually independent under $\QQ$. Let $\widetilde{L}_{u,z}$ be the conditional likelihood of the middle input $U$ for output interval $(u, l-z]$ with missing output signs outside $(h,l]$ averaged independently and uniformly (having conditional mean $1$ given the entire output $Y$, defined for arbitrary integers by extending the output under $\QQ$ with independent signs). Averaging over the two discarded input margins removes their likelihoods (since each margin has uniform output given its length), yielding the exact marginalized block likelihood times $\pi_b(l + r' - r)$ as
\begin{equation}\label{eq:block-marg}
  \sum_{u,z} \pi_g(u - r)\,\pi_{b-2g}(l - u - z)\,\pi_g(z + r')\,\widetilde{L}_{u,z}.
\end{equation}
Define the offset-free upper envelope $D_l$ by replacing the two margin masses in~\eqref{eq:block-marg} with their maxima over all $h$ offsets:
\[
  q_+(u) = \max_{0 \le r < h} \pi_g(u - r), \qquad q_-(z) = \max_{0 \le r' < h} \pi_g(z + r').
\]

\begin{lemma}[Cost of one rounded block]\label{lem:rounded-block}
Suppose $bs \to B > 4$ and $\kappa \to 0$. For every fixed $0 < \theta < 1$,
\[
  \limsup \sum_{l \in h\ZZ_{\ge 0}} \EE_{\QQ}\big[(h D_l)^\theta\big] \le C_\theta (1 + B)^2 \Mom_\theta(B) + C_\theta (1 + B) e^{-c_\theta B^{3/2}},
\]
where the constants $C_\theta, c_\theta > 0$ are independent of $B$.
\end{lemma}

\begin{proof}[Completing the upper bound of Theorem~\ref{thm:frac} from Lemma~\ref{lem:rounded-block}]
Write $\pi_n(m) L = \sum_{\mathbf{q}} S_{\mathbf{q}}$, where $S_{\mathbf{q}}$ sums the weighted block-likelihood products $\prod_i \pi_{b_i}(c_i) L^{(i)}$ over all exact cut vectors compatible with the rounded cut vector $\mathbf{q}$. Since both endpoint offsets are fixed ($0$ and $m \bmod h$), at most $h^{k-1}$ exact cut vectors are compatible with $\mathbf{q}$. Conditional Jensen and~\eqref{eq:block-marg} give $\EE[S_{\mathbf{q}}^\theta] \le \EE[(\EE[S_{\mathbf{q}} \mid \cF_{\mathbf{q}}])^\theta]$ and $\EE[S_{\mathbf{q}} \mid \cF_{\mathbf{q}}] \le h^{k-1}\prod_{i=1}^k D_{l_i}^{(i)}$. Applying subadditivity across $\mathbf{q}$, independence of retained observations across blocks for each fixed $\mathbf{q}$, and extending each increment sum to $h\ZZ_{\ge 0}$ independently gives
\begin{equation}\label{eq:L-theta-ub}
  \EE_{\QQ}[L^\theta] \le \big(h\pi_n(m)\big)^{-\theta} \prod_{i=1}^k \left(\sum_{l \in h\ZZ_{\ge 0}} \EE_{\QQ}\big[(h D_l^{(i)})^\theta\big]\right).
\end{equation}
Crucially, $h^{k-1}$ stays \emph{inside} the $\theta$-th power, leaving only the single global factor $(h\pi_n(m))^{-\theta} = O_\theta(T^{\theta/2})$ once one factor of $h$ is absorbed into each of the $k$ blocks. Applying Lemma~\ref{lem:rounded-block}, taking logarithms, dividing by $T$, and letting $B \to \infty$ completes the proof of Theorem~\ref{thm:frac}.
\end{proof}

\subsection{Uniform margin estimate and proof of Lemma~\ref{lem:rounded-block}}\label{sec:margin-proof}

\begin{lemma}[Uniform margin estimate]\label{lem:margin-unif}
For $g = \lfloor 1/s \rfloor$ and fixed $C > 0$, let $j$ range over $|j - gp| \le Ch$. For either conditioning string $Z$, set $M_j(Z) = \EE[L_{g,j,a}^\theta \mid Z]$ under $\QQ$. For every fixed $0 < \theta < 1$,
\begin{equation}\label{eq:margin-bad}
  \sup_{|j - gp| \le Ch} \Pr\big\{M_j(Z) < \Mom_\theta(1)/2\big\} = O_{C,\theta}(H^{-2\eta}), \qquad \eta = 10^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Every admissible sequence of $j$ has critical time $t_j = 1 + o(1)$ and transverse width $w_j = (1+o(1))H$. Coupling $L_{g,j,a}$ conditionally to $\cW_{t_j}$ shows $|M_j(Z) - \Mom_\theta(t_j)| \le W_2(\cL_{\QQ}(L_{g,j,a}\mid Z), \cL(\cW_{t_j}))^\theta$, while $\Mom_\theta(t_j) \to \Mom_\theta(1) > 0$ uniformly by continuity. Thus for large $H$, the event $M_j(Z) < \Mom_\theta(1)/2$ forces the conditional $W_2^2$ distance to exceed a fixed positive constant; applying Markov's inequality to Theorem~\ref{thm:transfer} gives~\eqref{eq:margin-bad}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rounded-block}]
We split the sum over $l$ and $(u,z)$ into tail bins and central bins, and handle central bins by restoring two independent unit-time margins.

\emph{Tails.} Partition $\ZZ$ into width-$h$ bins $\cJ_j = \lfloor gp \rfloor + jh + \{0,\dots,h-1\}$ ($j \in \ZZ$) and let $D_l^{j,j'}$ be the part of $D_l$ with $u \in \cJ_j$, $z \in \cJ_{j'}$. By~\eqref{eq:binom-tail}, $q_\pm \le (C/h)e^{-c|j|}$ on $\cJ_j$, and $(b-2g)v = (1+o(1))(B-2)h^2$. Summing at most $h^2$ pairs and using $\EE[\widetilde{L}_{u,z}] = 1$ gives
\begin{equation}\label{eq:bin-tail}
  \EE\big[h D_l^{j,j'}\big] \le C B^{-1/2} \exp\!\left[-c\left(|j| + |j'| + \frac{|l - bp|}{h\sqrt{B}}\right)\right],
\end{equation}
using $|l - bp| \le |l - u - z - (b-2g)p| + (|j|+|j'|+4)h$ and decreasing $c$ once. By Jensen and subadditivity, summing all far increments $|l - bp| > B^2 h$ contributes at most $C_\theta(1+B)e^{-c_\theta B^{3/2}}$.

\emph{Comparison at fixed bin indices.} Fix $j, j' \in \ZZ$ and consider any sequence with $|l - bp| \le B^2 h$ at fixed $B$. Eventually $u \ge h$ and $z \ge 0$ throughout $\cJ_j \times \cJ_{j'}$, so every middle interval $(u, l-z]$ lies inside the retained output $(h,l]$ and $\widetilde{L}_{u,z} = L_{u,z}^{\mathrm{mid}}$ is an ordinary middle likelihood. Extend the output with independent fair signs on either side, and consider an ordinary comparison block of $b$ inputs with output $(jh, l-j'h]$ of length $l' = l - (j+j')h$ (Figure~\ref{fig:cuts}(a)), whose critical time tends to $B$. Put
\[
  w_{u,z} = h\,\pi_g(u - jh)\,\pi_{b-2g}(l - u - z)\,\pi_g(z - j'h).
\]
Because $u - jh$ and $z - j'h$ stay within $h$ of $gp$, the central lower bound gives $\pi_g(u-jh), \pi_g(z-j'h) \ge c/h$, whence
\begin{equation}\label{eq:Djj-bound}
  h D_l^{j,j'} \le C e^{-c(|j|+|j'|)} \sum_{u,z} w_{u,z} L_{u,z}^{\mathrm{mid}},
\end{equation}
where $\sum_{u,z} w_{u,z} \le h\pi_b(l') \le C$. Restricting the exact three-part cut expansion of the comparison block's full likelihood $L'$ to $(u,z) \in \cJ_j \times \cJ_{j'}$ gives
\[
  h\pi_b(l') L' \ge \sum_{u,z} w_{u,z} L_{u,z}^{\mathrm{mid}}\, L^- L^+,
\]
where $L^-, L^+$ are the likelihoods of the left and right $g$-bit input margins on outputs $(jh, u]$ and $(l-z, l-j'h]$.

\emph{Restoring two margins on typical outputs.} Call a pair $(u,z)$ \emph{good} if $\EE_{X^\pm}[(L^\pm)^\theta \mid Y^\pm] \ge \Mom_\theta(1)/2$ for both margins. Each margin has count $u - jh$ or $z - j'h$ within $h$ of $gp$, so by Lemma~\ref{lem:margin-unif} (with $C = 1$) the probability of a bad pair is $O_\theta(H^{-2\eta})$ uniformly. Conditional on the entire output $Y$, each $L_{u,z}^{\mathrm{mid}}$ has mean $1$ over its independent middle input, so the weighted bad-pair sum satisfies $\EE[\sum_{\mathrm{bad}} w_{u,z} L_{u,z}^{\mathrm{mid}}] \le \sup_{u,z}\Pr((u,z)\text{ bad})\sum_{u,z} w_{u,z} = O_\theta(H^{-2\eta})$, whose $\theta$-th moment is $O_\theta(H^{-2\eta\theta}) = o(1)$ by Jensen.

Let $\Gamma_{\mathrm{good}} = \sum_{\mathrm{good}} w_{u,z} L_{u,z}^{\mathrm{mid}}$. Fixing the entire output and middle input, if $\Gamma_{\mathrm{good}} > 0$ we apply concavity of $x^\theta$ with the random probability weights $w_{u,z} L_{u,z}^{\mathrm{mid}} / \Gamma_{\mathrm{good}}$ on good pairs and average over the two independent margin inputs $X^-, X^+$:
\[
  \EE_{X^-, X^+}\big[(h\pi_b(l') L')^\theta\big] \ge \Gamma_{\mathrm{good}}^\theta\,(\Mom_\theta(1)/2)^2.
\]
The inequality holds trivially for $\Gamma_{\mathrm{good}} = 0$ as well, and crucially requires no independence between distinct decompositions $(u,z)$. Taking full expectations, using $h\pi_b(l') \le C$, and invoking Theorem~\ref{thm:limit} for $L'$ proves
\[
  \limsup \EE\big[(h D_l^{j,j'})^\theta\big] \le C_\theta e^{-c_\theta(|j|+|j'|)} \Mom_\theta(B)
\]
along any sequence of central $l$'s. For fixed $B$,~\eqref{eq:bin-tail} and Jensen provide the $\kappa$-independent summable dominating bound $\sup_{|l-bp|\le B^2 h}\EE[(h D_l^{j,j'})^\theta] \le C_\theta B^{-\theta/2} e^{-c\theta(|j|+|j'|)}$ over $(j,j') \in \ZZ^2$. Applying Reverse Fatou's lemma to the sum over $(j,j') \in \ZZ^2$ and summing over the at most $2B^2 + 2$ central values of $l$ (together with the tail $|l-bp| > B^2 h$) proves Lemma~\ref{lem:rounded-block}.
\end{proof}

%% file: app/E_comm.tex
% =====================================================================
% APPENDIX E: DEFERRED PROOFS FOR COMMUNICATION & INTERACTION
% =====================================================================
\section{Deferred Proofs for Communication Complexity and Interaction}\label{app:comm}

This appendix contains the full proofs of Lemma~\ref{lem:kernel-rec} (the Kernel Recovery Lemma), Lemma~\ref{lem:int-corr} (the interactive bilinear correlation inequality), and the six-step proof of Theorem~\ref{thm:interactive}(2) from Section~\ref{sec:comm}.

\subsection{Proof of the Kernel Recovery Lemma}\label{app:kernel-rec}

\begin{proof}[Proof of Lemma~\ref{lem:kernel-rec}]
Fix a constrained sender $Z$, let $Z'$ be the other string, and write $I_{n,u} = \1_{\{L > u\}}$. All expectations and norms below are under $\QQ$. We proceed in three steps: (1) project onto functions linear in $Z'$ to recover one explicit kernel $f$; (2) show via Malliavin integration by parts and the Airy representation that $\hat{f}(s,\xi) \neq 0$ almost everywhere; and (3) use receiver-side shifts and time weights to span all of $L^2(\Omega)$.

\emph{Step 1: From vanishing excess risk to the first-chaos kernel $f$.}
If a decision rule $\phi_n$ based on $\cT$ achieves vanishing excess risk at $u$, then $\EE[|L-u|\1_{\{\phi_n \neq I_{n,u}\}}] = o(1)$; excluding a small interval about $u$ and using that $\cW_t$ is atomless yields $\EE[(\phi_n - I_{n,u})^2] = o(1)$. Because in SMP the referee can simulate $M_{Z'}$ from $(\Rpub, Z')$ using fresh private coins independent of $(Z, Z', \cM_Z)$, and in one-way $\cT = (\cM_Z, Z')$ directly, in both models
\[
  \big\|I_{n,u} - \EE[I_{n,u} \mid \cM_Z, Z']\big\|_2 \le \|I_{n,u} - \phi_n\|_2 = o(1).
\]
Set $V = \cW_t$ and $I_u = \1_{\{V > u\}}$, and define $f \in L^2(\Omega)$ as the first-chaos projection of $I_u$, characterized by $\langle f, h \rangle = \EE[I_u W(h)]$ for $h \in L^2(\Omega)$. We first prove~\eqref{eq:all-kernel} for $g = f$:
\begin{equation}\label{eq:Mnf-recover}
  \EE\|M_n(f)(Z - \widehat{Z})\|_2^2 = o(1).
\end{equation}
Indeed, approximate $I_u$ in $L^2$ to accuracy $\epsilon$ by a finite polynomial $Q$ in separated-box Wiener integrals (so its linear kernel approximates $f$ to $\epsilon$). For any fixed linear combination of discrete box sums $Y^\top B X$, Schur's test yields $\|B\|_\op^2 = O(\Delta w^2/p) = O(w/m) = o(1)$ while $\|B\|_\Frob^2$ converges to the squared step-function norm. Expanding over $X$ gives $\Var(\|BX\|_2^2) \le 2\|B\|_\op^2\|B\|_\Frob^2 \to 0$ and $\EE[\sum_j (BX)_j^4] \le 3\|B\|_\op^2\|B\|_\Frob^2 \to 0$, proving joint Gaussian convergence of all box sums (including extra boxes approximating $L$ and $V$ in $L^2$) by conditional Lindeberg and Cram\'er--Wold. Let $Q_n$ be the discrete polynomial corresponding to $Q$. Because $Q_n \Rightarrow Q$ jointly with $L \Rightarrow V$, $\EE[Q_n^2] \to \EE[Q^2]$ by isometry, and $V$ has no atom at $u$, the sequence $(Q_n - I_{n,u})^2 \le 2Q_n^2 + 2$ is uniformly integrable by Vitali's theorem, whence $\|Q_n - I_{n,u}\|_2 \to \|Q - I_u\|_2 \le \epsilon$.

Projecting onto functions linear in $Z'$ (with arbitrary coefficients depending on $Z$ and protocol randomness) kills all terms of order $\ge 2$ in $Q_n$ (separated boxes use disjoint receiver indices for large $n$) and leaves a linear term within $\epsilon + o(1)$ of $(Z')^\top M_n(f) Z$ in $L^2$. The projections of $I_{n,u}$ and $\EE[I_{n,u} \mid \cM_Z, Z']$ have coefficient vectors $c_n(Z) = \EE_{\QQ}[I_{n,u} Z' \mid Z]$ and $\EE_{\QQ}[c_n(Z) \mid \cM_Z]$, respectively, by independence under $\QQ$. Because orthogonal projection contracts $L^2$, $M_n(f) Z$ can be estimated from $\cM_Z$ with RMSE at most $2\epsilon + o(1)$; sending $\epsilon \downarrow 0$ proves~\eqref{eq:Mnf-recover}.

\emph{Step 2: Almost no spatial frequency of $f$ is lost.}
We prove that the spatial Fourier transform $\hat{f}(s,\xi)$ is nonzero for almost every $(s,\xi) \in (0,1)\times\RR$ by establishing that for a.e.\ $s$, $f(s,\cdot)$ has a Gaussian $L^1$ tail (making $\xi \mapsto \hat{f}(s,\xi)$ entire) and a strictly positive integral (making $\hat{f}(s,0) > 0$).

For any smooth bounded $\phi$ with bounded derivative, Gaussian (Malliavin) integration by parts~\cite[Ch.~1]{Nua06} yields $\EE[\phi(V) W(h)] = \EE[\phi'(V)\,\partial_h V]$, where $\partial_h$ contracts one space-time coordinate of~\eqref{eq:W-chaos} against $h$, summed over all $r$ insertion positions in $J_r(\psi_r)$. By Cauchy--Schwarz and isometry, the order-$r$ derivative has $L^2$ norm at most $r\|h\|_2 t^{r/4}\|\psi_r\|_2$, which is summable by Lemma~\ref{lem:kernel}, passing ordinary integration by parts on finite polynomials to $V$. Two structural consequences of $\psi_r$ follow:
\begin{enumerate}[leftmargin=2em, itemsep=1.5pt, topsep=2pt]
  \item \emph{Gaussian spatial tail:} if $h$ is supported on $|x| > R$, then under the normalized squared kernel $\psi_r^2/c_r$, spatial coordinates form a Brownian bridge of diffusivity $1/2$ uniformly in the times, so $\|\partial_h V\|_2 \le C_t e^{-cR^2}\|h\|_2$.
  \item \emph{Semigroup collapse:} for $h_R(s,x) = b(s)\1_{\{|x|\le R\}}$ with bounded measurable $b$, integrating out one spatial variable of $\psi_r$ gives $\psi_{r-1}$ by the heat semigroup, while the $r$ insertion intervals partition $(0,1)$. Dominated by $\|b\|_\infty \psi_{r-1}$ ($\psi_0 = 1$), this yields $\partial_{h_R} V \to t^{1/4}(\int_0^1 b(s)\,\mathrm{d}s)\,V$ in $L^2$ as $R \to \infty$.
\end{enumerate}

To transfer these identities to the indicator $I_u$, we use the Airy representation $V = \sum_i c_i E_i$ ($c_i = d_t e^{b_t \alpha_i}$) from~\eqref{eq:airy-rep} to obtain $\Pr(|V - u| \le \tau) = O_{t,u}(\tau^{1/3})$ and a strictly positive density lower bound near $u$. Indeed, if $c_1 \ge \tau^{2/3}$, the density of $c_1 E_1$ gives probability at most $2\tau/c_1 \le 2\tau^{1/3}$; if $c_1 < \tau^{2/3}$, then for $\tau < u/2$ the event $|V-u| \le \tau$ forces $\sum_i c_i E_i \1_{\{c_i < \tau^{2/3}\}} \ge u/2$, whose mean is at most $\tau^{1/3}\EE[\sum_i c_i^{1/2}] < \infty$ by~\eqref{eq:Mt-formula}. For the density lower bound, by Section~\ref{sec:transfer-curve} the tail $\sum_{i \ge 2} c_i E_i$ falls below $u/2$ with positive probability on a positive-probability event where $c_1$ stays inside a compact subinterval of $(0,\infty)$; convolving with $c_1 E_1$ yields a strictly positive density near $u$.

Let $\phi_\tau$ rise smoothly from $0$ to $1$ on $[u, u+\tau]$ with $\|\phi_\tau'\|_\infty \le C/\tau$, and let $f_\tau$ be the first chaos kernel of $\phi_\tau(V)$. Projection contracts $L^2$, giving $\|f_\tau - f\|_2 \le \|\phi_\tau(V) - I_u\|_2 = O_{t,u}(\tau^{1/6})$. On $|x| > R$, $\|f_\tau \1_{\{|x|>R\}}\|_2 \le C_t \tau^{-1} e^{-cR^2}$. For $\tau < e^{-cR^2/2}$, comparing against $\tau_0 = e^{-cR^2/2}$ via the triangle inequality gives uniform Gaussian $L^2$ tails for both $f_\tau$ and $f$. Summing over unit strips gives $f_\tau \to f$ in $L^1(\Omega)$ and $\int_\Omega e^{c' x^2}|f| < \infty$ for some $c' > 0$. Testing against $h_R$ and sending $R \to \infty$ gives $\int_\RR f_\tau(s,x)\,\mathrm{d}x = t^{1/4}\EE[V\phi_\tau'(V)]$ for a.e.\ $s$, bounded strictly away from $0$ uniformly in small $\tau$ by the density lower bound. Letting $\tau \downarrow 0$ in $L^1(\mathrm{d}s)$ shows $\int_\RR f(s,x)\,\mathrm{d}x > 0$ for a.e.\ $s$. At every such $s$, $\xi \mapsto \hat{f}(s,\xi)$ is entire and nonzero at $\xi = 0$, hence nonzero for a.e.\ $\xi$.

\emph{Step 3: Left-invariance and Wiener--Tauberian density.}
Let $\cV = \{g \in L^2(\Omega) : \EE\|M_n(g)(Z - \widehat{Z})\|_2^2 = o(1)\}$. Given $\Rpub$, the residual covariance of $Z - \widehat{Z}$ is $I - \EE[\widehat{Z}\widehat{Z}^\top \mid \Rpub] \preceq I$, so $\EE\|M_n(g)(Z - \widehat{Z})\|_2^2 \le \|M_n(g)\|_\Frob^2 \le \|g\|_2^2$ uniformly in $n$; hence $\cV$ is a closed linear subspace of $L^2(\Omega)$. Multiplying rows of $M_n(g)$ by a bounded continuous function of $j/m$ (receiver $Y$) or $i/n$ (receiver $X$), or shifting rows by the nearest integer to $\sigma w$ or $\sigma w/p$ (zero-padded), applies a bounded left operator on the receiver space and produces the matrix of the time-weighted or spatially shifted kernel up to $o(1)$ in Frobenius norm (verified first on $C_c((0,1)\times\RR)$ via $i/n - j/m = O(w/m) = o(1)$, then by density). Thus $\cV$ is invariant under continuous time multipliers and spatial translations.

If $v \perp \cV$, testing against continuous time multipliers shows that for a.e.\ $s$, $v(s,\cdot)$ is orthogonal to every rational, and by $L^2$ continuity every real, spatial translate of $f(s,\cdot)$. The spatial correlation's Fourier transform $\hat{v}(s,\xi)\overline{\hat{f}(s,\xi)} \in L^1(\mathrm{d}\xi)$ therefore vanishes a.e.; since $\hat{f}(s,\xi) \neq 0$ a.e., $v = 0$. Hence $\cV = L^2(\Omega)$, proving~\eqref{eq:all-kernel} for every fixed $g \in L^2(\Omega)$.
\end{proof}

\subsection{Proof of the interactive bilinear correlation inequality}\label{app:int-corr}

\begin{proof}[Proof of Lemma~\ref{lem:int-corr}]
Suppose $M \neq 0$ and put $N = M / \|M\|_\op$, so $\|N\|_\op = 1$ and $I - N N^\top \succeq 0$. Give the parties i.i.d.\ standard Gaussian pairs $(U_i, V_i)_{i=1}^{d_1}$ of correlation $\rho \in (-1/2, 1/2)$ and apply the local maps $G_X = U$ and $G_Y = N V + (I - N N^\top)^{1/2} Z$, where $Z \sim \mathcal{N}(0, I_{d_2})$ is fresh independent Gaussian randomness held by Bob. Under this joint law $\mathsf{P}_\rho$, $(G_X, G_Y)$ is centered Gaussian with unit-identity marginal covariances and cross-covariance $\EE_\rho[G_Y G_X^\top] = \rho N$ (with independence at $\rho = 0$).

Condition on the protocol's public and private coins together with $Z$, and append the decision bit $F$ to the transcript. Because the speaking schedule is determined by the transcript, inserting deterministic empty messages yields a strictly alternating deterministic interactive protocol on $(U, V)$ whose transcript takes at most $2^{b+1}$ values (hence has entropy at most $b + 1$ bits at every $\rho$). By~\cite[Cor.~1, (72)]{HLPS19} at reference correlation zero and data processing, the conditional KL divergence between the laws of $F$ under $\mathsf{P}_\rho$ and $\mathsf{P}_0$ is at most $(b+1)\rho^2\ln 2$ nats. Applying Pinsker's inequality conditionally and then averaging over $(Z, \text{coins})$ yields
\[
  \big|\EE_\rho[F] - \EE_0[F]\big| \le |\rho|\sqrt{(b+1)\tfrac{\ln 2}{2}}.
\]
At fixed dimension, differentiating the Gaussian joint density $p_\rho(g_1, g_2)$ with respect to $\rho$ at $\rho = 0$ gives score $\partial_\rho \log p_\rho(g_1, g_2)|_{\rho=0} = g_2^\top N g_1$, with $|\partial_\rho p_\rho(g_1, g_2)|$ dominated locally on $|\rho| \le 1/4$ by a quadratic polynomial times an integrable Gaussian envelope. Differentiating under the integral sign yields $|\EE_0[F G_Y^\top N G_X]| \le \sqrt{(b+1)\ln 2 / 2} \le 2\sqrt{b+1}$. For fair sign vectors, run the sign protocol on $(\sgn G_X, \sgn G_Y)$; conditioning on $(\sgn G_X, \sgn G_Y)$ at $\rho = 0$ multiplies the score by $(\EE|(G_X)_1|)^2 = 2/\pi$, yielding $|\EE_0[F Y^\top N X]| \le \frac{\pi}{2}\sqrt{(b+1)\ln 2 / 2} \le 2\sqrt{b+1}$.
\end{proof}

\subsection{Six-step proof of Theorem~\ref{thm:interactive}(2)}\label{app:int-step}

\begin{proof}[Proof of Theorem~\ref{thm:interactive}(2)]
Suppose for contradiction that along a subsequence, $b_n \le B_0 D_0$ for a fixed constant $B_0 > 0$ while the excess risk $\EE_{\QQ}[|L_n - u|\1_{\{F_n \neq \1_{\{L_n > u\}}\}}]$ tends to $0$ at a fixed cost $u > 0$. Since $L_n \Rightarrow V = \cW_t$ under $\QQ$ and $V$ has no atom at $u$ (Theorem~\ref{thm:limit}), this forces $\Pr_{\QQ}[F_n \neq \1_{\{L_n > u\}}] \to 0$. Retain this subsequence throughout, and proceed in six steps (summarized in Figure~\ref{fig:interactive}).

\emph{Step 1: A pathwise gradient at the decision boundary.}
Fix $c_0 = 1/4$ and define the weighted Hilbert space $\cH_* = \{g \in \cH : e^{c_0 x^2} g \in \cH\}$ with $\|g\|_{\cH_*} = \|e^{c_0 x^2} g\|_\cH$. Let $\nabla$ be the Gaussian (Malliavin) gradient~\cite[Ch.~1]{Nua06}. Expanding $V = 1 + \sum_{r \ge 1} t^{r/4} J_r(\psi_r) = 1 + \sum_{r \ge 1} t^{r/4} I_r(\tilde{\psi}_r)$ (where $\tilde{\psi}_r$ is the symmetrization of $\psi_r$, with $r!\|\tilde{\psi}_r\|_2^2 = \|\psi_r\|_2^2 = c_r$), differentiating in $k \in \{1,2\}$ slots multiplies the squared norm by the falling factorial $r^{\underline{k}} = r(r-1)\cdots(r-k+1)$. Under the normalized squared ordered kernel $\psi_r^2 / c_r$, conditional on the times, the spatial coordinates form a Brownian bridge of diffusivity $1/2$, so every slot has variance at most $1/8$ and $\EE[e^{2c_0 x_\ell^2} \mid \mathbf{s}] \le (1 - c_0/2)^{-1/2} = \sqrt{8/7}$. By orthogonality across orders,
\begin{equation}\label{eq:int-sob}
  \EE\big\|\nabla^k V\big\|_{\cH_* \otimes \cH^{\otimes(k-1)}}^2
  \le \sqrt{2} \sum_{r \ge k} r^{\underline{k}}\, t^{r/2} c_r < \infty \qquad (k = 1, 2).
\end{equation}
The spatial integration map $g \mapsto \int_\RR g(\cdot, x)\,\mathrm{d}x$ is bounded from $\cH_*$ to $L^2(0,1)$ by Cauchy--Schwarz. At order $r \ge 1$, integrating out the spatial coordinate of $\nabla_{s,x}(t^{r/4} I_r(\tilde{\psi}_r))$ joins the two adjacent heat kernels around the unique time gap containing $s$, giving $\int_\RR \nabla_{s,x}(t^{r/4} I_r(\tilde{\psi}_r))\,\mathrm{d}x = t^{r/4} J_{r-1}(\psi_{r-1})$ ($J_0 = 1$); passing to the limit via~\eqref{eq:int-sob} yields the equality in $L^2(0,1)$:
\begin{equation}\label{eq:int-mass}
  \int_\RR \nabla_{s,x} V\,\mathrm{d}x = t^{1/4} V \qquad \text{for a.e. } s \in (0,1).
\end{equation}

We now reach level $u$ along a deterministic shift without conditioning on a null event. Fix a countable orthonormal basis of $\cH$. By full support of $V$ (Theorem~\ref{thm:limit}), both $\{V(W) < u\}$ and $\{V(W) > u\}$ have positive probability. Conditioning on the tail $\sigma$-field after the first $N$ coordinates, reverse martingale convergence and Kolmogorov's zero-one law show that both conditional probabilities are simultaneously positive on a tail event of positive measure for some finite $N$. Adding an independent standard normal $N$-vector on the first $N$ coordinates gives an everywhere positive joint density for the old and new $N$-vectors, so averaging supplies a deterministic finite-coordinate $h \in \cH$ with $\Pr\{V(W) < u < V(W + h)\} > 0$.

For any smooth Hilbert-valued cylinder function $U$ (into $\RR$ or $\cH_*$), integrating the directional derivative along $[0,1]$ and bounding the shifted expectation by Cauchy--Schwarz against the $L^2$ norm $e^{s^2 \|h\|^2 / 2} \le e^{\|h\|^2/2}$ of the Cameron--Martin density gives
\begin{equation}\label{eq:int-line}
  \EE\sup_{0 \le \lambda \le 1} \|U(W + \lambda h)\| \le \|U\|_{L^2} + e^{\|h\|^2/2}\|\partial_h U\|_{L^2}.
\end{equation}
For each fixed $r$, truncating $\tilde{\psi}_r$ to a compact product cube $K^r \subset \Omega^r$ (where the symmetric weight $\frac{1}{r}\sum_{\ell=1}^r e^{2c_0 x_\ell^2}$ is bounded) and approximating by finite-rank symmetric sums of tensor products of $C_c^\infty(\Omega)$ functions yields smooth cylinder polynomials approximating $V$ simultaneously in $L^2$ and in the weighted Sobolev norms~\eqref{eq:int-sob} for $k = 1, 2$. Applying~\eqref{eq:int-line} along a fast-converging subsequence furnishes versions of $\lambda \mapsto V(W + \lambda h) \in \RR$ and $\lambda \mapsto \nabla V(W + \lambda h) \in \cH_*$ that are continuous on $[0,1]$ almost surely. By Cameron--Martin equivalence,~\eqref{eq:int-mass} holds at $W + \lambda h$ for all rational $\lambda \in [0,1]$ simultaneously a.s., and hence for all $\lambda \in [0,1]$ by continuity in $L^2(0,1)$. On the positive-probability crossing event $\{V(W) < u < V(W + h)\}$, let $\lambda_* = \inf\{\lambda \in [0,1] : V(W + \lambda h) \ge u\} \in (0,1)$ be the first root and put $f = \nabla V(W + \lambda_* h) \in \cH_*$. For a.e.\ $s \in (0,1)$, $e^{(c_0/2)x^2}|f(s,x)| \in L^1(\RR)$, so its spatial Fourier transform $\xi \mapsto \hat{f}(s,\xi)$ is entire with $\hat{f}(s,0) = t^{1/4} u > 0$, hence nonzero for a.e.\ $(s,\xi)$. Because $\cH$ is separable, the conditional law of $f$ given crossing is supported on a closed set of full measure; pick a deterministic $f_0 \in \cH$ in this support whose spatial Fourier transform is a.e.\ nonzero. Then every open $\cH$-ball around $f_0$ is reached by crossing gradients $f$ with positive probability.

\emph{Step 2: Local Gaussian generation of exact sign inputs.}
Set $\delta_n = w^{-1/2}$ and $N_b = \lceil D_0/\delta_n \rceil$. Partition $[n]$ and $[m]$ into $N_b$ consecutive balanced blocks of lengths near $\delta_n w/p \ge w^{1/2}$ and $\delta_n w = w^{1/2}$, respectively, so all block lengths diverge. Let $U_X \in \RR^{n \times N_b}$ and $U_Y \in \RR^{m \times N_b}$ have orthonormal columns given by the normalized block indicators, and put $B_n(g) = U_Y^\top M_n(g) U_X \in \RR^{N_b \times N_b}$. Since each block rectangle has spatial diameter $O(\delta_n)$ and time diameter $O(\delta_n / D_0)$, verifying on $C_c((0,1)\times\RR)$ and extending by contraction gives $\|M_n(g) - U_Y B_n(g) U_X^\top\|_\Frob \to 0$ for every fixed $g \in \cH$.

Let $x, y \sim \mathcal{N}(0, I_{N_b})$ be independent standard Gaussian vectors. Locally on Alice's side, map each $x_a$ by the exact quantile transform to a normalized sum $\tilde{x}_a = U_{X,a}^\top X$ of fair signs of that block's length, and fill the block with a uniform sign string conditioned on that sum using private coins; Bob generates $Y$ identically from $y$. This produces the exact independent distribution $\QQ$, so the original $b_n$-bit interactive protocol runs on $(X,Y)$ with identical inputs, output $F_n$, and worst-case depth $b_n$. By the CLT and second-moment convergence, the centered independent quantile discrepancies $\tilde{x}_a - x_a$ and $\tilde{y}_b - y_b$ have uniformly vanishing mean squared errors $\eta_n, \eta'_n \to 0$. Replacing $\tilde{x}$ and $\tilde{y}$ one side at a time gives
\begin{equation}\label{eq:int-block}
  Z_n(g) - y^\top B_n(g) x \longrightarrow 0 \qquad \text{in } L^2(\QQ)
\end{equation}
for every fixed $g \in \cH$.

\emph{Step 3: Rank obstruction and singular-value clipping.}
Fix a constant $K > (5 C_0 \sqrt{2\pi B_0}/3)^2$ (depending only on $B_0$) and set $r_n = \lceil K D_0 \rceil$. We claim that $\liminf_{n\to\infty} \inf_{\rank(R) \le r_n} \|B_n(f_0) - R\|_\Frob > 0$. Otherwise, lifting rank-$r_n$ approximations $U_Y R_n U_X^\top$ to full coordinates and letting $P_n$ project orthogonally onto their row spaces would yield, along a subsequence, rank-$\le r_n$ orthogonal projections $P_n$ on $\RR^n$ with $\|M_n(f_0)(I - P_n)\|_\Frob \to 0$. The set $\mathcal{S} = \{g \in \cH : \|M_n(g)(I - P_n)\|_\Frob \to 0\}$ is a closed linear subspace of $\cH$ (as $\|M_n(g)(I - P_n)\|_\Frob \le \|g\|_2$). Multiplying rows on the left by a bounded continuous function of $j/m$ or shifting rows by the nearest integer to $\sigma w$ (zero-padded) applies bounded left operators agreeing up to $o_\Frob(1)$ with the corresponding kernel operations (first on $C_c$, using $w/m = D_0^{-1} \to 0$, then by density), so $\mathcal{S}$ is invariant under continuous time multipliers and spatial translations. Because $\hat{f}_0(s,\xi) \neq 0$ a.e., the Wiener--Tauberian argument of Appendix~\ref{app:kernel-rec} forces $\mathcal{S} = \cH$. Yet for $g = \1_{(0,1)\times(0,l]}$, $\|M_n(g)\|_\Frob^2 \to l$, while row sums are at most $\sqrt{\Delta}\,lw/p$ (by disjoint cells in $i$) and column sums are at most $(lw + 2)\sqrt{\Delta}$, giving $\|M_n(g)\|_\op^2 \le (l + o(1))^2/D_0$ and hence $\|M_n(g) P_n\|_\Frob^2 \le \|M_n(g)\|_\op^2 r_n \le K l^2 + o(1)$, contradicting $\|M_n(g) P_n\|_\Frob^2 \to l$ for $0 < l < 1/K$.

By Eckart--Young, choose $\gamma > 0$ small enough that the sum of squared singular values of $B_n(f_0)$ beyond $r_n$ is eventually at least $K\gamma^2$. Clip each singular value of $B_n(f_0)$ at $\gamma/\sqrt{D_0}$ by right multiplication with a symmetric positive contraction $C_n$ in the right singular basis of $B_n(f_0)$. Then either at least $r_n$ singular values hit the cap or the tail beyond $r_n$ is untouched, so in both cases
\begin{equation}\label{eq:int-clip}
  \|B_n(f_0) C_n\|_\op \le \gamma/\sqrt{D_0},
  \qquad
  \|B_n(f_0) C_n\|_\Frob^2 \ge K\gamma^2.
\end{equation}

\emph{Step 4: Splitting into independent fields and conditional interactive bound.}
By diagonal extraction on a countable dense subset of $\cH$ and $\|B_n(g) C_n\|_\Frob \le \|g\|_2$, pass to a further subsequence along which $\langle B_n(g) C_n, B_n(k) C_n \rangle_\Frob \to \langle g, A k \rangle$ for all $g, k \in \cH$, where $0 \preceq A \preceq I$ is a self-adjoint positive contraction on $\cH$. By~\eqref{eq:int-clip}, $\sigma := \|A^{1/2} f_0\| \ge \sqrt{K}\gamma > 0$. Notice that $K, \gamma, f_0, A$ are now fixed independently of the perturbation parameter $e$ below.

Fix any $e \in (0, 1/2)$ and set $R_n = (I - e C_n^2)^{1/2}$. Enumerate a countable total family $\{g_j\}_{j \ge 1}$ in $\cH$ containing $f_0$ and all bounded rational boxes, and by~\eqref{eq:int-op} choose integers $J_n \to \infty$ slowly enough that $J_n \|B_n(g_j)\|_\op^2 \to 0$ for every fixed $j$. Take independent standard Gaussian vectors $x_0, y_0, \bar{x}, \bar{y}, G_X, G_Y \sim \mathcal{N}(0, I_{N_b})$. Given $(x_0, y_0)$, let $P_x, P_y$ project orthogonally onto
\[
  \mathrm{span}\big\{C_n B_n(g_j)^\top y_0 : j \le J_n\big\},
  \qquad
  \mathrm{span}\big\{B_n(g_j) R_n x_0 : j \le J_n\big\},
\]
respectively, and put $x_1 = P_x \bar{x} + (I - P_x) G_X$, $y_1 = P_y \bar{y} + (I - P_y) G_Y$, and
\[
  x = R_n x_0 + \sqrt{e}\, C_n x_1,
  \qquad
  y = \sqrt{1-e}\, y_0 + \sqrt{e}\, y_1.
\]
Conditional on $(x_0, y_0)$, $(x_1, y_1)$ is still independent standard Gaussian, so $(x, y)$ has exact law $\mathcal{N}(0, I_{N_b}) \otimes \mathcal{N}(0, I_{N_b})$. Freeze $\cF_n = (x_0, y_0, \bar{x}, \bar{y})$ and define the $\cF_n$-measurable field
\[
  U_n(g) = \sqrt{1-e}\, y_0^\top B_n(g) R_n x_0 + \sqrt{e(1-e)}\, y_0^\top B_n(g) C_n \bar{x} + \sqrt{e}\, \bar{y}^\top B_n(g) R_n x_0,
\]
along with the independent field $Z_n^*(g) = G_Y^\top B_n(g) C_n G_X$. For every $j \le J_n$, our choice of spans makes $U_n(g_j)$ match the three terms of $y^\top B_n(g_j) x$ involving $x_0$ or $y_0$ identically. In the fourth term $e\,y_1^\top B_n(g_j) C_n x_1$, conditioning on $(x_0, y_0)$ and telescoping $(y_1 - G_Y)^\top B_n(g_j) C_n x_1 + G_Y^\top B_n(g_j) C_n (x_1 - G_X)$ (using conditional covariances $2 P_y, 2 P_x$ of rank at most $J_n$) bounds the squared error by $8 e^2 J_n \|B_n(g_j)\|_\op^2 \to 0$. Thus for every fixed $j$,
\begin{equation}\label{eq:int-split}
  y^\top B_n(g_j) x = U_n(g_j) + e\,Z_n^*(g_j) + o_{L^2}(1).
\end{equation}
Any fixed linear combination of $y^\top B_n(g_j) x$ (or of $Z_n^*(g_j)$) is a bilinear Gaussian form whose SVD gives a sum of independent products of standard normals with vanishing maximal coefficient (by~\eqref{eq:int-op}) and converging squared Frobenius norm, so Lyapunov's CLT and Cram\'er--Wold imply finite-dimensional convergence of $y^\top B_n(\cdot) x$ to white noise and of $Z_n^*$ to $Z(g) = W_1(A^{1/2} g)$. Because $U_n$ and $Z_n^*$ are independent, dividing characteristic functions in~\eqref{eq:int-split} by the nonzero Gaussian characteristic function of $e Z_n^*$ shows that $(U_n, Z_n^*)$ converges jointly in finite-dimensional distributions to independent Gaussian fields
\[
  U_e(g) = W_0\big((I - e^2 A)^{1/2} g\big),
  \qquad
  Z(g) = W_1(A^{1/2} g),
\]
where $W_0, W_1$ are independent white noises on $\cH$; put $W_e = U_e + e Z$ (itself a standard white noise).

By~\eqref{eq:int-boxes} and~\eqref{eq:int-block}, finite rational-box polynomial approximation yields joint convergence of $(L_n, U_n, Z_n^*)$ to $(V(W_e), U_e, Z)$, and since $\Pr_{\QQ}[F_n \neq \1_{\{L_n > u\}}] \to 0$ and $V$ is atomless at $u$, $F_n$ converges jointly to $\1_{\{V(W_e) > u\}}$. Crucially, given $\cF_n$, Alice's $x$ depends only on $(\cF_n, G_X)$ and Bob's $y$ depends only on $(\cF_n, G_Y)$, so the protocol restricts to a $b_n$-bit interactive protocol on the independent free Gaussians $(G_X, G_Y)$. Applying Lemma~\ref{lem:int-corr} conditionally on $\cF_n$ together with~\eqref{eq:int-clip} gives
\[
  \big|\EE[F_n Z_n^*(f_0) \mid \cF_n]\big| \le C_0 \gamma \sqrt{(b_n + 1)/D_0}.
\]
Testing against any bounded continuous cylinder function $\varphi$ of $U_n$ (using tower property since $U_n$ is $\cF_n$-measurable) and passing $n \to \infty$ at fixed $e$ (justified because $\EE[Z_n^*(f_0)^2] \le \|f_0\|_2^2$ gives uniform integrability and $\sqrt{(b_n+1)/D_0} \le \sqrt{B_0} + o(1)$) yields
\[
  \Big|\EE\big[\varphi(U_e)\,\1_{\{V(W_e) > u\}} Z(f_0)\big]\Big|
  \le C_0 \gamma \sqrt{B_0}\,\EE\big|\varphi(U_e)\big|.
\]
Since $R_e := (I - e^2 A)^{1/2}$ is invertible, $\sigma(U_e) = \sigma(W_0)$ up to null sets. Write $D(W_0) = \EE_{W_1}[\1_{\{V(W_e) > u\}} Z(f_0)]$ and $C = C_0 \gamma \sqrt{B_0}$; note that $|D(W_0)| \le \EE|Z(f_0)| < \infty$ everywhere. For any $\delta > 0$, approximate the localized $\sigma(W_0)$-measurable test $\sgn(D)\1_{\{|D| > C + \delta\}}$ in $L^1(\sigma(W_0))$ by bounded continuous cylinder functions $\varphi_m(U_e)$ with $|\varphi_m| \le 1$; passing $m \to \infty$ in the cylinder inequality above yields
\[
  (C + \delta)\Pr\big(|D(W_0)| > C + \delta\big)
  \le \EE\big[|D(W_0)|\,\1_{\{|D(W_0)| > C + \delta\}}\big]
  \le C\Pr\big(|D(W_0)| > C + \delta\big),
\]
forcing $\Pr(|D(W_0)| > C + \delta) = 0$ for every $\delta > 0$ and hence
\begin{equation}\label{eq:int-cond}
  \Big|\EE_{W_1}\big[\1_{\{V(W_e) > u\}} Z(f_0)\big]\Big| \le C_0 \gamma \sqrt{B_0}
  \qquad \text{for a.e.\ } W_0.
\end{equation}
Crucially, because Lemma~\ref{lem:int-corr} is applied directly to the unscaled statistic $Z_n^*(f_0)$ rather than $e Z_n^*(f_0)$,~\eqref{eq:int-cond} holds for every $e \in (0, 1/2)$ with the same $A, \gamma, f_0, B_0$ and with no factor $1/e$.

\emph{Step 5: Uniform linearization along the crossing line.}
For any Gaussian Sobolev function $J = \sum_{r \ge 0} I_r(j_r)$ with $\EE\|\nabla J\|^2 = \sum_{r \ge 1} r\cdot r!\|j_r\|^2 < \infty$, define $T_e J = (J(W_e) - J(W_0))/e$. Because $\EE[W_e(g) W_0(k)] = \langle R_e g, k \rangle$ and $0 \preceq I - R_e \preceq e^2 I$ (hence $I - R_e^{\otimes r} \preceq r e^2 I$), the Wiener-chaos isometry gives
\[
  \|T_e J\|_2^2 = \frac{2}{e^2} \sum_{r \ge 1} r!\,\langle j_r, (I - R_e^{\otimes r}) j_r \rangle \le 2\,\EE\|\nabla J\|^2.
\]
Expanding $T_e J$ directly on smooth cylinder polynomials and extending by density in the $W^{1,2}$ norm yields $T_e J \to W_1(A^{1/2}\nabla J(W_0))$ in $L^2(W_0, W_1)$. Put $E_e(W_0, W_1) = T_e V - W_1(A^{1/2}\nabla V(W_0))$. Since replacing $W_0$ by $W_0 + \lambda h$ shifts $W_e$ by $\lambda R_e h$, the directional derivative of $E_e$ in $W_0$ along $h$ equals
\[
  T_e(\partial_h V) - W_1\big(A^{1/2}\nabla(\partial_h V)(W_0)\big) + e^{-1}(\partial_{(R_e - I)h} V)(W_e),
\]
which tends to $0$ in $L^2(W_0, W_1)$ as $e \downarrow 0$ by~\eqref{eq:int-sob} and $e^{-1}\|(R_e - I)h\| \le e\|h\| \to 0$. Applying~\eqref{eq:int-line} on the product space $(W_0, W_1)$ (shifting only $W_0$ along $h$) gives $\EE_{W_0, W_1}[\sup_{\lambda \in [0,1]} |E_e(W_0 + \lambda h, W_1)|] \to 0$. Passing to a deterministic subsequence $e_j \downarrow 0$, we obtain $\EE_{W_1}[\sup_{\lambda \in [0,1]} |E_{e_j}(W_0 + \lambda h, W_1)|] \to 0$ for a.e.\ fixed $W_0$.

\emph{Step 6: Contradiction via rational shifts.}
By Cameron--Martin equivalence for each fixed shift $\lambda h$ and countability of $\{e_j\} \times ([0,1]\cap\mathbb{Q})$, there is a full-measure set of $W_0$ on which~\eqref{eq:int-cond} holds at $W_0 + \lambda h$ for all $j \ge 1$ and all rational $\lambda \in [0,1]$, the continuous versions along $W_0 + \lambda h$ match the defining formulas for $E_{e_j}(W_0 + \lambda h, W_1)$ for a.e.\ $W_1$, and $\EE_{W_1}[\sup_{\lambda \in [0,1]}|E_{e_j}(W_0 + \lambda h, W_1)|] \to 0$. By Step~1, pick a realization $W_0$ in this full-measure set belonging to the positive-probability crossing event with $\|f - f_0\|_\cH < \sigma/4$. By continuity of $\lambda \mapsto V(W_0 + \lambda h)$, choose rational $\lambda_j \to \lambda_*$ with $|V(W_0 + \lambda_j h) - u| \le e_j^2$. Since $\nabla V(W_0 + \lambda_j h) \to f$ in $\cH$, the expansion at $\lambda_j$ yields
\[
  Y_j := \frac{V\big(W_{e_j}(W_0 + \lambda_j h, W_1)\big) - u}{e_j}
  \longrightarrow W_1(A^{1/2} f) \qquad \text{in } L^1(W_1).
\]
Because $\|A^{1/2} f\| \ge \sigma - \|f - f_0\| > 3\sigma/4 > 0$, the Gaussian limit has no atom at $0$, so $\1_{\{Y_j > 0\}} \to \1_{\{W_1(A^{1/2} f) > 0\}}$ in $W_1$-probability. Multiplying by the fixed integrable variable $Z(f_0) = W_1(A^{1/2} f_0)$ and applying dominated convergence to~\eqref{eq:int-cond} at $(W_0 + \lambda_j h, e_j)$ yields, by Gaussian regression (using $\|A^{1/2} f\| < 5\sigma/4$ and $\langle A^{1/2} f, A^{1/2} f_0 \rangle > 3\sigma^2/4$),
\[
  C_0 \gamma \sqrt{B_0}
  \ge \frac{|\langle A^{1/2} f, A^{1/2} f_0 \rangle|}{\sqrt{2\pi}\,\|A^{1/2} f\|}
  \ge \frac{3\sigma}{5\sqrt{2\pi}}
  \ge \frac{3\sqrt{K}\,\gamma}{5\sqrt{2\pi}}.
\]
Since $\gamma > 0$, this contradicts $K > (5 C_0 \sqrt{2\pi B_0}/3)^2$, ruling out every bounded-ratio subsequence and proving part~2.
\end{proof}

%% file: app/F_algs.tex
% =====================================================================
% APPENDIX F: ALGORITHMIC DETAILS & SUPERCRITICAL COMMUNICATION
% =====================================================================
\section{Algorithmic Implementation Details and Supercritical Communication}\label{app:algs}

This appendix completes the proofs of Section~\ref{sec:algs} and Theorem~\ref{thm:comm}(3): truncation and floating-point precision for Algorithm~\ref{alg:bucket-dp}, the general-density grid-polynomial distinguisher (Algorithm~\ref{alg:grid-poly}), full proofs of Lemmas~\ref{lem:growing-B} and~\ref{lem:shared-poly} plus batched shift-correlation and range-maximum details for Algorithm~\ref{alg:path-max}, and the supercritical communication bounds of Theorem~\ref{thm:comm}(3).

\subsection{Truncation and floating-point precision for Algorithm~\ref{alg:bucket-dp}}\label{app:bucket-prec}

To implement the untruncated recursion~\eqref{eq:bucket-wt} of Section~\ref{sec:alg-bucket} in $\tO(n)$ bit operations, put $s_n = \lceil\log_2(2n)\rceil$ and retain only increments $r \le 32 s_n$ and output indices within $\lceil\sqrt{12 m s_n}\rceil$ of $p$ times the number of processed input positions. Under a uniform $m$-subset, every bucket has expected occupancy $p N_h \le 2$, giving upper tail at most $(2e/k)^k$ at $k = 32 s_n$; at each prefix, the hypergeometric displacement tail at $b$ is at most $2 e^{-2b^2/m}$. By a union bound, the discarded subset probability is $O(n^{-10})$. Because all terms are nonnegative and each embedding likelihood has mean $1$ under $\QQ$, the mean absolute ($L^1(\QQ)$) truncation error equals the discarded subset probability $O(n^{-10})$.

There are $O(m\sqrt{m s_n})$ retained states and $O(s_n)$ increments per state; prefix sums of $Y$ yield $v$ in $O(1)$ operations, and each step weight~\eqref{eq:bucket-wt} has polylogarithmic bit length. Using normalized binary floating-point arithmetic with $64 s_n$ significant bits and $O(\log n)$ exponent bits (rounding down after each positive operation, treating zero exactly, and computing $\binom{n}{m}$ as a running product of $m$ ratios), every path meets $O(n s_n)$ monotone positive operations, giving relative error $O(n s_n 2^{-64 s_n})$ and additional $L^1(\QQ)$ rounding error $O(n^{-10})$ since $\EE[L_c] = 1$. Comparing against a positive rational threshold $u$ of polylogarithmic bit length aligns exponents first. Total bit complexity is $(n + m^{3/2})\,\mathrm{polylog}\, n$; since $m^{3/2} \le n\sqrt{T}$ without flips, Algorithm~\ref{alg:bucket-dp} runs in $\tO(n)$ bit operations throughout $T \le 10^{-3}\log w$, achieving additive excess risk $O(w^{-1/1000})$ at every such cost $u$ and unit-cost risk $(1+o(1))R_{n,m}(1)$, proving Theorem~\ref{thm:algs}(1). (At nonzero flip probability, the same recursion applies by averaging~\eqref{eq:bucket-wt} over independent flips via convolution of two binomials of lengths $v$ and $r-v$.)

\subsection{Evaluating the grid polynomial for general densities}\label{sec:alg-grid}

When $p \in (0,1)$ is not sparse (e.g., constant density with small sign correlation $a$), we cannot bound $m^{3/2}$ by $n\sqrt{T}$. Instead, we evaluate the grid polynomial $P_0$ of Appendix~\ref{sec:transfer-quant} directly via fast signed integer convolutions and a tiny heat-kernel DAG (Algorithm~\ref{alg:grid-poly}), completing the algorithmic assertion of Theorem~\ref{thm:transfer} and the general-$p$ case of Theorem~\ref{thm:noisy}.

\input{algo/grid_poly}

\noindent\textbf{All square sums at once.}
Form the input bucket sums $\bar{X}_k = \sum_{i:\lfloor pi \rfloor = k} X_i$ for $0 \le k \le m$. For each time interval of the grid (using output indices $j$ whose time cells lie in it), compute
\[
  C_\ell = \sum_{j\text{ in the interval}} Y_j \bar{X}_{j+\ell} \qquad (|\ell| \le dw + 3)
\]
with zero extension, using one reversed signed integer convolution per time interval on the $\bar{X}$ slice enlarged by $\lceil dw \rceil + 4$ on each end. Prefix sums over $\ell$ recover every unnormalized square sum $S_B$ matching~\eqref{eq:retained-cells}. Across all $1/\gamma$ time intervals, total convolution length is $O(m + (dw+1)/\gamma) = O(m)$ (since $m \ge w^2$ and $\gamma \ge w^{-1/32}$). Packing nonnegative parts in base $2^{O(\log n)}$ and using fast integer multiplication gives $\tO(n)$ bit complexity. All grid membership comparisons are exact since $w^2 = m(1-m/n)$ is rational.

\noindent\textbf{Products as paths and bit precision.}
Build a DAG on the $M$ square centers plus source $(0,0)$ and sink $(1,0)$, placing an edge $B \to C$ of weight $g_\tau(x_C - x_B)$ whenever $\tau = s_C - s_B \ge 2\epsilon$, and vertex weight $a\delta S_B$ at each interior square $B$. Summing path weights over lengths $0 \le r \le d$ and dividing by $g_1(0)$ yields $P_0$ in $O(d(M+2)^2) = o(m)$ arithmetic operations. Approximate every distinct edge/vertex factor and $1/g_1(0)$ by a dyadic rational with absolute error $2^{-L_n}$, $L_n = \lceil\log_2(2n)\rceil^3$ (using arctangent series for $\pi$, bisection for square roots, setting heat-kernel exponentials with argument below $-4L_n$ to zero, and $O(L_n)$-term Taylor polynomials on $[-4L_n,0]$), then evaluate the DP in exact dyadics. Since weights are polynomially bounded, path lengths are $O(\log n)$, and there are at most $\exp(O(\log^2 n))$ paths, telescoping gives uniform error $2^{-L_n}\exp(O(\log^2 n))$ in $(n+m)\,\mathrm{polylog}\, n$ bit operations. For $d \le 2$ (which admits no interior-vertex paths, i.e., $w < 2^{384}$), output $1$.

\subsection{Proofs of Lemmas~\ref{lem:growing-B} and~\ref{lem:shared-poly} and implementation of Algorithm~\ref{alg:path-max}}\label{app:path-details}

\noindent\textbf{Finite-length fallback check.}
As noted in Section~\ref{sec:exp-path}, checking $d \ge 12$ is essential: for $d < 12$, the floor $\delta_d = 2^{-\lfloor d/12 \rfloor}$ equals $1$, forcing every central edge weight to be at least $1$ and causing the unguarded test to accept every input. Reaching $d \ge 12$ requires $H > 2^{4095}$. Without flips, passing $H > 2^{4095}$ and $T \ge 5$ requires $n = TH(H+1)^2 > 5\cdot 2^{12285}$; below this size the algorithm runs Algorithm~\ref{alg:band-test}.

\begin{proof}[Proof of Lemma~\ref{lem:growing-B}]
The first inequality in~\eqref{eq:Pl-moments} follows directly from summing~\eqref{eq:bin-tail} over $(j,j') \in \ZZ^2$. For the second, let $b$ be either block length; then $bs = B + O(s)$ and $bv = (B + O(s))H^2 = (1+o(1))BH^2$ (with $s = \kappa^2 v \le H^{-2} \to 0$). Consider any central increment $|x| \le \lceil B^2 \rceil$, so $|l - bp| = O((1+B^2)H)$, and any inner margin bin pair $|j|, |j'| \le d^2$.

\emph{1. Parameters of comparison and middle blocks.} For $l' = l - (j+j')h$, we have $|l' - bp| = O((B^2 + d^2)H)$. Since $\min(bp, b(1-p)) \ge bv = (1+o(1))BH^2$, \emph{both} $l'/(bp)$ and $(b-l')/(b(1-p))$ equal $1 + O((B^2 + d^2)/(BH))$ regardless of whether $p$ is near $0$ or $1$. Consequently, the comparison block of $b$ inputs and $l'$ outputs has time and transverse width
\begin{align*}
  T' &= \frac{a^4 (l')^3}{b(b - l')} = (bs)\!\left(1 + O\!\left(\frac{B^2 + d^2}{BH}\right)\right) = B + O\!\left(s + \frac{B^2 + d^2}{H}\right) = B + o(1), \\
  w' &= \sqrt{l'(1 - l'/b)} = \Theta(H\sqrt{B}).
\end{align*}
Similarly, since $\min(gp, g(1-p)) \ge gv = (1+o(1))H^2$, we have $gp/h, g(1-p)/h \ge c H \gg d^2$, so for every $(u,z) \in \cJ_j \times \cJ_{j'}$ with $|j|, |j'| \le d^2$, we have $u > h$ and $z > 0$ eventually; hence every middle output interval $(u, l-z]$ lies wholly inside the retained output $(h, l]$ and the middle block of $b_0 = b - 2g$ inputs and $m' = l - u - z$ outputs is legal with time $T^{\mathrm{mid}} = B - 2 + o(1)$ and width $\Theta(H\sqrt{B})$.

\emph{2. Quantitative transfer and $d$-independent bad-pair error.} Because $T' = B + o(1) = O(\sqrt{\log\log H}) \ll \eta\log w'$ ($\eta = 10^{-3}$), Theorem~\ref{thm:transfer} applies to $L'$ and $|x^\theta - y^\theta| \le |x-y|^\theta$ yields $|\EE[(L')^\theta] - \Mom_\theta(T')| \le W_2(\cL_{\QQ}(L'), \cL(\cW_{T'}))^\theta = O(H^{-\eta\theta})$. For the two margins, the actual counts are $u - jh$ and $z - j'h$, which stay within $h$ of $gp$ \emph{independently of $j, j', d$}. Applying Lemma~\ref{lem:margin-unif} with $C = 1$ therefore gives bad-pair probability $O_\theta(H^{-2\eta})$ with a constant independent of $d$. Repeating the weighted bad-pair bound from Lemma~\ref{lem:rounded-block} (conditional mean $1$ for each $L_{u,z}^{\mathrm{mid}}$ given $Y$, and $\sum_{u,z} w_{u,z} \le h\pi_b(l') \le C$) bounds the bad-pair fractional moment by $O_\theta(H^{-2\eta\theta})$ without taking a union bound over exact offsets. Thus, for every $|j|, |j'| \le d^2$,
\[
  \EE\big[(h D_l^{j,j'})^\theta\big] \le C_\theta e^{-c\theta(|j|+|j'|)}\Big(\Mom_\theta(T') + O_\theta(H^{-\eta\theta})\Big).
\]

\emph{3. Outer bins and summation.} By~\eqref{eq:bin-tail} and Jensen, summing all outer bin pairs $\max(|j|,|j'|) > d^2$ for a fixed central $l$ costs at most $C_\theta d^2 e^{-c\theta d^2}$. There are $O(1 + B^2)$ central increments $|x| \le \lceil B^2 \rceil$ and $O((1+d^2)^2)$ inner bin pairs (and $e^{-c\theta(|j|+|j'|)}$ is already summable). Because $B = O(\sqrt{d})$ and $d = O(\log\log H)$, both $(1+B^2)H^{-\eta\theta}$ and $(1+B^2)d^2 e^{-c\theta d^2}$ are $o(e^{-CB})$ for every fixed $C > 0$. Finally, by~\eqref{eq:At-asymp} and $T' = B + o(1)$, $\Mom_\theta(T') = \exp(B\Lambda(\theta) + o_\theta(B))$ uniformly over all central $l$, inner $(j,j')$, block lengths $b$, and legal starts $q$. Summing proves~\eqref{eq:Pl-moments}.
\end{proof}

\noindent\textbf{Explicit shared-polynomial construction.}
For each central increment $|x| \le \lceil B^2 \rceil$, keep only central margin bins $|j|, |j'| \le d^2$ (whose omitted tail in $P_{q,l}$ has $L^1$ norm $O(d^2 e^{-c d^2})$ by~\eqref{eq:bin-tail}), set $b_0 = b - 2g$, and group pairs $(u,z)$ by $u_0 = D_{\mathrm{bin}}\lfloor u/D_{\mathrm{bin}}\rfloor$ and $z_0 = D_{\mathrm{bin}}\lfloor z/D_{\mathrm{bin}}\rfloor$, summing their nonnegative weights $h\,q_+(u)\,\pi_{b_0}(l-u-z)\,q_-(z)$ into a single group weight $\omega_{u_0, z_0}$. There are $O((d^2 G_{\mathrm{bin}})^2) = \mathrm{polylog}\, n$ groups per increment.

For a group $(u_0, z_0)$, set $m_0 = l - u_0 - z_0$, $p_0 = m_0/b_0$, and $w_0 = \sqrt{m_0(1-p_0)}$. Partition the middle input $[b_0]$ by $s_1 = \lfloor p_0 i / D_{\mathrm{bin}} \rfloor$ and the output (measured from $q + u_0$) by $s_2 = \lfloor (j_0 - 1)/D_{\mathrm{bin}} \rfloor$. Retain a whole input-output rectangle in a grid square $B_{\mathrm{sq}}$ (using the present $d, \epsilon, \gamma$ in coordinates $(j_0/m_0, (p_0 i - j_0)/w_0)$) if the representative point $(s_2 D_{\mathrm{bin}}/m_0, (s_1 - s_2)D_{\mathrm{bin}}/w_0)$ lies inside $B_{\mathrm{sq}}$ at distances at least $16 D_{\mathrm{bin}}/m_0$ (in time) and $16 D_{\mathrm{bin}}/w_0$ (in space) from the boundary of $B_{\mathrm{sq}}$ and the output bin lies wholly within $(q+h, q+l]$. Let $P_{u_0, z_0}$ be the grid polynomial of Appendix~\ref{sec:transfer-quant} evaluated on these rectangles with parameters $(m_0, p_0, w_0)$ (and time $T_0 = a^4 m_0^3/(b_0(b_0 - m_0))$), and define $U_{q,l} = \sum_{\text{central groups }(u_0, z_0)} \omega_{u_0, z_0}\, P_{u_0, z_0}$.

\begin{proof}[Proof of Lemma~\ref{lem:shared-poly}]
Fix a central group $(u_0, z_0)$ and any pair $(u,z)$ in it, with actual middle parameters $m' = l - u - z$, $p' = m'/b_0$, $w' = \sqrt{m'(1-p')}$, and $T^{\mathrm{mid}} = B - 2 + o(1)$. Because $0 \le u - u_0, z - z_0 < D_{\mathrm{bin}}$, we have $0 \le m_0 - m' < 2 D_{\mathrm{bin}}$, so $|p' - p_0| b_0 \le 2 D_{\mathrm{bin}}$. Since $m_0 \ge w_0^2 = \Theta(H^2 B)$ and $|(w')^2 - w_0^2| \le |m' - m_0| \le 2 D_{\mathrm{bin}}$, both relative parameter errors satisfy
\[
  \left|\frac{p'}{p_0} - 1\right| \le \frac{2 D_{\mathrm{bin}}}{w_0^2},
  \qquad
  \left|\frac{w'}{w_0} - 1\right| \le \frac{2 D_{\mathrm{bin}}}{w_0^2}.
\]
In particular, the degree-$r$ normalization ratio $(\delta_0/\delta')^r = ((p_0/w_0)/(p'/w'))^r = 1 + O(d D_{\mathrm{bin}}/w_0^2)$ for $1 \le r \le d$.

For any cell $(i, j')$ in a retained rectangle (with actual output offset $j' = j_0 - (u - u_0)$ from $q+u$), we have $|p_0 i - s_1 D_{\mathrm{bin}}| < D_{\mathrm{bin}}$ and $|j' - s_2 D_{\mathrm{bin}}| \le 2 D_{\mathrm{bin}}$, yielding time and spatial coordinate displacements
\[
  \left|\frac{j'}{m'} - \frac{s_2 D_{\mathrm{bin}}}{m_0}\right| \le \frac{5 D_{\mathrm{bin}}}{m_0},
  \qquad
  \left|\frac{p' i - j'}{w'} - \frac{(s_1 - s_2)D_{\mathrm{bin}}}{w_0}\right| \le \frac{8 D_{\mathrm{bin}}}{w_0}.
\]
The $16$-margin trim therefore guarantees that every retained cell lies strictly inside its square $B_{\mathrm{sq}}$ in the actual $(u,z)$-coordinates, while every cell farther than $32 D_{\mathrm{bin}}/m_0$ and $32 D_{\mathrm{bin}}/w_0$ from the sides of $B_{\mathrm{sq}}$ is retained (and since $gp/h \ge cH \gg d^2$, all retained output bins automatically lie inside $(q+h, q+l]$). Using $D_{\mathrm{bin}} \le \sqrt{gv}/2^{8d} = O(H 2^{-8d})$, $w_0 = \Theta(H\sqrt{B})$, and $\gamma = 2^{-4d}$, the relative volume loss per square is
\[
  O\!\left(\frac{D_{\mathrm{bin}}}{w_0 \gamma} + \frac{D_{\mathrm{bin}}}{m_0 \gamma}\right) = O\!\left(\frac{D_{\mathrm{bin}}}{w_0 \gamma}\right) = O(2^{-4d}).
\]
Moreover, because $d = \lfloor\log_2\lceil\log_2 H\rceil\rfloor$ implies $H \ge 2^{2^d - 1}$, the middle width $w' = \Theta(H\sqrt{B})$ grows doubly exponentially in $d$ (far exceeding the $w \ge 2^{128d}$ requirement of Lemma~\ref{lem:mesh}), so all $1/w'$ lattice errors are doubly exponentially small in $d$, while the mesh, oscillation, and rectangle-trim errors are $O(d^{3/2} 2^{-d/2} + d^4 2^{-2d} + d 2^{-4d}) = o(2^{-d/3})$. Re-running the proof of Lemma~\ref{lem:mesh} on these retained rectangles therefore shows that the order-$r$ squared kernel error is bounded by $C c_r 2^{-d/3}$ uniformly for $1 \le r \le d$. Summing across degrees by isometry with Corollary~\ref{cor:tail} gives
\[
  \big\|L_{u,z}^{\mathrm{mid}} - P_{u_0, z_0}\big\|_2^2
  \le C 2^{-d/3} \Mom_2\big(B + O(1)\big) + \sum_{r > d} C c_r (B + O(1))^{r/2}.
\]
Because $\Mom_2(B + O(1)) = e^{O(B)} = e^{O(\sqrt{d})} = 2^{o(d)}$ and the tail beyond $r = d$ is $2^{-\omega(d)}$ (since $B \ll d$), taking square roots proves $\|L_{u,z}^{\mathrm{mid}} - P_{u_0, z_0}\|_2 \le 2^{-d/6 + o(d)}$.

Finally, because $\EE[\widetilde{L}_{u,z}] = 1$, the sum of all central group weights satisfies $\sum_{u_0, z_0} \omega_{u_0, z_0} = \sum_{|j|,|j'|\le d^2} \EE[h D_l^{j,j'}] \le C B^{-1/2} \sum_{j,j'} e^{-c(|j|+|j'|)} \le C$ uniformly in $d, B, H$. By the $L^1$ triangle inequality and the $O(d^2 e^{-c d^2})$ outer-bin tail, $\EE_{\QQ}|U_{q,l} - P_{q,l}| \le O(d^2 e^{-c d^2}) + C\cdot 2^{-d/6 + o(d)} \le \frac{1}{2}\cdot 2^{-d/7}$ for all large $d$.
\end{proof}

\noindent\textbf{Batched shift correlations and range maxima.}
Fixing one layer, central increment, group, and square, eligible $s_2$ lie in an integer interval $I = [l_0, r_0]$ (independent of $q$ because $q, h, l, u_0$ are all multiples of $D_{\mathrm{bin}}$), and eligible differences $s_1 - s_2$ lie in an integer interval $J'$. Writing $\bar{X}_j$ for local input bin sums and $\bar{Y}_j$ for global output bin sums of length $D_{\mathrm{bin}}$ (numbered from $0$), the square sum at start $q$ is
\[
  \sum_{j \in I} \left(\sum_{\nu \in J'} \bar{X}_{j+\nu}\right) \bar{Y}_{j + (q+u_0)/D_{\mathrm{bin}}}.
\]
Prefix sums evaluate the inner sum; reversing its array and running one signed integer convolution against the relevant output slice (starting at index $y_0$) gives the correlation for shift $s_0 = (q+u_0)/D_{\mathrm{bin}}$ at zero-based index $r_0 + s_0 - y_0$. Note that for every central increment and inner group in layer $i$, we have $m_0 = b_0 p + O((B^2 + d^2)H)$; summing across all $k \le T$ layers (using $\sum_i b_0 \le n$, $m \ge nv = T H^2$, and $B^2 + d^2 = o(H)$) gives $\sum_{i=1}^k m_0 \le m + O(T(B^2 + d^2)H) = (1+o(1))m = O(m)$.

For far maximization, a predecessor $z h$ of vertex $t h$ adds $-\lfloor |t - z - J_b|/K_{\mathrm{far}} \rfloor$. Writing $z = u K_{\mathrm{far}} + v$ ($0 \le v < K_{\mathrm{far}}$), this equals $u - \lfloor (t - J_b - v)/K_{\mathrm{far}} \rfloor$ when $t - z - J_b > \lceil B^2 \rceil$ and $-u - \lfloor (J_b + v - t)/K_{\mathrm{far}} \rfloor$ when $t - z - J_b < -\lceil B^2 \rceil$. Storing range-maximum binary trees over previous-layer scores plus $\pm u$ on each residue class $v$ processes each vertex in $O(K_{\mathrm{far}}\log n) = \mathrm{polylog}\, n$ time.

\noindent\textbf{Bit complexity and numerical precision accounting.}
Set $L_n = \lceil\log_2(2n)\rceil^3$. The total bit complexity $\tO(n + T^2)$ summarized in Table~\ref{tab:super-cost} breaks down across four components:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt, topsep=3pt]
  \item \emph{Group-weight precomputation ($\tO(n)$):} There are at most two block lengths $b_i$; binomial mass arrays of size $O(n)$ are computed via running ratios from $(1-p)^N$. With $O(d^2 h)$ margin indices per side, each central increment sums $O(d^4 h^2) = \tO(h^2)$ pairs, where $h^2 = O(H^2) = O(w^2/T) = O(n)$, across $\mathrm{polylog}\, n$ increments and groups.
  \item \emph{Shift-batched FFT convolutions and local DP ($\tO(n + T^2)$):} Per layer, central increment, group, and square, one convolution of length $O(1 + m_0/D_{\mathrm{bin}} + G_{\mathrm{bin}} T)$ covers all $O(T)$ starting positions $q$. Summing across $k \le T$ layers (using $\sum_i m_0 = O(m)$ and $\mathrm{polylog}\, n$ settings per layer) takes $\tO(m/D_{\mathrm{bin}} + T^2)$, plus $\tO(T^2)$ for local DAG evaluation per start.
  \item \emph{Layered path maximization ($\tO(T^2)$):} Across $k \le T$ layers with $O(T)$ vertices per layer, each vertex checks $O(B^2) = \mathrm{polylog}\, n$ central predecessors directly and queries $2 K_{\mathrm{far}} = \mathrm{polylog}\, n$ residue-class range-maximum trees for far predecessors.
  \item \emph{Numerical precision ($\mathrm{polylog}\, n$ factor per operation):} Nonnegative weights (binomial masses, $q_\pm$, $\omega_{u_0,z_0}$) are computed in normalized floating-point with $L_n$ significant bits and $O(\log n)$ exponent bits (relative error $O(n 2^{-L_n})$) and rounded onto the absolute dyadic grid $2^{-L_n}\ZZ$. For signed grid polynomials $P_{u_0,z_0}$, heat and vertex factors are rounded to $2^{-L_n}$ and combined with the dyadic group weights in exact dyadics, so each group incurs at most $2^{-L_n}\exp(O(\log^2 n))$ error, summed over $\mathrm{polylog}\, n$ groups well below $\frac{1}{2}\cdot 2^{-d/7}$. Finally, $V_{q,l}$ is an exact positive dyadic rational, so $\lfloor\log_2 V_{q,l}\rfloor$ and $-\lfloor |x|/K_{\mathrm{far}}\rfloor$ are exact $O(\log n)$-bit integers.
\end{itemize}

\subsection{Communicating a fraction of the optimal exponent}\label{sec:exp-comm}

We now prove Theorem~\ref{thm:comm}(3) and its noisy extension in Theorem~\ref{thm:noisy}.

\noindent\textbf{One-way lower bound.}
By~\eqref{eq:hyper-L2} (which holds for all $T > 0$) and Cauchy--Schwarz $1 \le R_{\mathrm{msg}}(1)(1 + \EE_{\QQ}[L_{\mathrm{msg}}^2]) \le 2 R_{\mathrm{msg}}(1)\,\EE_{\QQ}[L_{\mathrm{msg}}^2]$, any $b'$-bit one-way (hence also simultaneous) protocol satisfies
\[
  -\log R_{\mathrm{msg}}(1) \le \log 2 + \frac{2 b' \rho \log 2}{1 + \rho}.
\]
Achieving $\liminf (-\log R_{\mathrm{msg}}(1))/T \ge \alpha/(36\sqrt{3})$ therefore requires $b' = \Omega_\alpha(T/\rho)$ bits per party.

\noindent\textbf{Simultaneous upper bound: fixed-$d$ limit order and quantization error.}
Unlike Section~\ref{sec:exp-path}, here we reverse the order of limits in a \emph{two-stage limit}: we first fix a large constant integer $d \ge 25$, put $b_* = \lfloor \sqrt{d} \rfloor \ge 5$, $k = \max(1, \lfloor T/b_* \rfloor)$, $B = T/k$, and send $H, T \to \infty$ (so $B \to b_* > 4$ while $d$ remains fixed, meeting Lemma~\ref{lem:rounded-block}); only \emph{afterward} do we let $d \to \infty$ to choose a constant $d = d(\alpha)$ attaining fraction $\alpha \in (0,1)$ of the optimal exponent.

\emph{1. Fixed-$d$ block moments as $H, T \to \infty$.} Repeat the proof of Lemma~\ref{lem:growing-B} with $d$ held fixed and $H, T \to \infty$: the comparison-block transfer error $O(H^{-\eta\theta})$ and bad-pair error $O_\theta(H^{-2\eta\theta})$ vanish as $o_{d,n}(1)$, while the $d$-dependent terms stay explicit. At $\theta_* = 1/\sqrt{3}$, we obtain
\[
  \limsup_{H,T\to\infty} \sum_{|x| \le \lceil B^2 \rceil} \EE_{\QQ}[P_{q,l}^{\theta_*}]
  \le C_{\theta_*}(1 + b_*^2)\Big(\Mom_{\theta_*}(b_*) + d^2 e^{-c\theta_* d^2}\Big)
  = \exp\big(b_* \Lambda(\theta_*) + o_d(b_*)\big),
\]
where $o_d(b_*)/b_* \to 0$ as $d \to \infty$. Likewise, re-running Lemma~\ref{lem:shared-poly} at fixed large $d$ (as $H, T \to \infty$) gives $\limsup_{H,T\to\infty} \EE_{\QQ}|U_{q,l} - P_{q,l}| \le \frac{1}{2}\cdot 2^{-d/7}$ on every central edge (once $d \ge d_0$ for an absolute constant $d_0$).

\emph{2. Bin counts and quantization.} For each block of length $b_i$, Alice uses the $O_d(1)$ partitions indexed by the central increments and groups of Appendix~\ref{app:path-details}. For each such group she bins the middle input by $s_1 = \lfloor p_0 i / D_{\mathrm{bin}} \rfloor$ in local coordinates; each full input bin contains $D_{\mathrm{bin}}/p_0 + O(1)$ sites, and since $p_0 b_0 = m_0 = b_0 p + O_d(H)$ and $D_{\mathrm{bin}} = \lfloor \sqrt{gv}/2^{8d} \rfloor = \Omega_d(H)$, there are at most $1 + \lfloor m_0/D_{\mathrm{bin}} \rfloor = O_d(1 + b_i p/H)$ nonempty bins per partition (disjoint within each partition, with no independence assumed across distinct partitions). Bob uses one global partition of $[m]$ into consecutive bins of $D_{\mathrm{bin}}$ output sites, with a possibly shorter final bin. Because $m/H = m\kappa = T/\rho$ identically and $k \le T \le T/\rho$, each party uses $O_d(k + m/H) = O_d(T/\rho)$ bins in total.

For a target MSE $\varepsilon_d > 0$ depending only on $d$, normalize each bin sum $A$ of length $N_A \ge 1$ to $U_A = N_A^{-1/2}\sum_{t \in A} Z_t$ ($\EE[U_A] = 0$, $\EE[U_A^2] = 1$, $\EE[U_A^4] \le 3$). Deterministically clip $U_A$ to $[-R_d, R_d]$ (tail MSE $\le 3/R_d^2$) and quantize $[-R_d, R_d]$ onto a uniform grid of step $\Delta_d$, sending $O_d(1)$ bits per bin sum ($O_d(T/\rho)$ bits per party total) and reconstructing by the conditional mean $\widehat{U}_A = \EE_{\QQ}[U_A \mid \text{bin}]$. Then $\EE[\widehat{U}_A] = 0$, $\EE[\widehat{U}_A^2] \le 1$, and $\EE[(U_A - \widehat{U}_A)^2] \le 3/R_d^2 + \Delta_d^2 \le \varepsilon_d$ uniformly in $n, p, a$, while distinct bins in the same partition remain mutually independent. Crucially, each edge weight $W_{q,l}^{\mathrm{quant}}$ reads only complete bins inside $(g, b_i - g]$ and $(q+h, q+l]$, so independence along every fixed path $\mathbf{q}$ is preserved verbatim.

\emph{3. Uniform quantization error bound.} For any fixed square $B_{\mathrm{sq}}$ in a group $(u_0, z_0)$, the unquantized square sum takes the form $Z_{B_{\mathrm{sq}}} = \sum_{(A,A')\in\cR} c_{A,A'} U_A V_{A'}$ with $\sum_{(A,A')\in\cR} c_{A,A'}^2 \le 1$ (total retained cell area $\le \gamma^2$). Replacing $(U_A, V_{A'})$ by $(\widehat{U}_A, \widehat{V}_{A'})$ gives $\widehat{Z}_{B_{\mathrm{sq}}}$. Because bins are centered and independent, all cross terms between distinct rectangles vanish; for each single rectangle, orthogonality of $U_A - \widehat{U}_A$ to $\widehat{U}_A$ gives $\EE[(U_A V_{A'} - \widehat{U}_A \widehat{V}_{A'})^2] \le 2\varepsilon_d$. Summing yields $\EE[(Z_{B_{\mathrm{sq}}} - \widehat{Z}_{B_{\mathrm{sq}}})^2] \le 2\varepsilon_d$ (and $\EE[Z_{B_{\mathrm{sq}}}^2], \EE[\widehat{Z}_{B_{\mathrm{sq}}}^2] \le 1$). In any allowed $r$-tuple of squares ($1 \le r \le d$), the $2\epsilon$ time separation ensures pairwise disjoint sets of input and output bins across the $r$ squares, so telescoping gives $\|\prod_{\ell=1}^r Z_{B_\ell} - \prod_{\ell=1}^r \widehat{Z}_{B_\ell}\|_2 \le r\sqrt{2\varepsilon_d} \le d\sqrt{2\varepsilon_d}$. Because at fixed $d$ the number of allowed tuples, every polynomial coefficient $T_0^{r/4} f_r \gamma^r$, and the total nonnegative group weight $\sum \omega_{u_0, z_0} \le C$ are all bounded by constants depending \emph{only on $d$} (independent of $n, p, a$), the triangle inequality yields
\[
  \EE_{\QQ}\big|U_{q,l}^{\mathrm{quant}} - U_{q,l}\big| \le C_d \sqrt{\varepsilon_d}
\]
with $C_d$ independent of $n, p, a$. Choosing $\varepsilon_d$ so that $C_d\sqrt{\varepsilon_d} \le \frac{1}{4}\cdot 2^{-d/7}$ keeps $\EE_{\QQ}|U_{q,l}^{\mathrm{quant}} - P_{q,l}| \le 2^{-d/7}$ for all large $H, T$.

Applying the same positive floor $\delta_d = 2^{-\lfloor d/12 \rfloor}$, power-of-two rounding, and noncentral weights as in Section~\ref{sec:exp-path} yields $\limsup_{H,T\to\infty} C_i \le 2\exp(b_*\Lambda(\theta_*) + o_d(b_*))$ for every layer $i$, and hence by~\eqref{eq:Rpath}
\[
  \limsup_{H,T\to\infty} \frac{1}{T}\log R_{\mathrm{path}}^{\mathrm{quant}}
  \le \frac{\log 2}{b_*} + \Lambda(\theta_*) + o_d(1)
  = -\frac{1}{36\sqrt{3}} + o_d(1).
\]
Choosing a constant $d = d(\alpha)$ large enough achieves $\liminf (-\log R_{\mathrm{path}}^{\mathrm{quant}})/T \ge \alpha/(36\sqrt{3})$ using $O_\alpha(T/\rho)$ deterministic simultaneous bits per party. Diagonalizing over $\alpha \uparrow 1$ attains the full exponent whenever both budgets are $\omega(T/\rho)$. This proves Theorem~\ref{thm:comm}(3) and completes Theorem~\ref{thm:noisy}.

%% file: algo/grid_poly.tex
\begin{algorithm}[t]
\caption{General-Density Grid Polynomial Evaluation ($T \le 10^{-3}\log w$, $a \in (0,1]$)}
\label{alg:grid-poly}
\begin{algorithmic}[1]
\Require Strings $X \in \{-1,1\}^n$, $Y \in \{-1,1\}^m$, rational sign correlation $a \in (0,1]$ and cost $u > 0$ of polylogarithmic bit length.
\Ensure Rational approximation $P$ to $L$ and decision bit $\phi = \1_{\{P > u\}}$.
\State Set $p \gets m/n$, $w \gets \sqrt{m(1-p)}$, $d \gets \lfloor(\log_2 w)/128\rfloor$, $\epsilon \gets 2^{-d}$, $\gamma \gets 2^{-4d}$, and $L_n \gets \lceil\log_2(2n)\rceil^3$.
\If{$d \le 2$ (i.e., $w < 2^{384}$)}
  \State \Return $P \gets 1$ and $\phi \gets \1_{\{1 > u\}}$.
\EndIf
\State Form input bucket sums $\bar{X}_k \gets \sum_{i : \lfloor pi \rfloor = k} X_i$ for $0 \le k \le m$.
\For{each time interval $I_t$ of width $\gamma$ in $(0,1]$}
  \State Using one reversed signed integer convolution (with zero extension), compute
  \[
    C_\ell = \sum_{j \in I_t} Y_j \bar{X}_{j+\ell} \qquad \text{for all } |\ell| \le dw + 3.
  \]
  \State Via prefix sums over $\ell$, extract the exact unnormalized square sum $S_B$ for every square $B$ in time slice $I_t$ matching~\eqref{eq:retained-cells}.
\EndFor
\State Construct a DAG on the $M$ square centers plus source $(0,0)$ and sink $(1,0)$: add edge $B \to C$ whenever $s_C - s_B \ge 2\epsilon$, with edge weight $g_{s_C - s_B}(x_C - x_B)$ and interior vertex weight $a\delta S_B$.
\State Approximate every distinct edge/vertex weight and $1/g_1(0)$ by a dyadic rational to absolute error $2^{-L_n}$.
\State Run exact dyadic dynamic programming on the DAG to sum all source-to-sink path weights of length $0 \le r \le d$, and multiply by the dyadic approximation of $1/g_1(0)$ to obtain $P$.
\State \Return $P$ and $\phi \gets \1_{\{P > u\}}$.
\end{algorithmic}
\end{algorithm}

%% file: app/G_hidden.tex
% =====================================================================
% APPENDIX G: DEFERRED PROOFS FOR ALTERNATING HIDDEN WORDS
% =====================================================================
\section{Deferred Proofs for Alternating Hidden Words}\label{app:hidden}

This appendix proves Lemmas~\ref{lem:alt-var} and~\ref{lem:alt-mixed} from Section~\ref{sec:hidden-A}, and records the explicit degree-$2$ quadratic witness explaining why a constant-order signal survives for the alternating pattern despite its vanishing linear projection variance.

\begin{proof}[Proof of Lemma~\ref{lem:alt-var}]
(Note that~\cite[Thm.~17, Eqs.~(4.1) and~(4.7) at $i=1$, pp.~18--19]{JS21} already yields $p^2 \le \beta_{n,y} \le 10 p$ for $m \le n/2$; we derive the sharp leading constant $1/2$ directly.) Assume $m \le n/2$. Expanding $L_m = \EE_A \prod_{r=1}^m (1 + (-1)^r X_{A(r)})$, the Walsh linear coefficient of $X_i$ is
\[
  h_i = \EE_{\QQ_X}[L_m X_i] = -p\,\EE\big[(-1)^{H_i}\big],
  \qquad H_i \sim \mathrm{Hypergeom}(n-1, i-1, m-1),
\]
so $\beta_{n,y} = \sum_{i=1}^n h_i^2$. Set $N = n-1$, $g = \min(i-1, n-i) \le N/2$, and $k = m-1 \le N/2$. Complementing the marked set replaces $H_i$ by $k - H_i$ without changing $|\EE[(-1)^{H_i}]|$, so $|h_i| = p|\EE[(-1)^H]|$ with $H \sim \mathrm{Hypergeom}(N, g, k)$. By symmetry of hypergeometric intersection size, $H$ has the law of the number of marked points in a uniform $a$-subset of $[N]$ with $b$ marked points, where $a = \min(g,k)$ and $b = \max(g,k) \le N/2$. If $a = 0$, $|h_i| = p$. For $a \ge 1$, pair the first $2a \le N$ entries of a uniform permutation of $[N]$ and pick one site per pair by independent fair coins, producing a uniform $a$-subset. Any mixed pair makes the conditional parity expectation zero. Before pair $t \le \lceil a/4 \rceil$, $2(t-1) \le (a-1)/2 < b/2 \le (N-b)/2$ sites have been exposed, so strictly more than $b/2$ marked and $(N-b)/2 \ge N/4$ unmarked sites remain, giving conditional mixing probability at least $2(b/2)(N/4)/N^2 = b/(4N)$. Thus
\[
  |h_i| \le p\left(1 - \frac{b}{4N}\right)^{\lceil a/4 \rceil} \le p \exp\!\left(-\frac{ab}{16N}\right) = p \exp\!\left(-\frac{gk}{16N}\right),
\]
which holds for $a = 0$ as well.

Now fix $x \ge 0$ and let $g = \lfloor x/p \rfloor$. For every fixed integer $r \ge 1$, the $r$-th falling factorial moment of $H$ satisfies $\EE[H^{\underline{r}}] = g^{\underline{r}}\, k^{\underline{r}} / N^{\underline{r}} \to x^r$, so $H \Rightarrow \mathrm{Pois}(x)$ and hence $h_i^2/p^2 = (\EE[(-1)^H])^2 \to e^{-4x}$. Define the step function $f_n(x) = h_{\lfloor x/p \rfloor + 1}^2/p^2$ on $[0, p\lfloor n/2 \rfloor)$ (and $0$ beyond); its integral is $p^{-1}\sum_{i=1}^{\lfloor n/2 \rfloor} h_i^2$. Since $k/N \ge p/2$ eventually, the pair-coupling bound gives $f_n(x) \le e^{1/16} e^{-x/16} \in L^1([0,\infty))$, so dominated convergence yields $p^{-1}\sum_{i=1}^{\lfloor n/2 \rfloor} h_i^2 \to \int_0^\infty e^{-4x}\,\mathrm{d}x = 1/4$. Summing the symmetric right half (the single midpoint for odd $n$ contributes $O(p e^{-\Omega(m)}) = o(1)$) proves $\beta_{n,y}/p \to 1/2$, i.e., $\beta_{n,y} = (1+o(1))m/(2n)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:alt-mixed}]
Put $s = k + \ell$ and $d = s \bmod 2 \in \{0,1\}$, and let $A, D \subset [n]$ be independent uniform subsets of sizes $k, \ell$ with $J = |A \cap D|$. For fixed $(A, D)$ with $J = j$, integrating the product of their likelihoods yields $2^j$ if they prescribe the same sign at every $i \in A \cap D$, and $0$ otherwise. Conditional on $J = j$, sort $A \cup D$ (size $s - j$); all $\binom{s-j}{j}$ choices of the $j$ shared positions in $A \cup D$ are equally likely, because each admits $\binom{n}{s-j}$ choices of $A \cup D$ and $\binom{s-2j}{k-j}$ assignments of the remaining single sites to $A \setminus D$ and $D \setminus A$. Let $a_0, \dots, a_j \ge 0$ be the numbers of single sites before, between, and after the $j$ shared sites (summing to $s - 2j$). Because both prefixes start with $-1$, the indices in $A$ and $D$ at any shared site have equal parity if and only if the \emph{total} number of preceding single sites is even. Thus compatibility is equivalent to $a_0, \dots, a_{j-1}$ all being even. Since $a_0 + \dots + a_j = s - 2j \equiv d \pmod 2$, the last gap $a_j$ automatically has parity $d$ and carries no further constraint (if $d = 1$, $a_0 + \dots + a_{j-1}$ is even and hence at most $s - 2j - 1$, so $a_j \ge 1$). Subtracting $d$ from $a_j$ and halving all $j+1$ gaps puts compatible placements in bijection with weak compositions of $\lfloor s/2 \rfloor - j$ into $j+1$ nonnegative parts, counted by $\binom{\lfloor s/2 \rfloor}{j}$ (valid also at $j = 0$). This proves~\eqref{eq:alt-mixed}.

Now let $k, \ell = (c + o(1)) n^{2/3}$ and put $\lambda = k\ell/n = (c^2 + o(1)) n^{1/3} \to \infty$. Since $J \sim \mathrm{Hypergeom}(n, k, \ell)$, $\EE[J] = \lambda$, $\Var(J) \le \lambda$, $J/\lambda \to 1$ in probability, and $\lambda^2/(2s) \to c^3/4 = \tau$. Writing $2\lfloor s/2 \rfloor = s - d$, uniformly for $0 \le j \le 4e\lambda = O_c(\sqrt{s})$,
\[
  \log f_{k,\ell}(j) = \sum_{r=0}^{j-1} \log\!\left(1 + \frac{j - r - d}{s - j - r}\right)
  = \frac{j(j + 1 - 2d)}{2s} + O\!\left(\frac{j^3}{s^2}\right).
\]
Hence $f_{k,\ell}(J)\1_{\{J \le 4e\lambda\}}$ is uniformly bounded and converges in probability (and expectation) to $e^\tau$. On the tail $j > 4e\lambda$, since $j \le \min(k,\ell) \le s/2$ implies $\lfloor s/2 \rfloor \le s - j$, we have $f_{k,\ell}(j) \le 2^j$; a union bound over $j$-subsets of $A$ gives $\Pr(J \ge j) \le \binom{k}{j}(\ell/n)^j \le (e\lambda/j)^j$, so $\EE[f_{k,\ell}(J)\1_{\{J > 4e\lambda\}}] \le \sum_{j > 4e\lambda} 2^{-j} = o(1)$. Thus $\EE_{\QQ_X}[L_k L_\ell] \to e^\tau$ for every pair of sequences $k, \ell = (c + o(1)) n^{2/3}$. In particular, $\EE_{\QQ_X}[L_m^2] \to e^\tau$ and $\EE_{\QQ_X}[(L_k - L_m)^2] = \EE[L_k^2] - 2\EE[L_k L_m] + \EE[L_m^2] \to 0$.
\end{proof}

\begin{remark}[Degree-2 quadratic witness for the alternating limit]\label{rem:alt-quad}
It is instructive to see \emph{why} a nondegenerate $\Theta(1)$ signal survives for the alternating pattern even though its linear (first Hoeffding) projection $\beta_{n,y} = (1+o(1))m/(2n)$ vanishes: the log-likelihood is asymptotically captured by the purely degree-$2$ statistic $S_n = -p^2 \sum_{1 \le j < i \le n} e^{-2p(i-j)} X_j X_i$. Indeed, write $\alpha = 1 - 2p$ and let $v_1 = 0$, $v_{i+1} = \alpha v_i - p X_i$. Taking expectations in the drift identity of Section~\ref{sec:hidden-A} and summing gives $(4 - Cp)\EE_{\QQ_X}[A_n] \le n p^3 + p$, hence $\EE_{\QQ_X}[A_n] = O(1)$. Put $e_i = z_i - v_i$ and $R_i = -p X_i z_i z_{i+1}$. Equation~\eqref{eq:alt-rec} gives $e_{i+1} = \alpha e_i + R_i$. Since $|z_{i+1} - z_i| \le 8p$, we have $|\EE_{i-1}[R_i]| \le 8p^2 |z_i|$ and $\EE_{i-1}[R_i^2] \le p^2 z_i^2$. Bounding the cross term $2\alpha e_i \EE_{i-1}[R_i]$ by $p e_i^2 + 64 p^3 z_i^2$ yields $\EE_{i-1}[e_{i+1}^2] \le (1 - 2p) e_i^2 + C p^2 z_i^2$ for $p \le 1/4$. Since $e_1 = -1$, summing gives $p^2 \sum_{i=1}^n \EE_{\QQ_X}[e_i^2] = O(p) = o(1)$, so by martingale orthogonality $\sum_{i=1}^n p X_i e_i = o_{L^2}(1)$. Substituting the linear recursion $v_i = -p\sum_{j<i}\alpha^{i-1-j} X_j$ into Section~\ref{sec:hidden-A} and using $L_m/B \to 1$ in $\QQ_X$-probability (from~\eqref{eq:alt-B-L1} and the strictly positive limit of $B$) gives
\[
  \log L_m = -p^2 \sum_{1 \le j < i \le n} \alpha^{i-1-j} X_j X_i - \tau/2 + o_{\QQ_X}(1).
\]
The elementary bound $|\alpha^{h-1} - e^{-2ph}| \le Cp(1 + ph)e^{-2ph}$ ($h \ge 1$) and Walsh orthogonality give squared $L^2(\QQ_X)$ error $O(np^5) = o(1)$ upon replacing $\alpha^{i-1-j}$ by $e^{-2p(i-j)}$, so $\log L_m = S_n - \tau/2 + o_{\QQ_X}(1)$. Consequently $S_n \Rightarrow \mathcal{N}(0,\tau)$ under $\QQ_X$; and for any bounded continuous $f$, $\EE_{\PP_m}[f(S_n)] = \EE_{\QQ_X}[L_m f(S_n)] \to \EE[e^{G-\tau/2} f(G)] = \EE[f(G+\tau)]$ by uniform integrability of $(L_m)$ (bounded second moments), so $S_n \Rightarrow \mathcal{N}(\tau, \tau)$ under $\PP_m$.
\end{remark}

%% file: ref/reference.bib
@misc{AD26,
  author       = {A. Aghajan and T. M. Duman},
  title        = {Lower bounds on deletion channel capacity in the high-deletion regime via channel composition},
  year         = {2026},
  howpublished = {\emph{arXiv:2611.36585}},
}

@article{AKQ14cont,
  author  = {T. Alberts and K. Khanin and J. Quastel},
  title   = {The continuum directed random polymer},
  journal = {Journal of Statistical Physics},
  volume  = {154},
  number  = {1--2},
  pages   = {305--326},
  year    = {2014},
}

@article{AKQ14,
  author  = {T. Alberts and K. Khanin and J. Quastel},
  title   = {The intermediate disorder regime for directed polymers in dimension $1+1$},
  journal = {Annals of Probability},
  volume  = {42},
  number  = {3},
  pages   = {1212--1256},
  year    = {2014},
}

@misc{AMS26,
  author       = {J. V. R. Alencar and A. R. P. Moreira and J. B. R. Silva},
  title        = {Microscopic side information controls ordered {Hayden--Preskill} recovery},
  year         = {2026},
  howpublished = {\emph{arXiv:2607.15537}},
}

@article{BG16,
  author  = {A. Borodin and V. Gorin},
  title   = {Moments match between the {KPZ} equation and the {Airy} point process},
  journal = {SIGMA},
  volume  = {12},
  pages   = {102},
  year    = {2016},
  note    = {Preprint \emph{arXiv:1608.01557}},
}

@misc{BL22,
  author       = {Q. Berger and A. Legrand},
  title        = {Scaling limit of the disordered generalized {Poland--Scheraga} model for {DNA} denaturation},
  year         = {2022},
  howpublished = {\emph{arXiv:2209.13480}},
}

@article{Che19,
  author  = {M. Cheraghchi},
  title   = {Capacity upper bounds for deletion-type channels},
  journal = {Journal of the ACM},
  volume  = {66},
  number  = {2},
  pages   = {9:1--9:79},
  year    = {2019},
  note    = {Preprint \emph{arXiv:1711.01630}},
}

@article{CSZ17,
  author  = {F. Caravenna and R. Sun and N. Zygouras},
  title   = {Polynomial chaos and scaling limits of disordered systems},
  journal = {Journal of the European Mathematical Society},
  volume  = {19},
  number  = {1},
  pages   = {1--65},
  year    = {2017},
}

@inproceedings{DOS17,
  author    = {A. De and R. O'Donnell and R. A. Servedio},
  title     = {Optimal mean-based algorithms for trace reconstruction},
  booktitle = {Proceedings of the 49th Annual ACM SIGACT Symposium on Theory of Computing (STOC)},
  pages     = {1047--1056},
  year      = {2017},
}

@misc{DR21,
  author       = {M. DiCicco and D. Reichman},
  title        = {The learning and communication complexity of subsequence containment},
  year         = {2021},
  howpublished = {\emph{arXiv:2112.13399}},
}

@article{DT21,
  author  = {S. Das and L.-C. Tsai},
  title   = {Fractional moments of the stochastic heat equation},
  journal = {Annales de l'Institut Henri Poincar\'e, Probabilit\'es et Statistiques},
  volume  = {57},
  number  = {2},
  pages   = {778--799},
  year    = {2021},
  note    = {Using the normalization of (1.1) and (1.3) in \emph{arXiv:1910.09271}},
}

@misc{EH23,
  author       = {D. Elimelech and W. Huleihel},
  title        = {Phase transitions in the detection of correlated databases},
  year         = {2023},
  howpublished = {\emph{arXiv:2302.03380}},
}

@article{GS18,
  author  = {V. Gorin and S. Sodin},
  title   = {The {KPZ} equation and moments of random matrices},
  journal = {Journal of Mathematical Physics, Analysis, Geometry},
  volume  = {14},
  number  = {3},
  pages   = {286--296},
  year    = {2018},
  note    = {Preprint \emph{arXiv:1801.02574}},
}

@inproceedings{HLPS19,
  author    = {U. Hadar and J. Liu and Y. Polyanskiy and O. Shayevitz},
  title     = {Communication complexity of estimating correlations},
  booktitle = {Proceedings of the 51st Annual ACM SIGACT Symposium on Theory of Computing (STOC)},
  pages     = {792--803},
  year      = {2019},
  note      = {Numbering follows \emph{arXiv:1901.09100v2}},
}

@article{HPPZ20,
  author  = {N. Holden and R. Pemantle and Y. Peres and A. Zhai},
  title   = {Subpolynomial trace reconstruction for random strings and arbitrary deletion probability},
  journal = {Mathematical Statistics and Learning},
  volume  = {2},
  number  = {3/4},
  pages   = {275--309},
  year    = {2020},
  note    = {Extended abstract in \emph{COLT 2018}},
}

@misc{IPW22,
  author       = {B. Isik and F. Pernice and T. Weissman},
  title        = {Upper bounds on the rate of uniformly-random codes for the deletion channel},
  year         = {2022},
  howpublished = {\emph{arXiv:2210.07437}},
}

@misc{JP26,
  author       = {R. Jeong and F. Pernice},
  title        = {The random subsequence model and uniform codes for the deletion channel},
  year         = {2026},
  howpublished = {\emph{arXiv:2604.07234}},
}

@article{JS21,
  author  = {S. Janson and W. Szpankowski},
  title   = {Hidden words statistics for large patterns},
  journal = {Electronic Journal of Combinatorics},
  volume  = {28},
  number  = {2},
  pages   = {P2.36},
  year    = {2021},
  note    = {Preprint \emph{arXiv:2003.09584}},
}

@article{MD06,
  author  = {M. Mitzenmacher and E. Drinea},
  title   = {A simple lower bound for the capacity of the deletion channel},
  journal = {IEEE Transactions on Information Theory},
  volume  = {52},
  number  = {10},
  pages   = {4657--4660},
  year    = {2006},
}

@inproceedings{NP17,
  author    = {F. Nazarov and Y. Peres},
  title     = {Trace reconstruction with $\exp(O(n^{1/3}))$ samples},
  booktitle = {Proceedings of the 49th Annual ACM SIGACT Symposium on Theory of Computing (STOC)},
  pages     = {1042--1046},
  year      = {2017},
}

@article{NP33,
  author  = {J. Neyman and E. S. Pearson},
  title   = {On the problem of the most efficient tests of statistical hypotheses},
  journal = {Philosophical Transactions of the Royal Society of London. Series A},
  volume  = {231},
  pages   = {289--337},
  year    = {1933},
}

@book{Nua06,
  author    = {D. Nualart},
  title     = {The Malliavin Calculus and Related Topics},
  publisher = {Springer},
  edition   = {2nd},
  year      = {2006},
}

@book{ODo14,
  author    = {R. O'Donnell},
  title     = {Analysis of Boolean Functions},
  publisher = {Cambridge University Press},
  year      = {2014},
}

@inproceedings{ST18,
  author    = {K. R. Sahasranand and H. Tyagi},
  title     = {Extra samples can reduce the communication for independence testing},
  booktitle = {IEEE International Symposium on Information Theory (ISIT)},
  pages     = {2316--2320},
  year      = {2018},
}

@misc{ST20,
  author       = {K. R. Sahasranand and H. Tyagi},
  title        = {Communication complexity of distributed high dimensional correlation testing},
  year         = {2020},
  howpublished = {\emph{arXiv:2005.10571}},
}

@misc{Sun26,
  author       = {B. Sun},
  title        = {Cubic information rates for i.i.d.\ inputs at high deletion probabilities},
  year         = {2026},
  howpublished = {\emph{arXiv:2612.17815v1}, Sec.~V},
}

@article{WXY23,
  author  = {Y. Wu and J. Xu and S. H. Yu},
  title   = {Testing correlation of unlabeled random graphs},
  journal = {Annals of Applied Probability},
  volume  = {33},
  number  = {4},
  pages   = {2519--2558},
  year    = {2023},
  note    = {Preprint \emph{arXiv:2008.10097}},
}
